\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools}
\usepackage{needspace}
\usepackage{array}
\usepackage{fancyvrb}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\bigsqcup}}
\DeclareUnicodeCharacter{2B1D}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{1D65}{\textsubscript{v}}
\DeclareUnicodeCharacter{1DA0}{\textsuperscript{f}}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211A}{\ensuremath{\mathbb{Q}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,decorations.pathreplacing}
\usepackage{enumitem}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}
\newcommand{\MRge}[1]{\mathrm{MR}_{\ge #1}}
\newcommand{\MRinf}{\mathrm{MR}_{\infty}}
\newcommand{\OMR}[1]{\mathrm{OMR}_{#1}}
\newcommand{\SB}{\mathrm{SB}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\rec}{rec}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Spec}{Spec}

\hypersetup{
  pdftitle={Multiple reachability is decidable for diagonalizable linear maps of the plane and for rotations in every dimension},
  pdfauthor={Dave Goel}
}

\title[Multiple reachability for diagonalizable linear maps]{Multiple reachability is decidable for diagonalizable linear maps of the plane and for rotations in every dimension}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 9, 2026. This version: December 9, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Given a linear map of $\R^d$ and semialgebraic source and target sets, the multiple reachability problem asks whether some point of the source visits the target at least $m$ times. Karimov, Kelmendi, Ouaknine and Worrell showed that it is undecidable in general, already in dimension $10$, and decidable in the plane when the target is a halfplane or the map is a rotation. Building on the effective Subspace theorem of Alpöge (2026), we prove that multiple reachability, even with an ordered list of targets, is decidable for every diagonalizable rational linear map of the plane, and in every dimension for diagonalizable maps whose nonzero eigenvalue moduli generate a group of rank at most one, such as all rotations, or of rank at most two when the spectrum is real. We also decide whether some point visits the target infinitely often, for the same planar maps and for diagonalizable unit-modulus and real-spectrum maps in every dimension.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{linear dynamical system} is a map $x \mapsto Mx$ on $\R^d$, given by a matrix $M \in \Q^{d \times d}$; the \emph{orbit} of a point $x$ is the sequence $x, Mx, M^2x, \dots$. Questions about orbits are among the most basic decision problems in verification: they model the executions of simple linear loops~\cite{KLOPVWW22}, and they sit at the meeting point of logic, dynamics and Diophantine geometry. The prototype is the Orbit Problem of Kannan and Lipton~\cite{KL86}: does the orbit of a given point reach a given point? Its harder relatives, the Skolem and Positivity Problems for linear recurrence sequences, have long been open and have shaped the area (see the survey~\cite{Survey26} and~\cite{OW14low,OW14simple}); the statements of Alp\"oge's archive~\cite{Alp} include the decidability of the Skolem Problem, and of the Positivity Problem for simple recurrences.

This paper is about \emph{multiple reachability}, introduced by Karimov, Kelmendi, Ouaknine and Worrell~\cite{KKOW}. Throughout, a set $S \subseteq \R^d$ is \emph{semialgebraic} if it is given by a Boolean combination of polynomial equalities and inequalities with real algebraic (in particular, rational) coefficients; we write $\N = \{0,1,2,\dots\}$.

\begin{problem}\label{prob:omr}
Let $d, m \ge 1$, let $M \in \Q^{d \times d}$, and let $S, T_1, \dots, T_m \subseteq \R^d$ be semialgebraic.
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item \emph{Ordered multiple reachability} $\OMR{m}$: are there $x \in S$ and times $0 \le n_1 < n_2 < \dots < n_m$ with $M^{n_j}x \in T_j$ for $j = 1, \dots, m$?
\item \emph{Multiple reachability} $\MRge{m}$: the case $T_1 = \dots = T_m = T$, that is, is there $x \in S$ with $|\{n \in \N : M^n x \in T\}| \ge m$?
\item \emph{Infinite reachability} $\MRinf$: for a single target $T$, is there $x \in S$ with $|\{n \in \N : M^n x \in T\}| = \infty$?
\end{enumerate}
\end{problem}

Figure~\ref{fig:before-after} summarizes what was known about $\MRge{m}$ and what we prove; Figure~\ref{fig:orbit} shows an instance in the plane.

For $m = 1$, problems (a) and (b) are the Semialgebraic Orbit Problem of Almagor, Ouaknine and Worrell, who decided it in dimension at most $3$~\cite{AOW19}; Karimov, Kelmendi, Ouaknine and Worrell reduce it to reachability of a polytope from a single point, which, as they note, suggests that the Skolem and Positivity Problems already capture much of its difficulty~\cite{KKOW} (for these problems see the survey~\cite{Survey26}). For $m \ge 2$ the situation changes sharply. Karimov et al.\ proved that $\MRge{m}$ is undecidable in general, already for $d = 10$ and $m = 9$ with a hyperplane target, by a reduction from Hilbert's tenth problem that uses a non-diagonalizable matrix; and they observed that, for such matrices, decision procedures in dimensions $3$ to $9$ would imply strong results on effective solutions of Diophantine equations. For diagonalizable matrices they note that the problem is at least as hard as the Positivity Problem for diagonalizable linear recurrence sequences~\cite[Section~III]{KKOW}.

In the plane they obtained two positive results: $\MRge{m}$ is decidable for halfplane targets and every $M$, and it is decidable for arbitrary semialgebraic targets when $M$ is a rotation, using a theorem of Bombieri and Zannier on intersections of algebraic subgroups with subvarieties; for general maps they identified the missing ingredient as an effective height bound for algebraic subgroups of dimension~$2$, and noted that the general case in the plane remained open~\cite{KKOW}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=0.72cm,font=\scriptsize]
\tikzset{
  oldyes/.style={draw=black!55, line width=0.4pt, fill=green!40},
  newyes/.style={draw=black!55, line width=0.4pt, fill=green!45!black},
  open/.style={draw=black!55, line width=0.4pt, fill=black!6},
  none/.style={draw=black!55, line width=0.4pt, pattern=dots, pattern color=black!30},
}
\newcommand{\FigNo}[4]{\fill[red!20] (#1,#2) rectangle (#3,#4); \fill[pattern=north east lines, pattern color=red!55] (#1,#2) rectangle (#3,#4); \draw[black!55, line width=0.4pt] (#1,#2) rectangle (#3,#4);}
\newcommand{\FigNEW}[2]{\node[text=white,font=\scriptsize\bfseries,align=center] at (#1,#2) {NEW:\\decidable};}
\newcommand{\FigQ}[2]{\node[font=\normalsize] at (#1,#2) {?};}
\foreach \px/\ttl in {0/{BEFORE (Karimov et al.~\cite{KKOW})}, 5.6/{AFTER (this paper)}} {
  \begin{scope}[shift={(\px,0)}]
    \node[font=\footnotesize\bfseries] at (2.2,6.75) {\ttl};
    \node at (1,-0.4) {$d = 2$};
    \node at (3.2,-0.4) {$d \ge 3$};
    \draw[none] (0,3) rectangle (2,5); \node[align=center] at (1,4) {cannot occur\\for $d = 2$};
    \draw[oldyes] (0,5.25) rectangle (2,5.75); \node at (1,5.5) {halfplanes};
    \draw[open] (0,5.75) rectangle (2,6.25); \FigQ{1}{6.0}
    \draw[open] (2,5.25) rectangle (2.75,6.25); \node[align=center,font=\tiny] at (2.375,5.75) {open\\$d{\le}9$};
    \FigNo{2.75}{5.25}{4.4}{6.25} \node[align=center,fill=white,inner sep=0.5pt,font=\tiny] at (3.575,5.75) {undecidable\\$d \ge 10$};
  \end{scope}
}
\draw[oldyes] (0,0) rectangle (2,1); \node[align=center] at (1,0.5) {rotations:\\all targets};
\foreach \y in {1,2} { \draw[oldyes] (0,\y) rectangle (2,\y+0.5); \node at (1,\y+0.25) {halfplanes}; \draw[open] (0,\y+0.5) rectangle (2,\y+1); \FigQ{1}{\y+0.75} }
\foreach \y in {0,1,2,3,4} { \draw[open] (2,\y) rectangle (4.4,\y+1); \FigQ{3.2}{\y+0.5} }
\begin{scope}[shift={(5.6,0)}]
\draw[oldyes] (0,0) rectangle (2,1); \node[align=center] at (1,0.5) {rotations:\\all targets};
\foreach \y in {1,2} { \draw[oldyes] (0,\y) rectangle (2,\y+0.5); \node at (1,\y+0.25) {halfplanes}; \draw[newyes] (0,\y+0.5) rectangle (2,\y+1); \node[text=white,font=\scriptsize\bfseries] at (1,\y+0.75) {NEW}; }
\draw[newyes] (2,0) rectangle (4.4,1); \FigNEW{3.2}{0.5}
\draw[newyes] (2,1) rectangle (4.4,2); \FigNEW{3.2}{1.5}
\draw[newyes] (2,2) rectangle (4.4,3); \FigNEW{3.2}{2.5}
\draw[open] (2,3) rectangle (4.4,4); \FigQ{3.2}{3.5}
\draw[open] (2,4) rectangle (4.4,5); \FigQ{3.2}{4.5}
\end{scope}
\foreach \y/\lab in {0.5/{rank $0$}, 1.5/{rank $1$}, 2.5/{rank $2$, real}, 3.5/{rank $2$, non-real}, 4.5/{rank $\ge 3$}} {
  \node[anchor=east] at (-0.1,\y) {\lab};
}
\node[anchor=east] at (-0.1,5.75) {non-diagonalizable};
\draw[decorate,decoration={brace,amplitude=4pt}] (-2.35,0.05) -- (-2.35,4.95) node[midway,left=5pt,align=center] {diagonalizable,\\by modulus\\rank};
\end{tikzpicture}
\caption{Decidability of multiple reachability $\MRge{m}$ (all $m$, all semialgebraic sources) for linear maps of $\R^d$, before (left) and after (right) this paper. Rows: diagonalizable maps by modulus rank (the rank of the group generated by the moduli of the nonzero eigenvalues), and non-diagonalizable maps. Pale green: decidable by~\cite{KKOW}; dark green: decidable, new (Theorems~\ref{thm:main-rank1} and~\ref{thm:main-rank2}, which also allow an ordered list of targets; in the plane, the new part is every target beyond the halfplanes of~\cite{KKOW}); grey ``?'': open; hatched red: undecidable~\cite{KKOW}; dotted: cannot occur in the plane.}
\label{fig:before-after}
\end{figure}

\subsection*{Main results}
For a matrix $M$, let $\Gamma_M \subseteq \R_{>0}$ be the multiplicative group generated by the moduli $|\lambda|$ of the nonzero eigenvalues $\lambda$ of $M$. It is a finitely generated torsion-free abelian group, and we call its rank the \emph{modulus rank} of $M$. Rotations have modulus rank $0$; scaled rotations $rU$ ($U$ orthogonal, $r > 0$, $r \ne 1$) and $\mathrm{diag}(2,4)$ have modulus rank $1$; $\mathrm{diag}(2,3)$ has modulus rank $2$; $\mathrm{diag}(2,3,5)$ has modulus rank $3$.

\begin{theorem}\label{thm:main-rank1}
Let $d \ge 1$ and let $M \in \Q^{d \times d}$ be diagonalizable over $\C$ with modulus rank at most $1$. Then $\OMR{m}$, and in particular $\MRge{m}$, is decidable for every $m \ge 1$ and all semialgebraic sets $S, T_1, \dots, T_m \subseteq \R^d$.
\end{theorem}

\begin{theorem}\label{thm:main-rank2}
Let $d \ge 1$ and let $M \in \Q^{d \times d}$ be diagonalizable over $\C$. Suppose that either
\begin{enumerate}[label=\textup{(\arabic*)}]
\item all eigenvalues of $M$ are real and $M$ has modulus rank at most $2$; or
\item $d = 2$.
\end{enumerate}
Then $\OMR{m}$, and in particular $\MRge{m}$, is decidable for every $m \ge 1$ and all semialgebraic sets $S, T_1, \dots, T_m \subseteq \R^d$.
\end{theorem}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:main-inf}
The problem $\MRinf$ is decidable for every diagonalizable $M \in \Q^{d \times d}$ in each of the following cases:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $d \ge 2$ and every nonzero eigenvalue of $M$ has modulus $1$;
\item $d \ge 1$ and every eigenvalue of $M$ is real \textup{(}with no restriction on the modulus rank\textup{)};
\item $d = 2$.
\end{enumerate}
\end{theorem}

Together, Theorems~\ref{thm:main-rank2}(2) and~\ref{thm:main-inf}(3) settle the diagonalizable case in the plane: for every diagonalizable $M \in \Q^{2 \times 2}$, all three problems are decidable. (For a non-diagonalizable $M \in \Q^{2\times 2}$ and general targets, the question remains open.) Theorem~\ref{thm:main-rank1} covers every rotation and every scaled rotation in every dimension. Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} compare these results with what was known.

\begin{table}[t]
\centering
\small
\caption{Multiple and infinite reachability: what was known and what is proved here.}
\label{tab:before-after}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.2cm}>{\raggedright\arraybackslash}p{5.9cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
 & Before & After (this paper; $M$ diagonalizable) \\
\midrule
$\MRge{m}$, $d = 2$ & halfplane targets; rotations & every diagonalizable $M$, all semialgebraic targets, ordered targets (Thm.~\ref{thm:main-rank2}) \\
\addlinespace
$\MRge{m}$, $d \ge 3$ & open for diagonalizable $M$; undecidable for some non-diagonalizable $M$ with $d \ge 10$ & modulus rank $\le 1$ (Thm.~\ref{thm:main-rank1}); real spectrum with modulus rank $\le 2$ (Thm.~\ref{thm:main-rank2}) \\
\addlinespace
$\MRinf$ & one given rational starting point: decidable for diagonalizable $M$~\cite{AKKOW21}; a semialgebraic set of starting points: not treated in~\cite{AKKOW21,KKOW} & $d = 2$; unit-modulus spectrum, any $d$; real spectrum, any $d$ (Thm.~\ref{thm:main-inf}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,font=\small]
\fill[blue!12] (0.000,0.000) -- (0.020,0.059) -- (0.040,0.084) -- (0.060,0.103) -- (0.080,0.119) -- (0.100,0.133) -- (0.120,0.145) -- (0.140,0.157) -- (0.160,0.168) -- (0.180,0.178) -- (0.200,0.188) -- (0.220,0.197) -- (0.240,0.206) -- (0.260,0.214) -- (0.280,0.222) -- (0.300,0.230) -- (0.320,0.238) -- (0.340,0.245) -- (0.360,0.252) -- (0.380,0.259) -- (0.400,0.266) -- (0.420,0.272) -- (0.440,0.279) -- (0.460,0.285) -- (0.480,0.291) -- (0.500,0.297) -- (0.520,0.303) -- (0.540,0.309) -- (0.560,0.314) -- (0.580,0.320) -- (0.600,0.325) -- (0.620,0.331) -- (0.640,0.336) -- (0.660,0.341) -- (0.680,0.346) -- (0.700,0.351) -- (0.720,0.356) -- (0.740,0.361) -- (0.760,0.366) -- (0.780,0.371) -- (0.800,0.376) -- (0.820,0.380) -- (0.840,0.385) -- (0.860,0.389) -- (0.880,0.394) -- (0.900,0.398) -- (0.920,0.403) -- (0.940,0.407) -- (0.960,0.412) -- (0.980,0.416) -- (1.000,0.420) -- (1.020,0.424) -- (1.040,0.428) -- (1.060,0.432) -- (1.080,0.436) -- (1.100,0.440) -- (1.120,0.444) -- (1.140,0.448) -- (1.160,0.452) -- (1.180,0.456) -- (1.200,0.460) -- (1.220,0.464) -- (1.240,0.468) -- (1.260,0.471) -- (1.280,0.475) -- (1.300,0.479) -- (1.320,0.483) -- (1.340,0.486) -- (1.360,0.490) -- (1.380,0.493) -- (1.400,0.497) -- (1.420,0.500) -- (1.440,0.504) -- (1.460,0.507) -- (1.480,0.511) -- (1.500,0.514) -- (1.520,0.518) -- (1.540,0.521) -- (1.560,0.525) -- (1.580,0.528) -- (1.600,0.531) -- (1.620,0.535) -- (1.640,0.538) -- (1.660,0.541) -- (1.680,0.544) -- (1.700,0.548) -- (1.720,0.551) -- (1.740,0.554) -- (1.760,0.557) -- (1.780,0.560) -- (1.800,0.563) -- (1.820,0.567) -- (1.840,0.570) -- (1.860,0.573) -- (1.880,0.576) -- (1.900,0.579) -- (1.920,0.582) -- (1.940,0.585) -- (1.960,0.588) -- (1.980,0.591) -- (2.000,0.594) -- (2.020,0.597) -- (2.040,0.600) -- (2.060,0.603) -- (2.080,0.606) -- (2.100,0.609) -- (2.120,0.612) -- (2.140,0.614) -- (2.160,0.617) -- (2.180,0.620) -- (2.200,0.623) -- (2.220,0.626) -- (2.240,0.629) -- (2.260,0.631) -- (2.280,0.634) -- (2.300,0.637) -- (2.320,0.640) -- (2.340,0.642) -- (2.360,0.645) -- (2.380,0.648) -- (2.400,0.651) -- (2.420,0.653) -- (2.440,0.656) -- (2.460,0.659) -- (2.480,0.661) -- (2.500,0.664) -- (2.520,0.667) -- (2.540,0.669) -- (2.560,0.672) -- (2.580,0.675) -- (2.600,0.677) -- (2.620,0.680) -- (2.640,0.682) -- (2.660,0.685) -- (2.680,0.688) -- (2.700,0.690) -- (2.720,0.693) -- (2.740,0.695) -- (2.760,0.698) -- (2.780,0.700) -- (2.800,0.703) -- (2.820,0.705) -- (2.840,0.708) -- (2.860,0.710) -- (2.880,0.713) -- (2.900,0.715) -- (2.920,0.718) -- (2.940,0.720) -- (2.960,0.723) -- (2.980,0.725) -- (3.000,0.727) -- (3.020,0.730) -- (3.040,0.732) -- (3.060,0.735) -- (3.080,0.737) -- (3.100,0.739) -- (3.120,0.742) -- (3.140,0.744) -- (3.160,0.747) -- (3.180,0.749) -- (3.200,0.751) -- (3.220,0.754) -- (3.240,0.756) -- (3.260,0.758) -- (3.280,0.761) -- (3.300,0.763) -- (3.320,0.765) -- (3.340,0.768) -- (3.360,0.770) -- (3.380,0.772) -- (3.400,0.774) -- (3.420,0.777) -- (3.440,0.779) -- (3.460,0.781) -- (3.480,0.783) -- (3.500,0.786) -- (3.520,0.788) -- (3.540,0.790) -- (3.560,0.792) -- (3.580,0.795) -- (3.600,0.797) -- (3.620,0.799) -- (3.640,0.801) -- (3.660,0.804) -- (3.680,0.806) -- (3.700,0.808) -- (3.720,0.810) -- (3.740,0.812) -- (3.760,0.814) -- (3.780,0.817) -- (3.800,0.819) -- (3.820,0.821) -- (3.840,0.823) -- (3.860,0.825) -- (3.880,0.827) -- (3.900,0.829) -- (3.920,0.832) -- (3.940,0.834) -- (3.960,0.836) -- (3.980,0.838) -- (4.000,0.840) -- (4.020,0.842) -- (4.040,0.844) -- (4.060,0.846) -- (4.080,0.848) -- (4.100,0.850) -- (4.120,0.853) -- (4.140,0.855) -- (4.160,0.857) -- (4.180,0.859) -- (4.200,0.861) -- (4.220,0.863) -- (4.240,0.865) -- (4.260,0.867) -- (4.280,0.869) -- (4.300,0.871) -- (4.320,0.873) -- (4.340,0.875) -- (4.360,0.877) -- (4.380,0.879) -- (4.400,0.881) -- (4.420,0.883) -- (4.440,0.885) -- (4.460,0.887) -- (4.480,0.889) -- (4.500,0.891) -- (4.520,0.893) -- (4.540,0.895) -- (4.560,0.897) -- (4.580,0.899) -- (4.600,0.901) -- (4.600,-0.901) -- (4.580,-0.899) -- (4.560,-0.897) -- (4.540,-0.895) -- (4.520,-0.893) -- (4.500,-0.891) -- (4.480,-0.889) -- (4.460,-0.887) -- (4.440,-0.885) -- (4.420,-0.883) -- (4.400,-0.881) -- (4.380,-0.879) -- (4.360,-0.877) -- (4.340,-0.875) -- (4.320,-0.873) -- (4.300,-0.871) -- (4.280,-0.869) -- (4.260,-0.867) -- (4.240,-0.865) -- (4.220,-0.863) -- (4.200,-0.861) -- (4.180,-0.859) -- (4.160,-0.857) -- (4.140,-0.855) -- (4.120,-0.853) -- (4.100,-0.850) -- (4.080,-0.848) -- (4.060,-0.846) -- (4.040,-0.844) -- (4.020,-0.842) -- (4.000,-0.840) -- (3.980,-0.838) -- (3.960,-0.836) -- (3.940,-0.834) -- (3.920,-0.832) -- (3.900,-0.829) -- (3.880,-0.827) -- (3.860,-0.825) -- (3.840,-0.823) -- (3.820,-0.821) -- (3.800,-0.819) -- (3.780,-0.817) -- (3.760,-0.814) -- (3.740,-0.812) -- (3.720,-0.810) -- (3.700,-0.808) -- (3.680,-0.806) -- (3.660,-0.804) -- (3.640,-0.801) -- (3.620,-0.799) -- (3.600,-0.797) -- (3.580,-0.795) -- (3.560,-0.792) -- (3.540,-0.790) -- (3.520,-0.788) -- (3.500,-0.786) -- (3.480,-0.783) -- (3.460,-0.781) -- (3.440,-0.779) -- (3.420,-0.777) -- (3.400,-0.774) -- (3.380,-0.772) -- (3.360,-0.770) -- (3.340,-0.768) -- (3.320,-0.765) -- (3.300,-0.763) -- (3.280,-0.761) -- (3.260,-0.758) -- (3.240,-0.756) -- (3.220,-0.754) -- (3.200,-0.751) -- (3.180,-0.749) -- (3.160,-0.747) -- (3.140,-0.744) -- (3.120,-0.742) -- (3.100,-0.739) -- (3.080,-0.737) -- (3.060,-0.735) -- (3.040,-0.732) -- (3.020,-0.730) -- (3.000,-0.727) -- (2.980,-0.725) -- (2.960,-0.723) -- (2.940,-0.720) -- (2.920,-0.718) -- (2.900,-0.715) -- (2.880,-0.713) -- (2.860,-0.710) -- (2.840,-0.708) -- (2.820,-0.705) -- (2.800,-0.703) -- (2.780,-0.700) -- (2.760,-0.698) -- (2.740,-0.695) -- (2.720,-0.693) -- (2.700,-0.690) -- (2.680,-0.688) -- (2.660,-0.685) -- (2.640,-0.682) -- (2.620,-0.680) -- (2.600,-0.677) -- (2.580,-0.675) -- (2.560,-0.672) -- (2.540,-0.669) -- (2.520,-0.667) -- (2.500,-0.664) -- (2.480,-0.661) -- (2.460,-0.659) -- (2.440,-0.656) -- (2.420,-0.653) -- (2.400,-0.651) -- (2.380,-0.648) -- (2.360,-0.645) -- (2.340,-0.642) -- (2.320,-0.640) -- (2.300,-0.637) -- (2.280,-0.634) -- (2.260,-0.631) -- (2.240,-0.629) -- (2.220,-0.626) -- (2.200,-0.623) -- (2.180,-0.620) -- (2.160,-0.617) -- (2.140,-0.614) -- (2.120,-0.612) -- (2.100,-0.609) -- (2.080,-0.606) -- (2.060,-0.603) -- (2.040,-0.600) -- (2.020,-0.597) -- (2.000,-0.594) -- (1.980,-0.591) -- (1.960,-0.588) -- (1.940,-0.585) -- (1.920,-0.582) -- (1.900,-0.579) -- (1.880,-0.576) -- (1.860,-0.573) -- (1.840,-0.570) -- (1.820,-0.567) -- (1.800,-0.563) -- (1.780,-0.560) -- (1.760,-0.557) -- (1.740,-0.554) -- (1.720,-0.551) -- (1.700,-0.548) -- (1.680,-0.544) -- (1.660,-0.541) -- (1.640,-0.538) -- (1.620,-0.535) -- (1.600,-0.531) -- (1.580,-0.528) -- (1.560,-0.525) -- (1.540,-0.521) -- (1.520,-0.518) -- (1.500,-0.514) -- (1.480,-0.511) -- (1.460,-0.507) -- (1.440,-0.504) -- (1.420,-0.500) -- (1.400,-0.497) -- (1.380,-0.493) -- (1.360,-0.490) -- (1.340,-0.486) -- (1.320,-0.483) -- (1.300,-0.479) -- (1.280,-0.475) -- (1.260,-0.471) -- (1.240,-0.468) -- (1.220,-0.464) -- (1.200,-0.460) -- (1.180,-0.456) -- (1.160,-0.452) -- (1.140,-0.448) -- (1.120,-0.444) -- (1.100,-0.440) -- (1.080,-0.436) -- (1.060,-0.432) -- (1.040,-0.428) -- (1.020,-0.424) -- (1.000,-0.420) -- (0.980,-0.416) -- (0.960,-0.412) -- (0.940,-0.407) -- (0.920,-0.403) -- (0.900,-0.398) -- (0.880,-0.394) -- (0.860,-0.389) -- (0.840,-0.385) -- (0.820,-0.380) -- (0.800,-0.376) -- (0.780,-0.371) -- (0.760,-0.366) -- (0.740,-0.361) -- (0.720,-0.356) -- (0.700,-0.351) -- (0.680,-0.346) -- (0.660,-0.341) -- (0.640,-0.336) -- (0.620,-0.331) -- (0.600,-0.325) -- (0.580,-0.320) -- (0.560,-0.314) -- (0.540,-0.309) -- (0.520,-0.303) -- (0.500,-0.297) -- (0.480,-0.291) -- (0.460,-0.285) -- (0.440,-0.279) -- (0.420,-0.272) -- (0.400,-0.266) -- (0.380,-0.259) -- (0.360,-0.252) -- (0.340,-0.245) -- (0.320,-0.238) -- (0.300,-0.230) -- (0.280,-0.222) -- (0.260,-0.214) -- (0.240,-0.206) -- (0.220,-0.197) -- (0.200,-0.188) -- (0.180,-0.178) -- (0.160,-0.168) -- (0.140,-0.157) -- (0.120,-0.145) -- (0.100,-0.133) -- (0.080,-0.119) -- (0.060,-0.103) -- (0.040,-0.084) -- (0.020,-0.059) -- (0.000,-0.000) -- cycle;
\draw[blue!60!black, line width=0.6pt] (0.000,0.000) -- (0.020,0.059) -- (0.040,0.084) -- (0.060,0.103) -- (0.080,0.119) -- (0.100,0.133) -- (0.120,0.145) -- (0.140,0.157) -- (0.160,0.168) -- (0.180,0.178) -- (0.200,0.188) -- (0.220,0.197) -- (0.240,0.206) -- (0.260,0.214) -- (0.280,0.222) -- (0.300,0.230) -- (0.320,0.238) -- (0.340,0.245) -- (0.360,0.252) -- (0.380,0.259) -- (0.400,0.266) -- (0.420,0.272) -- (0.440,0.279) -- (0.460,0.285) -- (0.480,0.291) -- (0.500,0.297) -- (0.520,0.303) -- (0.540,0.309) -- (0.560,0.314) -- (0.580,0.320) -- (0.600,0.325) -- (0.620,0.331) -- (0.640,0.336) -- (0.660,0.341) -- (0.680,0.346) -- (0.700,0.351) -- (0.720,0.356) -- (0.740,0.361) -- (0.760,0.366) -- (0.780,0.371) -- (0.800,0.376) -- (0.820,0.380) -- (0.840,0.385) -- (0.860,0.389) -- (0.880,0.394) -- (0.900,0.398) -- (0.920,0.403) -- (0.940,0.407) -- (0.960,0.412) -- (0.980,0.416) -- (1.000,0.420) -- (1.020,0.424) -- (1.040,0.428) -- (1.060,0.432) -- (1.080,0.436) -- (1.100,0.440) -- (1.120,0.444) -- (1.140,0.448) -- (1.160,0.452) -- (1.180,0.456) -- (1.200,0.460) -- (1.220,0.464) -- (1.240,0.468) -- (1.260,0.471) -- (1.280,0.475) -- (1.300,0.479) -- (1.320,0.483) -- (1.340,0.486) -- (1.360,0.490) -- (1.380,0.493) -- (1.400,0.497) -- (1.420,0.500) -- (1.440,0.504) -- (1.460,0.507) -- (1.480,0.511) -- (1.500,0.514) -- (1.520,0.518) -- (1.540,0.521) -- (1.560,0.525) -- (1.580,0.528) -- (1.600,0.531) -- (1.620,0.535) -- (1.640,0.538) -- (1.660,0.541) -- (1.680,0.544) -- (1.700,0.548) -- (1.720,0.551) -- (1.740,0.554) -- (1.760,0.557) -- (1.780,0.560) -- (1.800,0.563) -- (1.820,0.567) -- (1.840,0.570) -- (1.860,0.573) -- (1.880,0.576) -- (1.900,0.579) -- (1.920,0.582) -- (1.940,0.585) -- (1.960,0.588) -- (1.980,0.591) -- (2.000,0.594) -- (2.020,0.597) -- (2.040,0.600) -- (2.060,0.603) -- (2.080,0.606) -- (2.100,0.609) -- (2.120,0.612) -- (2.140,0.614) -- (2.160,0.617) -- (2.180,0.620) -- (2.200,0.623) -- (2.220,0.626) -- (2.240,0.629) -- (2.260,0.631) -- (2.280,0.634) -- (2.300,0.637) -- (2.320,0.640) -- (2.340,0.642) -- (2.360,0.645) -- (2.380,0.648) -- (2.400,0.651) -- (2.420,0.653) -- (2.440,0.656) -- (2.460,0.659) -- (2.480,0.661) -- (2.500,0.664) -- (2.520,0.667) -- (2.540,0.669) -- (2.560,0.672) -- (2.580,0.675) -- (2.600,0.677) -- (2.620,0.680) -- (2.640,0.682) -- (2.660,0.685) -- (2.680,0.688) -- (2.700,0.690) -- (2.720,0.693) -- (2.740,0.695) -- (2.760,0.698) -- (2.780,0.700) -- (2.800,0.703) -- (2.820,0.705) -- (2.840,0.708) -- (2.860,0.710) -- (2.880,0.713) -- (2.900,0.715) -- (2.920,0.718) -- (2.940,0.720) -- (2.960,0.723) -- (2.980,0.725) -- (3.000,0.727) -- (3.020,0.730) -- (3.040,0.732) -- (3.060,0.735) -- (3.080,0.737) -- (3.100,0.739) -- (3.120,0.742) -- (3.140,0.744) -- (3.160,0.747) -- (3.180,0.749) -- (3.200,0.751) -- (3.220,0.754) -- (3.240,0.756) -- (3.260,0.758) -- (3.280,0.761) -- (3.300,0.763) -- (3.320,0.765) -- (3.340,0.768) -- (3.360,0.770) -- (3.380,0.772) -- (3.400,0.774) -- (3.420,0.777) -- (3.440,0.779) -- (3.460,0.781) -- (3.480,0.783) -- (3.500,0.786) -- (3.520,0.788) -- (3.540,0.790) -- (3.560,0.792) -- (3.580,0.795) -- (3.600,0.797) -- (3.620,0.799) -- (3.640,0.801) -- (3.660,0.804) -- (3.680,0.806) -- (3.700,0.808) -- (3.720,0.810) -- (3.740,0.812) -- (3.760,0.814) -- (3.780,0.817) -- (3.800,0.819) -- (3.820,0.821) -- (3.840,0.823) -- (3.860,0.825) -- (3.880,0.827) -- (3.900,0.829) -- (3.920,0.832) -- (3.940,0.834) -- (3.960,0.836) -- (3.980,0.838) -- (4.000,0.840) -- (4.020,0.842) -- (4.040,0.844) -- (4.060,0.846) -- (4.080,0.848) -- (4.100,0.850) -- (4.120,0.853) -- (4.140,0.855) -- (4.160,0.857) -- (4.180,0.859) -- (4.200,0.861) -- (4.220,0.863) -- (4.240,0.865) -- (4.260,0.867) -- (4.280,0.869) -- (4.300,0.871) -- (4.320,0.873) -- (4.340,0.875) -- (4.360,0.877) -- (4.380,0.879) -- (4.400,0.881) -- (4.420,0.883) -- (4.440,0.885) -- (4.460,0.887) -- (4.480,0.889) -- (4.500,0.891) -- (4.520,0.893) -- (4.540,0.895) -- (4.560,0.897) -- (4.580,0.899) -- (4.600,0.901);
\draw[blue!60!black, line width=0.6pt] (0.000,-0.000) -- (0.020,-0.059) -- (0.040,-0.084) -- (0.060,-0.103) -- (0.080,-0.119) -- (0.100,-0.133) -- (0.120,-0.145) -- (0.140,-0.157) -- (0.160,-0.168) -- (0.180,-0.178) -- (0.200,-0.188) -- (0.220,-0.197) -- (0.240,-0.206) -- (0.260,-0.214) -- (0.280,-0.222) -- (0.300,-0.230) -- (0.320,-0.238) -- (0.340,-0.245) -- (0.360,-0.252) -- (0.380,-0.259) -- (0.400,-0.266) -- (0.420,-0.272) -- (0.440,-0.279) -- (0.460,-0.285) -- (0.480,-0.291) -- (0.500,-0.297) -- (0.520,-0.303) -- (0.540,-0.309) -- (0.560,-0.314) -- (0.580,-0.320) -- (0.600,-0.325) -- (0.620,-0.331) -- (0.640,-0.336) -- (0.660,-0.341) -- (0.680,-0.346) -- (0.700,-0.351) -- (0.720,-0.356) -- (0.740,-0.361) -- (0.760,-0.366) -- (0.780,-0.371) -- (0.800,-0.376) -- (0.820,-0.380) -- (0.840,-0.385) -- (0.860,-0.389) -- (0.880,-0.394) -- (0.900,-0.398) -- (0.920,-0.403) -- (0.940,-0.407) -- (0.960,-0.412) -- (0.980,-0.416) -- (1.000,-0.420) -- (1.020,-0.424) -- (1.040,-0.428) -- (1.060,-0.432) -- (1.080,-0.436) -- (1.100,-0.440) -- (1.120,-0.444) -- (1.140,-0.448) -- (1.160,-0.452) -- (1.180,-0.456) -- (1.200,-0.460) -- (1.220,-0.464) -- (1.240,-0.468) -- (1.260,-0.471) -- (1.280,-0.475) -- (1.300,-0.479) -- (1.320,-0.483) -- (1.340,-0.486) -- (1.360,-0.490) -- (1.380,-0.493) -- (1.400,-0.497) -- (1.420,-0.500) -- (1.440,-0.504) -- (1.460,-0.507) -- (1.480,-0.511) -- (1.500,-0.514) -- (1.520,-0.518) -- (1.540,-0.521) -- (1.560,-0.525) -- (1.580,-0.528) -- (1.600,-0.531) -- (1.620,-0.535) -- (1.640,-0.538) -- (1.660,-0.541) -- (1.680,-0.544) -- (1.700,-0.548) -- (1.720,-0.551) -- (1.740,-0.554) -- (1.760,-0.557) -- (1.780,-0.560) -- (1.800,-0.563) -- (1.820,-0.567) -- (1.840,-0.570) -- (1.860,-0.573) -- (1.880,-0.576) -- (1.900,-0.579) -- (1.920,-0.582) -- (1.940,-0.585) -- (1.960,-0.588) -- (1.980,-0.591) -- (2.000,-0.594) -- (2.020,-0.597) -- (2.040,-0.600) -- (2.060,-0.603) -- (2.080,-0.606) -- (2.100,-0.609) -- (2.120,-0.612) -- (2.140,-0.614) -- (2.160,-0.617) -- (2.180,-0.620) -- (2.200,-0.623) -- (2.220,-0.626) -- (2.240,-0.629) -- (2.260,-0.631) -- (2.280,-0.634) -- (2.300,-0.637) -- (2.320,-0.640) -- (2.340,-0.642) -- (2.360,-0.645) -- (2.380,-0.648) -- (2.400,-0.651) -- (2.420,-0.653) -- (2.440,-0.656) -- (2.460,-0.659) -- (2.480,-0.661) -- (2.500,-0.664) -- (2.520,-0.667) -- (2.540,-0.669) -- (2.560,-0.672) -- (2.580,-0.675) -- (2.600,-0.677) -- (2.620,-0.680) -- (2.640,-0.682) -- (2.660,-0.685) -- (2.680,-0.688) -- (2.700,-0.690) -- (2.720,-0.693) -- (2.740,-0.695) -- (2.760,-0.698) -- (2.780,-0.700) -- (2.800,-0.703) -- (2.820,-0.705) -- (2.840,-0.708) -- (2.860,-0.710) -- (2.880,-0.713) -- (2.900,-0.715) -- (2.920,-0.718) -- (2.940,-0.720) -- (2.960,-0.723) -- (2.980,-0.725) -- (3.000,-0.727) -- (3.020,-0.730) -- (3.040,-0.732) -- (3.060,-0.735) -- (3.080,-0.737) -- (3.100,-0.739) -- (3.120,-0.742) -- (3.140,-0.744) -- (3.160,-0.747) -- (3.180,-0.749) -- (3.200,-0.751) -- (3.220,-0.754) -- (3.240,-0.756) -- (3.260,-0.758) -- (3.280,-0.761) -- (3.300,-0.763) -- (3.320,-0.765) -- (3.340,-0.768) -- (3.360,-0.770) -- (3.380,-0.772) -- (3.400,-0.774) -- (3.420,-0.777) -- (3.440,-0.779) -- (3.460,-0.781) -- (3.480,-0.783) -- (3.500,-0.786) -- (3.520,-0.788) -- (3.540,-0.790) -- (3.560,-0.792) -- (3.580,-0.795) -- (3.600,-0.797) -- (3.620,-0.799) -- (3.640,-0.801) -- (3.660,-0.804) -- (3.680,-0.806) -- (3.700,-0.808) -- (3.720,-0.810) -- (3.740,-0.812) -- (3.760,-0.814) -- (3.780,-0.817) -- (3.800,-0.819) -- (3.820,-0.821) -- (3.840,-0.823) -- (3.860,-0.825) -- (3.880,-0.827) -- (3.900,-0.829) -- (3.920,-0.832) -- (3.940,-0.834) -- (3.960,-0.836) -- (3.980,-0.838) -- (4.000,-0.840) -- (4.020,-0.842) -- (4.040,-0.844) -- (4.060,-0.846) -- (4.080,-0.848) -- (4.100,-0.850) -- (4.120,-0.853) -- (4.140,-0.855) -- (4.160,-0.857) -- (4.180,-0.859) -- (4.200,-0.861) -- (4.220,-0.863) -- (4.240,-0.865) -- (4.260,-0.867) -- (4.280,-0.869) -- (4.300,-0.871) -- (4.320,-0.873) -- (4.340,-0.875) -- (4.360,-0.877) -- (4.380,-0.879) -- (4.400,-0.881) -- (4.420,-0.883) -- (4.440,-0.885) -- (4.460,-0.887) -- (4.480,-0.889) -- (4.500,-0.891) -- (4.520,-0.893) -- (4.540,-0.895) -- (4.560,-0.897) -- (4.580,-0.899) -- (4.600,-0.901);
\node[blue!50!black] at (4.35,0.25) {$T$};
\draw[black!35,->] (-3.9,0) -- (4.8,0);
\draw[black!35,->] (0,-3.3) -- (0,3.4);
\fill[orange!25] (-0.384,0.111) circle (0.15); \draw[orange!70!black] (-0.384,0.111) circle (0.15);
\node[orange!60!black] at (-0.680,0.111) {$S$};
\draw[black!40, line width=0.4pt] (-0.384,0.111) -- (-0.373,-0.254) -- (-0.047,-0.508) -- (0.407,-0.407) -- (0.647,0.062) -- (0.412,0.607) -- (-0.231,0.796) -- (-0.859,0.372) -- (-0.942,-0.480) -- (-0.261,-1.165) -- (0.826,-1.066) -- (1.522,-0.049) -- (1.138,1.289) -- (-0.302,1.918) -- (-1.886,1.119) -- (-2.331,-0.836) -- (-0.952,-2.630) -- (1.603,-2.721) -- (3.522,-0.565);
\fill[black] (-0.384,0.111) circle (1.6pt); \node[anchor=south, inner sep=1pt] at (-0.384,0.262) {$x$};
\draw[black!70, fill=white] (-0.373,-0.254) circle (1.1pt);
\draw[black!70, fill=white] (-0.047,-0.508) circle (1.1pt);
\draw[black!70, fill=white] (0.407,-0.407) circle (1.1pt);
\fill[red!75!black] (0.647,0.062) circle (2.2pt);
\node[red!60!black, anchor=north west, inner sep=1pt] at (0.690,0.010) {$n_1$};
\draw[black!70, fill=white] (0.412,0.607) circle (1.5pt);
\draw[black!70, fill=white] (-0.231,0.796) circle (1.5pt);
\draw[black!70, fill=white] (-0.859,0.372) circle (1.5pt);
\draw[black!70, fill=white] (-0.942,-0.480) circle (1.5pt);
\draw[black!70, fill=white] (-0.261,-1.165) circle (1.5pt);
\draw[black!70, fill=white] (0.826,-1.066) circle (1.5pt);
\fill[red!75!black] (1.522,-0.049) circle (2.2pt);
\node[red!60!black, anchor=north west, inner sep=1pt] at (1.565,-0.080) {$n_2$};
\draw[black!70, fill=white] (1.138,1.289) circle (1.5pt);
\draw[black!70, fill=white] (-0.302,1.918) circle (1.5pt);
\draw[black!70, fill=white] (-1.886,1.119) circle (1.5pt);
\draw[black!70, fill=white] (-2.331,-0.836) circle (1.5pt);
\draw[black!70, fill=white] (-0.952,-2.630) circle (1.5pt);
\draw[black!70, fill=white] (1.603,-2.721) circle (1.5pt);
\fill[red!75!black] (3.522,-0.565) circle (2.2pt);
\node[red!60!black, anchor=west, inner sep=1pt] at (3.575,-0.565) {$n_3$};
\end{tikzpicture}
\caption{An instance of multiple reachability in the plane. The rational map $M = \left(\begin{smallmatrix} 0.72 & -0.87 \\ 0.87 & 0.72 \end{smallmatrix}\right)$, a rotation by about $0.88$ radians composed with a scaling by about $1.13$, moves the point $x = (-0.384, 0.111)$ of the disc $S$ of radius $0.15$ about $x$ along an outward spiral. The orbit enters the thin target $T = \{(u,v) : u > 0,\ v^2 < 0.1764\,u\}$ at the times $n_1 = 4$, $n_2 = 11$ and $n_3 = 18$ (filled dots), so $x$ witnesses $\MRge{3}$ for $(M, S, T)$. This $M$ has modulus rank $1$, so Theorem~\ref{thm:main-rank1} decides such questions for every $m$.}
\label{fig:orbit}
\end{figure}

\subsection*{Outline of the proofs}
After standard reductions (Section~\ref{sec:reduction}), $M$ is block-diagonal with positive real eigenvalues and $2 \times 2$ rotation blocks, and the question of Theorem~\ref{thm:main-rank1} becomes: does a sequence of the form
\[
  \big(r^{n_1}, \dots, r^{n_m};\ \gamma^{n_1}, \dots, \gamma^{n_m}\big), \qquad 0 \le n_1 < \dots < n_m,
\]
meet a given semialgebraic set $\mathcal{W}$? Here $r \ge 1$ is real algebraic and $\gamma$ is a point of a compact torus whose powers are dense in it. Equalities in the description of $\mathcal{W}$ are handled by an effective version of Laurent's theorem on exponential equations (Theorem~\ref{thm:laurent}): the solutions form finitely many lattice cosets of smaller rank (an equation that holds identically is simply dropped), so we may recurse. Strict inequalities are the heart of the matter. For large exponents we compare the sizes of the monomials in each inequality: a pigeonhole argument groups the exponent directions into a ``near'' cluster and a ``far'' cluster separated by a definite gap. An effective lower bound for sums of $S$-units (Theorem~\ref{thm:evertse}) shows that the near cluster cannot cancel to below the size of the far terms, so the sign of each inequality is decided by finitely many monomials; the far directions then move into the torus, where density finishes the argument (Proposition~\ref{prop:rank1}).

For real spectrum with modulus rank two, every modulus has the form $\mu_1^{p}\mu_2^{q}$ with integers $p, q$ and multiplicatively independent $\mu_1, \mu_2$ (after the reductions of Section~\ref{sec:reduction}), so $\theta = \log\mu_2 / \log\mu_1$ is irrational, hence transcendental by the Gelfond--Schneider theorem; the exponents live in the group $\Z + \theta\Z$, and a ``transcendental slope'' lemma (Lemma~\ref{lem:slope}) splits each relation the clustering produces into a rational part and a part in fewer integer variables, so that an apparently transcendental surface collapses to algebraic curves (Example~\ref{ex:diag23}). Infinite reachability (Theorem~\ref{thm:main-inf}) needs only classical tools: Laurent's theorem, the Skolem--Mahler--Lech theorem, Puiseux expansions and Baker's theorem on linear forms in logarithms (Section~\ref{sec:infinite}).

The two effective inputs, the $S$-unit lower bound and the effective Laurent theorem, are where effective Diophantine geometry enters. Bounds of Baker type depend on the height of the initial point, so they do not apply uniformly to a semialgebraic set of initial points. With a whole source set, Karimov et al.\ note that the question turns into one about intersections of algebraic subgroups with subvarieties of tori, about which ``there are finiteness results \dots, but few of them effective''~\cite[Appendix~A]{KKOW}. Our route goes instead through intersections of subvarieties of a torus with finitely generated subgroups, where Theorem~\ref{thm:laurent} gives an effective result. We derive both from the effective Subspace theorem of Alpöge~\cite{Alp} (Theorem~\ref{thm:subspace}); the derivations (Appendix~\ref{app:tools}) follow the classical routes of Evertse~\cite{Evertse84} and Laurent~\cite{Laurent84} and may be of independent use. Already the case $m = 1$ of Theorem~\ref{thm:main-rank1} contains the cases of the Skolem Problem at order five that the survey~\cite{Survey26} lists as open: Karimov~\cite[Theorem~8.3.1]{Kar23} reduces these cases to reachability of an affine hyperplane, from a single point, under a diagonalizable $M \in \Q^{4\times 4}$ whose eigenvalues all have the same modulus. These cases are not new here: the decidability of the Skolem Problem is among the statements of Alp\"oge's archive (\texttt{SkolemProblem.lean} in~\cite{Alp}), and for simple recurrences it also follows from Theorem~\ref{thm:sunit} by the standard argument. For $m = 1$, a semialgebraic source set also reduces to a single starting point with a polytope target~\cite[Theorem~II.3]{KKOW}. For $m \ge 2$ this reduction does not carry over~\cite[Section~II]{KKOW}, and the main new work is to control the strict inequalities that describe $m$ ordered visits uniformly over the source set (Sections~\ref{sec:rank1} and~\ref{sec:rank2}).

\subsection*{Infinitely many visits}
For a single starting point and diagonalizable $M$, whether the orbit visits a semialgebraic target infinitely often is decidable by work of Almagor, Karimov, Kelmendi, Ouaknine and Worrell~\cite{AKKOW21} (see also~\cite[Chapter~7]{Kar23}); without diagonalizability, already for $M \in \Q^{4 \times 4}$ and a single starting point, the question is as hard as open problems in Diophantine approximation~\cite[Theorem~8.2.2]{Kar23}. In the cases listed in its statement, Theorem~\ref{thm:main-inf} answers the question for a semialgebraic set of starting points, the setting of~\cite{KKOW}. Its proof does not use the effective Subspace theorem.

\subsection*{Organization}
Section~\ref{sec:prelim} collects preliminaries and the effective Subspace theorem. Section~\ref{sec:tools} states the effective tools for sums of $S$-units. Section~\ref{sec:reduction} reduces the problems to a normal form. Sections~\ref{sec:rank1} and~\ref{sec:rank2} prove Theorems~\ref{thm:main-rank1} and~\ref{thm:main-rank2}, and Section~\ref{sec:infinite} proves Theorem~\ref{thm:main-inf}. Section~\ref{sec:discussion} discusses what remains open. Appendix~\ref{app:tools} proves the effective tools, and Appendix~\ref{app:lean} reproduces the Lean statement behind Theorem~\ref{thm:subspace}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{ss:conventions}

We write $\N=\{0,1,2,\dots\}$ and $\T=\{z\in\C:\ |z|=1\}$, and for $u\in\R$ we write $\|u\|_{\R/2\pi\Z}$ for the distance from $u$ to $2\pi\Z$. We denote by $\Qbar$ the field of algebraic numbers in $\C$ and by $\Ralg:=\R\cap\Qbar$ the field of real algebraic numbers. Algebraic numbers are represented in a standard way, for instance by a minimal polynomial together with an isolating region, so that the field operations, equality, and the order on $\Ralg$ are computable. For $\mathbf{x}\in\R^n$ we write $\|\mathbf{x}\|_\infty=\max_i|x_i|$ and $\|\mathbf{x}\|_1=\sum_i|x_i|$; for a matrix $X$, $\|X\|_\infty$ is the operator norm induced by $\|\cdot\|_\infty$. For $z=(z_1,\dots,z_D)\in(\C^\times)^D$ and $\mathbf{e}\in\Z^D$ we put $z^{\mathbf{e}}:=\prod_{i=1}^D z_i^{e_i}$.

A set $X\subseteq\R^n$ is \emph{semialgebraic} if it is defined by a Boolean combination of polynomial equations and inequalities. Throughout, semialgebraic sets $S,T_1,\dots,T_m\subseteq\R^d$ are presented effectively, by quantifier-free Boolean combinations of polynomial equalities and strict inequalities with coefficients in $\Ralg$ (in particular in $\Q$). A semialgebraic set is \emph{basic} if it is defined by a conjunction
\[
P_1=\dots=P_a=0,\qquad R_1>0,\ \dots,\ R_b>0
\]
of polynomial equations and strict inequalities. Every semialgebraic set is a finite union of basic ones, and such a decomposition can be computed from a presentation.

\subsection{Decision tools}\label{ss:tools-decision}

\emph{Real closed fields.} By the theorem of Tarski and Seidenberg~\cite{Tarski51,Seidenberg54}, the first-order theory of $(\R;+,\cdot,<)$ admits effective quantifier elimination; cylindrical algebraic decomposition~\cite{Collins75} provides an algorithm, and we refer to~\cite{BCR98} for background. Consequently, every subset of $\R^n$ defined by a first-order formula with parameters in $\Ralg$ is semialgebraic, a presentation of it can be computed, and its emptiness is decidable. This applies in particular to projections of semialgebraic sets, to their images under maps given by rational functions, and to their interiors. We also use semialgebraic choice (a semialgebraic surjection has a semialgebraic section, continuous on each set of a suitable finite semialgebraic partition of its target), and Puiseux expansions of real algebraic plane curves~\cite{BCR98}.

\emph{Multiplicative relations.} Let $\alpha_1,\dots,\alpha_s$ be nonzero elements of a number field. The integer vectors $\mathbf{e}\in\Z^s$ with $\prod_i\alpha_i^{e_i}=1$ form a sublattice of $\Z^s$, the lattice of multiplicative relations. Masser~\cite{Masser88} gave an explicit bound, in terms of $s$, the degree of the field and the heights of the $\alpha_i$, for the entries of a set of generators of this lattice; a $\Z$-basis can therefore be computed by enumerating the relations $\mathbf{e}$ in a finite box and applying the Hermite normal form to them; for fixed $s$, Ge~\cite{Ge93} computes such a basis in polynomial time. The same holds for simultaneous relations among several tuples of algebraic numbers. We use the following consequences. If $G\subseteq\T^D$ is a subgroup and $\Lambda_G:=\{\mathbf{e}\in\Z^D:\ g^{\mathbf{e}}=1\text{ for all }g\in G\}$, then by Pontryagin duality~\cite{Rudin62}
\[
\overline{G}=\{z\in\T^D:\ z^{\mathbf{e}}=1\text{ for all }\mathbf{e}\in\Lambda_G\}.
\]
Hence, for a finitely generated subgroup $G\subseteq(\T\cap\Qbar)^D$, the closure $\overline G$ is computable: it is the union of finitely many cosets of the connected compact algebraic subtorus $\{z\in\T^D:\ z^{\mathbf{e}}=1\ \forall\,\mathbf{e}\in\Lambda_G^{\mathrm{sat}}\}$, where $\Lambda_G^{\mathrm{sat}}:=(\Lambda_G\otimes\Q)\cap\Z^D$, and it is connected if and only if $\Lambda_G=\Lambda_G^{\mathrm{sat}}$. The torsion subgroup of a finitely generated subgroup of $(\Qbar^\times)^D$ is computable as well.

\emph{Polyhedra and integer points.} A rational polyhedron is a set $C=\{\mathbf{x}\in\R^n:\ \mathbf{f}_j\cdot\mathbf{x}\ge b_j,\ 1\le j\le n_C\}$ with $\mathbf{f}_j\in\Z^n$ and $b_j\in\Z$. We use from~\cite{Schrijver86}: the Minkowski--Weyl decomposition $C=P+\rec(C)$, with $P$ a polytope and $\rec(C)=\{\mathbf{x}:\ \mathbf{f}_j\cdot\mathbf{x}\ge0\ \forall j\}$ the recession cone; integer linear programming, which decides whether $C\cap\Z^n=\emptyset$; the Hermite and Smith normal forms for linear Diophantine systems; and Fourier--Motzkin elimination, which decides, over any ordered field with computable arithmetic, whether a finite system of linear equations and strict or non-strict linear inequalities has a solution. The image of $C\cap\Z^n$ under an integer linear map is definable in Presburger arithmetic, so by Presburger's quantifier elimination~\cite{Presburger29} it is a computable finite union of sets $P_i\cap(\mathbf{w}_i+\Lambda_i)$, with $P_i$ a rational polyhedron and $\mathbf{w}_i+\Lambda_i$ an affine lattice.

\emph{Further classical results.} We use the theorem of Gelfond and Schneider~\cite{Gelfond34,Schneider34}: if $\alpha,\beta\in\Qbar$, $\alpha\notin\{0,1\}$ and $\beta\notin\Q$, then every value of $\alpha^\beta$ is transcendental. We use Baker's theorem on linear forms in logarithms~\cite{Baker66}, in the quantitative form of Baker and W\"ustholz~\cite{BW93}: if $\alpha_1,\dots,\alpha_n\in\Qbar^\times$, $b_1,\dots,b_n\in\Z$, and $\Lambda=b_1\log\alpha_1+\dots+b_n\log\alpha_n\ne0$ for fixed determinations of the logarithms, then $|\Lambda|\ge B^{-C}$, where $B=\max\{e,|b_1|,\dots,|b_n|\}$ and $C>0$ is effectively computable from $n$ and the $\alpha_i$. We use the Skolem--Mahler--Lech theorem~\cite{Skolem34,Mahler35,Lech53}: the zero set of a linear recurrence sequence over a field of characteristic zero is the union of a finite set and finitely many arithmetic progressions. We use Laurent's theorem~\cite{Laurent84}: if $V$ is a subvariety of $\Gm^N$ over $\C$ and $\Gamma\le(\C^\times)^N$ is finitely generated, then $V\cap\Gamma$ is a finite union of cosets $\gamma H$ with $\gamma\in\Gamma$, $H\le\Gamma$ and $\gamma H\subseteq V$. Finally, distinct characters of a group with values in $\C^\times$ are linearly independent over $\C$ (Artin's theorem; see~\cite{Lang02}).

\subsection{Heights}\label{ss:heights}

In this section, in Section~\ref{sec:tools} and in Appendix~\ref{app:tools}, the letter $d$ denotes the degree of a number field; from Section~\ref{sec:reduction} on, $d$ denotes the dimension of the ambient space $\R^d$. Likewise, $S$ and $T$ denote finite sets of places there, and source and target sets from Section~\ref{sec:reduction} on.

Let $K$ be a number field of degree $d=[K:\Q]$. Let $M_K^\infty$ be its set of archimedean places, each $w\in M_K^\infty$ carrying the local degree $n_w\in\{1,2\}$ and the standard absolute value $|\cdot|_w$, and let $M_K^0$ be its set of finite places, each $v\in M_K^0$ normalized by $|\alpha|_v=N(\mathfrak{p}_v)^{-\operatorname{ord}_{\mathfrak{p}_v}(\alpha)}$ for $\alpha\in K^\times$. With these normalizations the product formula
\[
\prod_{w\in M_K^\infty}|\alpha|_w^{n_w}\prod_{v\in M_K^0}|\alpha|_v=1\qquad(\alpha\in K^\times)
\]
holds. For a finite set $S\subset M_K^0$ we write $\mathcal{O}_{K,S}^\times=\{\alpha\in K^\times:\ |\alpha|_v=1\text{ for all }v\in M_K^0\setminus S\}$ for the group of $S$-units and $\Sigma_S:=\sum_{v\in S}\log N(\mathfrak{p}_v)$. For $\alpha\in K^\times$ let $S(\alpha):=\{v\in M_K^0:\ |\alpha|_v\ne1\}$.

For $x=(x_1,\dots,x_r)\in K^r\setminus\{0\}$ set $\|x\|_w:=\max_{1\le i\le r}|x_i|_w$ for $w\in M_K^\infty$ and $\|x\|_v:=\max_{1\le i\le r}|x_i|_v$ for $v\in M_K^0$. The \emph{multiplicative relative height} of $x$ is
\[
H_K(x):=\Big(\prod_{w\in M_K^\infty}\|x\|_w^{n_w}\Big)\prod_{v\in M_K^0}\|x\|_v\ \ge 1,
\]
and its \emph{absolute logarithmic projective Weil height} is
\[
h(x):=\frac{\log H_K(x)}{d}\ \ge 0,
\]
which is invariant under $x\mapsto\lambda x$ for $\lambda\in K^\times$. For a scalar $\alpha\in K$ we put $h(\alpha):=h(1,\alpha)$. For every $\alpha\in K^\times$ and every $w_0\in M_K^\infty$, \emph{Liouville's inequality}
\begin{equation}\label{eq:liouville}
\exp\big(-d\,h(\alpha)\big)\le|\alpha|_{w_0}\le\exp\big(d\,h(\alpha)\big)
\end{equation}
holds. We use freely the elementary inequalities $h(\alpha\beta)\le h(\alpha)+h(\beta)$, $h(\alpha^{-1})=h(\alpha)$, $h(\alpha_1+\dots+\alpha_n)\le\sum_ih(\alpha_i)+\log n$ and $h(x_1,\dots,x_r)\le\sum_ih(x_i)$; see~\cite{BG06}.

The height of a linear form $\ell=(\ell_1,\dots,\ell_r)\in K^r$ is $h_{\mathrm{form}}(\ell):=h(1,\ell_1,\dots,\ell_r)$, and for a tuple $L=(L_1,\dots,L_R)$ of linear forms we put $h(L):=\max_{1\le j\le R}h_{\mathrm{form}}(L_j)$. We write $L_j\cdot x=\sum_iL_{j,i}x_i$. Let $T\subset M_K^0$ be finite. A \emph{frame} for $(L,T)$ is a pair of maps $f_I\colon M_K^\infty\times\{1,\dots,r\}\to\{1,\dots,R\}$ and $f_F\colon T\times\{1,\dots,r\}\to\{1,\dots,R\}$ such that for every place $u\in M_K^\infty\cup T$ the forms $L_{f(u,1)},\dots,L_{f(u,r)}$ (with $f=f_I$ or $f=f_F$) are linearly independent over $K$. For such a frame we set
\[
\Pi(L,T,f_I,f_F;x):=\Bigg(\prod_{w\in M_K^\infty}\prod_{i=1}^r\bigg(\frac{|L_{f_I(w,i)}\cdot x|_w}{\|x\|_w}\bigg)^{n_w}\Bigg)\cdot\prod_{v\in T}\prod_{i=1}^r\frac{|L_{f_F(v,i)}\cdot x|_v}{\|x\|_v}.
\]
Finally, for $r,R,d,t\in\N$ we put
\[
\SB(r,R,d,t):=2^{(16(r+R+1))^{3r+70}(d+1)^7(t+1)^6(\lfloor\log_2((d+1)(t+1))\rfloor+1)^7}.
\]

\subsection{The effective Subspace theorem}\label{ss:subspace}

Schmidt's Subspace theorem~\cite{Schmidt72}, extended to finitely many places by Schlickewei~\cite{Schlickewei77}, says that the solutions $x$ of an inequality of the form in Theorem~\ref{thm:subspace} below lie in finitely many proper linear subspaces of $K^r$; its quantitative forms bound the number of these subspaces but not their heights, so they give no algorithm to find the solutions. We use the following effective version, posted by Alp\"oge on December~7, 2026, as a Lean~4 statement~\cite{Alp}; Appendix~\ref{app:lean} reproduces that statement verbatim. It bounds the height of a hyperplane containing each solution of large height, so that, by Lemma~\ref{lem:elementary}(a), these hyperplanes can be listed.

\begin{theorem}[{\cite[\texttt{EffectiveSubspace.lean}]{Alp}}]\label{thm:subspace}
Let $r\ge2$ and $R,t\in\N$, let $K$ be a number field of degree $d$, let $L=(L_1,\dots,L_R)$ be linear forms with $L_j\in K^r$, let $T\subset M_K^0$ be finite, and let $(f_I,f_F)$ be a frame for $(L,T)$. For every $x\in K^r\setminus\{0\}$ satisfying
\[
\Pi(L,T,f_I,f_F;x)\le\exp\Big(-\Big(r+\frac{1}{t+1}\Big)\,d\,h(x)\Big)
\]
and
\[
h(x)>\SB(r,R,d,t)\cdot\Big(1+h(L)+\log|\disc(K)|+\sum_{v\in T}\log N(\mathfrak{p}_v)\Big),
\]
there exists $y\in K^r\setminus\{0\}$ such that $y\cdot x=0$ and
\[
h(y)\le4^r(r+1)^2\big(1+h(L)\big).
\]
\end{theorem}

\subsection{Two elementary facts}\label{ss:elementary}

\begin{lemma}\label{lem:elementary}
Let $K$ be a number field of degree $d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Effective Northcott property.)} For every $r\ge1$ and every $B\ge0$, the set of projective points $[y]\in\mathbb{P}^{r-1}(K)$ with $h(y)\le B$ is finite, explicitly enumerable, and of cardinality explicitly bounded in terms of $r$, $d$ and $B$.
\item \emph{(Place-support bound.)} For every $\alpha\in K^\times$,
\begin{equation}\label{eq:placesupport}
\sum_{v\in S(\alpha)}\log N(\mathfrak{p}_v)\le d\,h(\alpha)+d\,h(\alpha^{-1})=2d\,h(\alpha).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $y\in K^r\setminus\{0\}$ with $h(y)\le B$. Choose $j$ with $y_j\ne0$ and normalize $y_j=1$; then $h(y_i)=h(1,y_i)\le h(y)\le B$ for every $i$. The primitive minimal polynomial $P_i\in\Z[X]$ of $y_i$ has degree at most $d$ and Mahler measure $M(P_i)\le\exp(dB)$, hence integer coefficients of absolute value at most $2^d\exp(dB)$. There are therefore finitely many candidates for each $y_i$, and they can be listed.

(b) For every $v\in S(\alpha)$ we have either $|\alpha|_v\le N(\mathfrak{p}_v)^{-1}$ or $|\alpha|_v\ge N(\mathfrak{p}_v)$, so $\log N(\mathfrak{p}_v)\le\log^+|\alpha|_v+\log^+|\alpha^{-1}|_v$. Summing over $v\in M_K^0$ gives~\eqref{eq:placesupport}.
\end{proof}

\section{Effective tools for sums of \texorpdfstring{$S$}{S}-units}\label{sec:tools}

We now state three consequences of Theorem~\ref{thm:subspace}: an effective $S$-unit theorem, an effective lower bound for sums of $S$-units in the spirit of Evertse~\cite{Evertse84}, and an effective form of Laurent's theorem~\cite{Laurent84} on intersections of subvarieties of $\Gm^N$ with finitely generated groups. The proofs of Theorems~\ref{thm:sunit}, \ref{thm:evertse} and~\ref{thm:laurent} are given in Appendix~\ref{app:tools}.

\begin{theorem}[Effective $S$-unit theorem]\label{thm:sunit}
Let $K$ be a number field of degree $d$, let $S\subset M_K^0$ be a finite set of finite places, let $m\ge2$, and let $a_1,\dots,a_m\in K^\times$ with $\max_ih(a_i)\le H_a$. There is an explicitly computable constant $B_{\mathrm{unit}}(m,d,\log|\disc(K)|,\Sigma_S,H_a)$, non-decreasing in each of its last three arguments, such that every solution $(x_1,\dots,x_m)\in(\mathcal{O}_{K,S}^\times)^m$ of
\begin{equation}\label{eq:sunit}
a_1x_1+\dots+a_mx_m=0
\end{equation}
having no proper non-empty vanishing subsum (that is, $\sum_{i\in I}a_ix_i\ne0$ for all $\emptyset\ne I\subsetneq\{1,\dots,m\}$) satisfies
\[
h(x_1,\dots,x_m)\le B_{\mathrm{unit}}(m,d,\log|\disc(K)|,\Sigma_S,H_a).
\]
\end{theorem}

\begin{theorem}[Effective lower bound for sums of $S$-units]\label{thm:evertse}
Let $K$ be a number field of degree $d$ with a fixed archimedean place $w_0\in M_K^\infty$, let $S_0\subset M_K^0$ be a finite set of finite places, let $\xi_1,\dots,\xi_p\in\mathcal{O}_{K,S_0}^\times$ with $\max_ih(\xi_i)\le H_\xi$, and let $c_1,\dots,c_q\in K^\times$ with $\max_jh(c_j)\le H_c$. For every rational $\varepsilon>0$ there is an explicitly computable threshold $H_0=H_0(q,K,S_0,H_\xi,H_c,p,\varepsilon)>0$ with the following property. Let $B\ge H_0$ be a real number and let $\mathbf{e}^{(1)},\dots,\mathbf{e}^{(q)}\in\Z^p$ satisfy $\max_{1\le j\le q}\|\mathbf{e}^{(j)}\|_\infty\le B$. Put $U_j:=c_j\prod_{i=1}^p\xi_i^{e^{(j)}_i}$ and assume $\sum_{j=1}^qU_j\ne0$. Then
\begin{equation}\label{eq:evertse}
\Big|\sum_{j=1}^qU_j\Big|_{w_0}\ge\Big(\max_{j\in J}|U_j|_{w_0}\Big)\cdot\exp(-\varepsilon B)
\end{equation}
for every non-empty subset $J\subseteq\{1,\dots,q\}$ that is minimal with respect to inclusion among the subsets with $\sum_{j\in J}U_j=\sum_{j=1}^qU_j$ (equivalently, for every $J$ obtained by deleting a maximal vanishing subsum).
\end{theorem}

\begin{remark}\label{rem:evertse}
Taking $B:=\max_{1\le j\le q}\|\mathbf{e}^{(j)}\|_\infty$, when this quantity is at least $H_0$, gives the usual form of such a lower bound. Allowing any upper bound $B\ge H_0$ covers at the same time exponent vectors with $\max_j\|\mathbf{e}^{(j)}\|_\infty<H_0\le B$; this is how Theorem~\ref{thm:evertse} is applied in Sections~\ref{sec:rank1} and~\ref{sec:rank2}.
\end{remark}

For a homomorphism $\psi\colon\Z^k\to(K^\times)^N$ and a character $\chi\in\Z^N$ of $\Gm^N$, we write $\chi\circ\psi$ for the map $\mathbf{a}\mapsto\psi(\mathbf{a})^{\chi}$, and we denote by $\overline{X}^{\mathrm{Zar}}$ the Zariski closure of a subset $X\subseteq\Gm^N$ and by $G^0$ the identity component of an algebraic group $G$.

\begin{theorem}[Effective Laurent theorem]\label{thm:laurent}
Let $K$ be a number field, explicitly presented over $\Q$, let $\Gamma\le(K^\times)^N$ be the subgroup generated by explicitly given elements $g_1,\dots,g_s\in(K^\times)^N$, and let $V=V(f_1,\dots,f_q)\subseteq\Gm^N$ be the subvariety defined by explicitly given Laurent polynomials $f_1,\dots,f_q\in K[X_1^{\pm1},\dots,X_N^{\pm1}]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an algorithm that outputs a finite list of cosets $(c_j,H_j)_{j=1}^\nu$, where each $c_j\in\Gamma$ is given by an exponent vector in $\Z^s$ and each $H_j\le\Gamma$ is given by a $\Z$-basis of its full exponent lattice $\{\mathbf{e}\in\Z^s:\ \prod_ig_i^{e_i}\in H_j\}$, such that
\[
V(K)\cap\Gamma=\bigcup_{j=1}^{\nu}c_jH_j\qquad\text{and}\qquad c_j\overline{H_j}^{\mathrm{Zar}}\subseteq V\quad\text{for all }j\in\{1,\dots,\nu\}.
\]
Equivalently, for every computable homomorphism $\psi\colon\Z^k\to(K^\times)^N$, the preimage $\{\mathbf{a}\in\Z^k:\ \psi(\mathbf{a})\in V\}$ is effectively computable as a finite union of affine sublattices $\bigcup_{t=1}^{\nu'}(\mathbf{w}_t+\Lambda_t)\subseteq\Z^k$. The numbers $\nu,\nu'$ and all height and exponent bounds involved are explicitly computable.
\item Let $G_\psi:=\overline{\psi(\Z^k)}^{\mathrm{Zar}}\subseteq\Gm^N$. If $G_\psi$ is a connected algebraic torus and $V\not\supseteq\psi(\Z^k)$, then $\rank(\Lambda_t)\le k-1$ for every $t$.
\item $G_\psi$ is connected if and only if the character relation lattice $\Lambda_{\mathrm{char}}:=\{\chi\in\Z^N:\ \chi\circ\psi\equiv1\}$ is saturated in $\Z^N$, that is, if and only if no character $\chi\in\Z^N$ maps $\psi(\Z^k)$ onto a nontrivial finite group of roots of unity (if $(\chi\circ\psi)^n\equiv1$ for some $n\ge1$, then $\chi\circ\psi\equiv1$). In general, $\Lambda_0:=\psi^{-1}(G_\psi^0)$ is an effectively computable sublattice of finite index in $\Z^k$, and the conclusion of~(b) holds on each coset $\mathbf{a}+\Lambda_0$ with $V\not\supseteq\psi(\mathbf{a}+\Lambda_0)$.
\end{enumerate}
\end{theorem}

\begin{example}\label{ex:disconnected}
Torsion-freeness of $\psi(\Z^k)$ alone does not suffice in Theorem~\ref{thm:laurent}(b). Over $\Q$, the homomorphism $\psi(n)=(2^n,(-1)^n)$ has infinite cyclic image, but $\overline{\psi(\Z)}^{\mathrm{Zar}}=\Gm\times\{\pm1\}$ is disconnected, and $V=\{X_2=1\}$ gives $\psi^{-1}(V)=2\Z$, of full rank~$1$.
\end{example}

\begin{remark}[Affine maps]\label{rem:affine}
We use Theorem~\ref{thm:laurent} for one Laurent polynomial $P\in K[z_1^{\pm1},\dots,z_N^{\pm1}]$. By~(a), the set $\{\mathbf{a}\in\Z^k:\ P(\psi(\mathbf{a}))=0\}$ is a computable finite union of affine sublattices $\mathbf{w}_t+\Lambda_t$ of $\Z^k$, $1\le t\le\nu'$; by~(b), if $G_\psi$ is connected and $P\circ\psi$ is not identically zero on $\Z^k$, every $\Lambda_t$ has rank at most $k-1$. If $\psi$ is affine, $\psi(\mathbf{a})=g\cdot\psi_0(\mathbf{a})$ with $\psi_0$ a homomorphism, we apply the theorem to $\psi_0$ and to the Laurent polynomial $\widetilde{P}(z):=P(gz)$, whose coefficients absorb the constant $g$.
\end{remark}

\section{Reduction to a normal form}\label{sec:reduction}

From now on $d$ denotes the dimension of the ambient space. We write
\[
R_\theta:=\begin{pmatrix}\cos\theta&-\sin\theta\\ \sin\theta&\cos\theta\end{pmatrix}\qquad(\theta\in\R),
\]
and $\Spec(M)$ for the set of eigenvalues of a square matrix $M$. The problems $\OMR{m}$, $\MRge{m}$ and $\MRinf$ are those of Problem~\ref{prob:omr}. In this section we reduce them to matrices of a special form and translate the existence of a suitable initial point into a semialgebraic condition on the powers of the eigenvalues.

\begin{lemma}[Normal form]\label{lem:normalform}
To prove Theorem~\ref{thm:main-rank1} or Theorem~\ref{thm:main-rank2} for $\OMR{m}$, it suffices to decide the analogue of $\OMR{m}$ for invertible diagonalizable matrices $M\in\mathrm{GL}_d(\Ralg)$ in real block-diagonal form
\[
M=\mathrm{diag}\big(\rho_1,\dots,\rho_a,\ r_1R_{\theta_1},\dots,r_bR_{\theta_b}\big),\qquad a+2b=d,
\]
where:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item every real eigenvalue $\rho_i\in\Ralg$ is positive;
\item every complex block has $r_j\in\Ralg$, $r_j>0$, and $\gamma_j:=e^{i\theta_j}\in\Qbar\cap\T$;
\item the multiplicative group generated by $\gamma_1,\dots,\gamma_b$ is torsion-free, so that the closure $T_\gamma:=\overline{\{\gamma^n:\ n\in\N\}}\subseteq\T^b$, where $\gamma=(\gamma_1,\dots,\gamma_b)$, is a connected computable compact real algebraic torus;
\item in the situation of Theorem~\ref{thm:main-rank1}, there exist a real algebraic number $r\ge1$ and integers $q_1,\dots,q_a$ and $q'_1,\dots,q'_b$ such that $\rho_i=r^{q_i}$ and $r_j=r^{q'_j}$, with $r=1$ when the moduli have rank $0$ and $r>1$ when they have rank $1$;
\item in the situation of part~(1) of Theorem~\ref{thm:main-rank2} (real spectrum, moduli of rank two), $b=0$ and there exist multiplicatively independent $\mu_1,\mu_2\in\Ralg$ with $\mu_1>1$, $\mu_2>0$, and integers $p_i,q_i\in\Z$ $(1\le i\le d)$ such that $\rho_i=\mu_1^{p_i}\mu_2^{q_i}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (The eigenvalue $0$).} Let $E:=\im(M)$. If $n_1=0$, the condition $M^0x=x\in T_1$ reduces the $m$-target problem $(S;T_1,\dots,T_m)$ to the $(m-1)$-target problem $(M(S\cap T_1);\,T_2\cap E,\dots,T_m\cap E)$ on $E$; if $m=1$ we simply test $S\cap T_1\ne\emptyset$ by Tarski--Seidenberg. If $n_1\ge1$, replacing every $n_j$ by $n_j-1$ reduces the problem to $(M(S);\,T_1\cap E,\dots,T_m\cap E)$ on $E$. Since $M$ is diagonalizable, $\R^d=\ker(M)\oplus E$, so $M|_E$ is invertible and diagonalizable. Replacing $\R^d$ by $E$ thus removes the eigenvalue~$0$.

\emph{Step 2 (A real eigenbasis).} We compute the eigenvalues of $M$ and a real basis of $\Ralg^d$ in which $M$ is block-diagonal with blocks $\rho_i$ and $r_jR_{\theta_j}$. Conjugating $S,T_1,\dots,T_m$ by the invertible change-of-basis matrix, which has entries in $\Ralg$, preserves semialgebraicity.

\emph{Step 3 (Torsion and denominators).} Using Masser's theorem, we compute a $\Z$-basis of the lattice $\Lambda_{\mathrm{mult}}\subseteq\Z^b$ of multiplicative relations of $(\gamma_1,\dots,\gamma_b)$ and the finite index $L_0:=[\Lambda_{\mathrm{mult}}^{\mathrm{sat}}:\Lambda_{\mathrm{mult}}]\ge1$. Similarly, we compute the lattice of multiplicative relations of the positive real moduli $|\lambda_i|$; this determines its rank (at most $1$, or $2$), explicit generators ($r$, or $\mu_1,\mu_2$), and a positive integer $D_0$ clearing all rational exponents, that is, $|\lambda_i|^{D_0}=r^{q_i}$, respectively $|\lambda_i|^{D_0}=\mu_1^{p_i}\mu_2^{q_i}$, with integer exponents. Since $L_0$ annihilates the finite group $\Lambda^{\mathrm{sat}}_{\mathrm{mult}}/\Lambda_{\mathrm{mult}}$, the lattice of multiplicative relations of $(\gamma_1^{L_0},\dots,\gamma_b^{L_0})$ is $\Lambda^{\mathrm{sat}}_{\mathrm{mult}}$, which is saturated, so these numbers generate a torsion-free group. Set $L:=2L_0D_0$. Then $M^L$ satisfies (1)--(5); if $\mu_1<1$ in~(5), we replace $\mu_1$ by $\mu_1^{-1}>1$ and negate all $p_i$.

We split $(n_1,\dots,n_m)$ over all $L^m$ residue tuples $(s_1,\dots,s_m)\in\{0,\dots,L-1\}^m$ by writing $n_j=Lk_j+s_j$; this replaces $M$ by $M^L$ and $T_j$ by $M^{-s_j}T_j$. The ordering $0\le n_1<\dots<n_m$ becomes
\[
0\le k_1\mathrel{\triangleleft_1}k_2\mathrel{\triangleleft_2}\cdots\mathrel{\triangleleft_{m-1}}k_m,
\]
where $\triangleleft_j$ is $\le$ if $s_j<s_{j+1}$ and $<$ if $s_j\ge s_{j+1}$. Splitting each $\le$ into $<$ or $=$, and merging the targets $M^{-s_j}T_j$ and $M^{-s_{j+1}}T_{j+1}$ into their intersection whenever $k_j=k_{j+1}$ (which decreases $m$), we obtain a finite disjunction of instances of $\OMR{m'}$ with $m'\le m$ for the matrix $M^L$.
\end{proof}

\begin{lemma}[Projection onto the scale and torus coordinates]\label{lem:projection}
Assume that $M$ is in the normal form of Lemma~\ref{lem:normalform}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the situation of Theorem~\ref{thm:main-rank1} \textup{(}$|\lambda_i|=r^{q_i}$ with $q_i\in\Z$ and $r\ge1$\textup{)}, there is an effectively computable semialgebraic set $\mathcal{W}\subseteq\R_{>0}^m\times T_\gamma^m$ \textup{(}or $\mathcal{W}\subseteq T_\gamma^m$ when $r=1$\textup{)} such that for all integers $0\le n_1<\dots<n_m$,
\[
\Big(\exists x\in S\ \ \bigwedge_{j=1}^mM^{n_j}x\in T_j\Big)\iff\big(r^{n_1},\dots,r^{n_m};\ \gamma^{n_1},\dots,\gamma^{n_m}\big)\in\mathcal{W}.
\]
\item In the situation of part~(1) of Theorem~\ref{thm:main-rank2} \textup{(}real spectrum, $\rho_i=\mu_1^{p_i}\mu_2^{q_i}$ with $p_i,q_i\in\Z$\textup{)}, for arbitrary $d\ge2$, there is an effectively computable semialgebraic set $\mathcal{W}\subseteq\R_{>0}^{2m}$ such that for all integers $0\le n_1<\dots<n_m$,
\[
\Big(\exists x\in S\ \ \bigwedge_{j=1}^mM^{n_j}x\in T_j\Big)\iff\big(\mu_1^{n_1},\mu_2^{n_1},\dots,\mu_1^{n_m},\mu_2^{n_m}\big)\in\mathcal{W}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
In case~(1), identify $\T^b$ with $\{(c_1,s_1,\dots,c_b,s_b)\in\R^{2b}:\ c_k^2+s_k^2=1\}$. The algebraic torus $T_\gamma\subseteq\T^b$ is cut out by the characters in a computable basis of $\Lambda_{\mathrm{mult}}^{\mathrm{sat}}$. For $(t,u)\in\R_{>0}\times T_\gamma$ set
\[
Y(t,u):=\mathrm{diag}\big(t^{q_1},\dots,t^{q_a},\ t^{q'_1}R(c_1,s_1),\dots,t^{q'_b}R(c_b,s_b)\big),\qquad R(c,s):=\begin{pmatrix}c&-s\\ s&c\end{pmatrix}.
\]
Every entry of $Y(t,u)$ is a rational function of $(t,c,s)$ whose denominator is a power of $t>0$, and $Y(r^n,\gamma^n)=M^n$ for all $n\in\N$. Eliminating $x\in\R^d$ from $\exists x\in S\ \bigwedge_{j=1}^mY(t_j,u_j)x\in T_j$ by Tarski--Seidenberg yields $\mathcal{W}\subseteq\R_{>0}^m\times T_\gamma^m$ (with $t_j=1$ when $r=1$).

In case~(2), set $Y(\xi_j,\eta_j):=\mathrm{diag}\big(\xi_j^{p_1}\eta_j^{q_1},\dots,\xi_j^{p_d}\eta_j^{q_d}\big)$. Every entry is a Laurent monomial in $(\xi_j,\eta_j)\in\R_{>0}^2$, and $Y(\mu_1^{n_j},\mu_2^{n_j})=M^{n_j}$. Eliminating $x\in\R^d$ by Tarski--Seidenberg yields $\mathcal{W}\subseteq\R_{>0}^{2m}$, in the same way for every dimension $d\ge2$.
\end{proof}

\section{Eigenvalue moduli of rank at most one}\label{sec:rank1}

We prove Theorem~\ref{thm:main-rank1} by a single lexicographic induction, which covers both the case $r=1$, where no scale variables occur, and the case $r>1$. We begin with a density statement for compact abelian groups.

\begin{lemma}\label{lem:density}
Let $H$ be a compact abelian group, let $\phi\colon\Z^p\to H$ be a homomorphism with dense image, and let $C\subseteq\R^p$ be a non-empty polyhedron whose recession cone $\rec(C)$ has non-empty interior in $\R^p$. Then $\phi(C\cap\Z^p)$ is dense in $H$.
\end{lemma}

\begin{proof}
Let $U$ be an open neighborhood of $1_H$, and choose a symmetric open neighborhood $V$ of $1_H$ with $V\cdot V\subseteq U$. Since $H$ is compact and $\phi(\Z^p)$ is dense, finitely many translates $\phi(\mathbf{z})V$, $\mathbf{z}\in F$, with $F\subset\Z^p$ finite, cover $H$. Pick $R\in\N$ with $F\subseteq[-R,R]^p$. Because $\rec(C)$ contains a non-empty open cone, $C$ contains an integer cube $\mathbf{x}_0+[-R,R]^p$ for some $\mathbf{x}_0\in\Z^p$. For every $g\in H$ there is $\mathbf{z}\in F$ with $\phi(\mathbf{x}_0)^{-1}g\in\phi(\mathbf{z})V$, so $\phi(\mathbf{x}_0+\mathbf{z})\in gV^{-1}=gV\subseteq gU$, and $\mathbf{x}_0+\mathbf{z}\in C\cap\Z^p$.
\end{proof}

\begin{proposition}[Decision procedure for moduli of rank at most one]\label{prop:rank1}
Fix a real algebraic number $r>1$ \textup{(}or $r=1$ when $k=0$\textup{)} and a number field $K$. Consider an instance $\mathcal{I}=(k,p,T,\phi,L,C,\mathcal{W})$ consisting of:
\begin{enumerate}[label=\textup{(\roman*)}]
\item integers $k\ge0$, the number of scale variables, and $p\ge0$, the number of torus variables;
\item a computable coset $T=g_0\cdot T_0\subseteq\T^D$ of a connected compact algebraic subtorus $T_0\subseteq\T^D$, where $\Delta:=\dim_\R T_0$ and $g_0\in(\T\cap K)^D$ (in this section $T$ always denotes this coset; the target is $\mathcal{W}$);
\item a computable affine homomorphism $\phi\colon\Z^{k+p}\to T$ of the form $\phi(\mathbf{a},\mathbf{b})=g_0\cdot\phi_0(\mathbf{a},\mathbf{b})$, where $\phi_0\colon\Z^{k+p}\to T_0\cap K^D$ is a homomorphism;
\item a computable affine map $L(\mathbf{a})=\ell_0+A_L\mathbf{a}\colon\Z^k\to\Z^m$, which defines the scales $\mathbf{t}(\mathbf{a})=(r^{L_1(\mathbf{a})},\dots,r^{L_m(\mathbf{a})})\in\R_{>0}^m$ \textup{(}when $k=0$, $L\equiv\ell_0$ and the scales are the constant vector $r^{\ell_0}$\textup{)};
\item a computable closed rational polyhedron $C\subseteq\R^{k+p}$; and
\item a computable semialgebraic set $\mathcal{W}\subseteq\R_{>0}^m\times T$.
\end{enumerate}
Then it is decidable whether there exists $(\mathbf{a},\mathbf{b})\in C\cap\Z^{k+p}$ such that
\begin{equation*}
\big(\mathbf{t}(\mathbf{a}),\ \phi(\mathbf{a},\mathbf{b})\big)\in\mathcal{W}.\tag{$\star$}\label{eq:star}
\end{equation*}
\end{proposition}

\begin{proof}
We argue by well-founded induction on $(k,p,\Delta)\in\N^3$, ordered lexicographically. Steps~1--3 apply to every instance, Step~4 treats the case $k=0$, and Steps~5--9 treat the case $k\ge1$, in which $r>1$. Enlarging $K$, we assume that it contains $r$, $i$, the coordinates of $g_0$ and the coefficients of the polynomials defining $\mathcal{W}$.

We shall repeatedly restrict an instance to an affine lattice $\mathbf{w}+\Lambda\subseteq\Z^{k+p}$. The sublattice $\Lambda\cap(\{0\}^k\times\Z^p)$, of some rank $p'\le p$, is saturated in $\Lambda$, and the image of $\Lambda$ in $\Z^k$ has some rank $k'\le k$. We choose a $\Z$-basis of $\Lambda$ consisting of a basis of $\Lambda\cap(\{0\}^k\times\Z^p)$ and $k'$ complementary vectors, and identify $\mathbf{w}+\Lambda$ with $\Z^{k'+p'}$ accordingly. In the new coordinates $\mathbf{a}$ depends only on the first $k'$ coordinates, so the scales remain of the form $r^{L'(\cdot)}$ for an affine map $L'$, $\phi$ restricts to an affine homomorphism, and $C$ pulls back to a closed rational polyhedron. We refer to this as \emph{parametrizing $\mathbf{w}+\Lambda$ compatibly}. The same applies to Presburger pieces $P\cap(\mathbf{w}+\Lambda)$, with $P$ in place of $C$.

\smallskip\noindent\emph{Step 1 (Integer feasibility).} We test whether $C\cap\Z^{k+p}=\emptyset$ by integer linear programming; if so, the answer is no.

\smallskip\noindent\emph{Step 2 (Closure of the torus part).} Using Masser's theorem we compute the closure
\[
\overline{\phi(\Z^{k+p})}=\bigcup_{i=1}^hg'_iT'_0\subseteq T,
\]
where $T'_0\subseteq T_0$ is a connected compact algebraic subtorus of dimension $\Delta'\le\Delta$.

If $\Delta'<\Delta$, the sublattice $\Lambda':=\phi_0^{-1}(T'_0)\subseteq\Z^{k+p}$ has finite index, and $\Z^{k+p}$ splits into $h$ cosets $\mathbf{w}_i+\Lambda'$, each of which is mapped densely into the connected coset $g'_iT'_0$. Since $[\Z^{k+p}:\Lambda']<\infty$, the lattice $\Lambda'\cap(\{0\}^k\times\Z^p)$ has rank $p$ and the image of $\Lambda'$ in $\Z^k$ has rank $k$. Parametrizing each coset compatibly yields $h$ instances with $(k,p,\Delta')<_{\mathrm{lex}}(k,p,\Delta)$, which we decide recursively.

If $\Delta'=\Delta$, then $T'_0=T_0$, because $T_0$ is connected and $\dim T'_0=\dim T_0$; hence $h=1$ and $\overline{\phi(\Z^{k+p})}=T$, which we assume from now on.

Write $\mathbf{t}(\mathbf{a})=r^{\ell_0}\cdot r^{A_L\mathbf{a}}$ coordinatewise and $\phi=g_0\cdot\phi_0$, and let
\[
\psi_0(\mathbf{a},\mathbf{b}):=\big(r^{A_L\mathbf{a}},\ \phi_0(\mathbf{a},\mathbf{b})\big),
\]
a homomorphism $\Z^{k+p}\to\Gm^{m+D}(K(r))$. The affine constants $r^{\ell_0}$ and $g_0$ are absorbed into the coefficients of each Laurent polynomial below, as in Remark~\ref{rem:affine}.

\emph{Claim 1. The Zariski closure $\overline{\psi_0(\Z^{k+p})}^{\mathrm{Zar}}$ is a connected algebraic torus.} Let $\chi=(\mathbf{c},\mathbf{d})\in\Z^m\times\Z^D$ satisfy $(\chi\circ\psi_0)^q\equiv1$ for some $q\ge1$. Since $|\phi_0(\mathbf{a},\mathbf{b})^{\mathbf{d}}|=1$ and roots of unity have modulus $1$, we get $r^{\mathbf{c}\cdot A_L\mathbf{a}}=|\chi(\psi_0(\mathbf{a},\mathbf{b}))|=1$ for all $\mathbf{a}$ (for $k=0$ there is no scale part), so $\chi\circ\psi_0=\phi_0^{\mathbf{d}}$ and $(\phi_0^{\mathbf{d}})^q\equiv1$. Hence $u\mapsto u^{\mathbf{d}}$ maps the dense subgroup $\phi_0(\Z^{k+p})$ of $T_0$ into the finite set of $q$-th roots of unity; by continuity it maps $T_0$ into that finite set, and since $T_0$ is connected and contains $1$, we have $u^{\mathbf{d}}\equiv1$ on $T_0$. Thus $\chi\circ\psi_0\equiv1$, the character relation lattice of $\psi_0$ is saturated, and the Zariski closure is connected by Theorem~\ref{thm:laurent}(c).

\smallskip\noindent\emph{Step 3 (Elimination of equations).} We write $\mathcal{W}$ as a computable finite union of basic semialgebraic sets
\[
\mathcal{B}=\Big\{(\mathbf{t},u)\in\R_{>0}^m\times T:\ P_1(\mathbf{t},u)=\dots=P_{n_=}(\mathbf{t},u)=0,\ R_1(\mathbf{t},u)>0,\dots,R_{n_>}(\mathbf{t},u)>0\Big\},
\]
where $P_i,R_j\in K[t_1^{\pm1},\dots,t_m^{\pm1},u_1,\bar u_1,\dots,u_D,\bar u_D]$ take real values on $\R_{>0}^m\times\T^D$, identifying $\T$ with the unit circle of $\R^2=\C$, so that $\bar u_j=u_j^{-1}$ on $\T^D$. We decide~\eqref{eq:star} for each basic piece $\mathcal{B}$ separately.

If $n_=\ge1$, we apply Theorem~\ref{thm:laurent}, in the form of Remark~\ref{rem:affine}, to the equation $P_1(\mathbf{t}(\mathbf{a}),\phi(\mathbf{a},\mathbf{b}))=0$ on $\Z^{k+p}$.
\begin{itemize}
\item If $P_1(\mathbf{t}(\mathbf{a}),\phi(\mathbf{a},\mathbf{b}))$ vanishes identically on $\Z^{k+p}$, we drop the equation $P_1=0$, and we repeat until all remaining equations are non-trivial.
\item Otherwise, because $\overline{\psi_0(\Z^{k+p})}^{\mathrm{Zar}}$ is connected (Claim~1), Theorem~\ref{thm:laurent} applied to $\psi_0$ and to $P_1$, with the affine constants absorbed into its coefficients, computes finitely many affine sublattices $\mathbf{w}_t+\Lambda_t\subseteq\Z^{k+p}$, $t=1,\dots,\nu'$, with $\rank(\Lambda_t)\le k+p-1$. We parametrize each $\mathbf{w}_t+\Lambda_t$ compatibly, with $p'$ torus variables and $k'$ scale variables. Since $k'+p'=\rank(\Lambda_t)<k+p$, either $k'<k$, or $k'=k$ and $p'<p$, so $(k,p,\Delta)$ decreases strictly. We pull back $C$ and decide the resulting instances recursively.
\end{itemize}
Henceforth $n_==0$: every constraint in $\mathcal{B}$ is a strict inequality $R_1(\mathbf{t},u)>0,\dots,R_{n_>}(\mathbf{t},u)>0$, so $\mathcal{B}$ is open in $\R_{>0}^m\times T$. If also $n_>=0$, then $\mathcal{B}=\R_{>0}^m\times T$, and the answer is yes, since $C\cap\Z^{k+p}\ne\emptyset$ by Step~1.

\smallskip\noindent\emph{Step 4 (The case $k=0$).} Here $\mathbf{b}\in C\cap\Z^p$, $\overline{\phi(\Z^p)}=T$, and the scales are the constant vector $\mathbf{t}_0:=r^{\ell_0}$; we replace $\mathcal{B}$ by its slice $\{u\in T:\ (\mathbf{t}_0,u)\in\mathcal{B}\}$, an open subset of $T$.
\begin{enumerate}[label=(\alph*)]
\item We compute the recession cone $\rec(C)\subseteq\R^p$, its rational span $V_{\mathrm{rec}}:=\spn_\Q(\rec(C))\subseteq\Q^p$, and the saturated sublattice $\Lambda_{\mathrm{rec}}:=\Z^p\cap V_{\mathrm{rec}}$, of rank $p_{\mathrm{rec}}\le p$.
\item The image of $C\cap\Z^p$ in $\Z^p/\Lambda_{\mathrm{rec}}$ is bounded, hence a finite computable set of cosets $\mathbf{b}_1+\Lambda_{\mathrm{rec}},\dots,\mathbf{b}_{N'}+\Lambda_{\mathrm{rec}}$. If $p_{\mathrm{rec}}<p$, we split into these cosets, which decreases $p$ to $p_{\mathrm{rec}}$, and decide recursively.
\item Now $p_{\mathrm{rec}}=p$, so $\rec(C)$ has non-empty interior in $\R^p$. We decide whether $\mathcal{B}\cap T\ne\emptyset$ by Tarski--Seidenberg. If $\mathcal{B}\cap T\ne\emptyset$, it is a non-empty open subset of $T$; by Lemma~\ref{lem:density}, applied to $T_0$ and $\phi_0$ and translated by $g_0$, the set $\phi(C\cap\Z^p)$ is dense in $T$ and therefore meets $\mathcal{B}\cap T$, so the answer is yes. If $\mathcal{B}\cap T=\emptyset$, the answer is no.
\end{enumerate}

\smallskip\noindent\emph{Step 5 (Vertical recession directions).} From now on $k\ge1$ and $r>1$. Let
\[
R_{\mathrm{vert}}:=\{\mathbf{w}\in\R^p:\ (\mathbf{0},\mathbf{w})\in\rec(C)\},\qquad V_{\mathrm{vert}}:=\spn_\Q(R_{\mathrm{vert}})\subseteq\Q^p,\qquad\Lambda_{\mathrm{vert}}:=\Z^p\cap V_{\mathrm{vert}},
\]
and let $p_v$ be the rank of $\Lambda_{\mathrm{vert}}$.

Suppose $p_v\ge1$. We split $\Z^p=\Lambda_{\mathrm{comp}}\oplus\Lambda_{\mathrm{vert}}$, with $p_c:=p-p_v<p$, and write $\mathbf{b}=(\mathbf{b}_c,\mathbf{b}_v)$ accordingly. Using Masser's theorem we compute the compact semialgebraic subgroup
\[
H_{\mathrm{vert}}:=\overline{\phi_0(\mathbf{0},\Lambda_{\mathrm{vert}})}=\bigcup_{j=1}^h\phi_0(\mathbf{0},\mathbf{v}_j)\,T_{\mathrm{vert}}\subseteq T_0,
\]
a finite union of $h$ cosets of a connected subtorus $T_{\mathrm{vert}}\subseteq T_0$. Let $\Pi:=\mathrm{proj}_{\mathbf{a},\mathbf{b}_c}(C\cap\Z^{k+p})$; by Presburger projection, $\Pi$ is a computable finite union of pieces $P_i\cap(\mathbf{w}_i+\Lambda_i)$ in $\Z^{k+p_c}$, with $P_i$ a closed rational polyhedron. For every $(\mathbf{a},\mathbf{b}_c)\in\Pi$ the vertical fiber $C_{\mathbf{a},\mathbf{b}_c}:=\{\mathbf{b}_v\in\R^{p_v}:\ (\mathbf{a},\mathbf{b}_c,\mathbf{b}_v)\in C\}$ is non-empty and its recession cone is $R_{\mathrm{vert}}$, which has non-empty interior in $\R^{p_v}$. By Lemma~\ref{lem:density}, applied to the compact abelian group $H_{\mathrm{vert}}$,
\[
\overline{\phi\big(\mathbf{a},\mathbf{b}_c,C_{\mathbf{a},\mathbf{b}_c}\cap\Z^{p_v}\big)}=\phi(\mathbf{a},\mathbf{b}_c,\mathbf{0})\cdot H_{\mathrm{vert}}.
\]
Because $\mathcal{B}$ is open, \eqref{eq:star} has a solution $(\mathbf{a},\mathbf{b})\in C\cap\Z^{k+p}$ if and only if there exists $(\mathbf{a},\mathbf{b}_c)\in\Pi$ such that $(\mathbf{t}(\mathbf{a}),\phi(\mathbf{a},\mathbf{b}_c,\mathbf{0}))$ lies in the computable semialgebraic set
\[
\mathcal{B}_{\mathrm{vert}}:=\Big\{(\mathbf{t},u)\in\R_{>0}^m\times T:\ \exists v\in H_{\mathrm{vert}}\ \ (\mathbf{t},u\cdot v)\in\mathcal{B}\Big\}.
\]
Parametrizing each piece $P_i\cap(\mathbf{w}_i+\Lambda_i)$ compatibly, now with respect to $\Lambda_i\cap(\{0\}^k\times\Z^{p_c})$, and replacing $\phi$ by $(\mathbf{a},\mathbf{b}_c)\mapsto\phi(\mathbf{a},\mathbf{b}_c,\mathbf{0})$, $C$ by $P_i$ and $\mathcal{W}$ by $\mathcal{B}_{\mathrm{vert}}$, produces instances with $(k',p'_c)\le_{\mathrm{lex}}(k,p_c)<_{\mathrm{lex}}(k,p)$, which we decide recursively.

Henceforth $R_{\mathrm{vert}}=\{0\}$. By the Minkowski--Weyl decomposition of $C$ there is an explicitly computable constant $M_C\ge1$ such that
\begin{equation}\label{eq:bound-b}
\|\mathbf{b}\|_\infty\le M_C\big(\|\mathbf{a}\|_\infty+1\big)\qquad\text{for every }(\mathbf{a},\mathbf{b})\in C.
\end{equation}

\smallskip\noindent\emph{Step 6 (Kernel reduction and expansion in powers of $r$).} If $\ker(A_L)\cap\Z^k\ne\{0\}$, we move a $\Z$-basis of $\ker(A_L)\cap\Z^k$ from $\mathbf{a}$ into $\mathbf{b}$; this decreases $k$, and we decide the new instance recursively. Thus we may assume that $A_L\colon\Z^k\to\Z^m$ is injective.

Let $\Lambda_{T_0}:=\{\mathbf{e}\in\Z^D:\ z^{\mathbf{e}}=1\ \forall z\in T_0\}$ be the character relation lattice of the connected torus $T_0$, which is computable by Masser's theorem. We expand every $R_\ell(\mathbf{t}(\mathbf{a}),u)$, $\ell=1,\dots,n_>$, on $u=g_0z\in g_0T_0=T$ in powers of $r$, reducing all character exponents $\mu\in\Z^D$ modulo $\Lambda_{T_0}$; we absorb $g_0^\mu$ into the coefficient, merge identical classes $\mu\bmod\Lambda_{T_0}$, and drop zero merged coefficients. This gives
\begin{equation}\label{eq:expansion}
R_\ell(\mathbf{t}(\mathbf{a}),g_0z)=\sum_{\alpha\in\mathcal{M}_\ell}c_{\ell,\alpha}(g_0z)\,r^{\alpha\cdot\mathbf{a}},\qquad c_{\ell,\alpha}(g_0z)=\sum_{\mu\in\mathcal{U}_{\ell,\alpha}}c_{\ell,\alpha,\mu}\,z^\mu,
\end{equation}
where $\mathcal{M}_\ell\subset\Z^k$ is finite, the characters $z^\mu$, $\mu\in\mathcal{U}_{\ell,\alpha}$, are pairwise distinct on $T_0$, and every $c_{\ell,\alpha,\mu}\in K^\times$ is nonzero. By linear independence of distinct characters on $T_0$, every $\alpha\in\mathcal{M}_\ell$ has $c_{\ell,\alpha}|_T\not\equiv0$. If some $\mathcal{M}_\ell$ is empty, the answer is no.

Let $\mathcal{M}:=\bigcup_{\ell=1}^{n_>}\mathcal{M}_\ell$ and set
\[
\mathcal{D}:=\big\{\alpha-\alpha':\ \alpha,\alpha'\in\mathcal{M},\ \alpha\ne\alpha'\big\}\subset\Z^k\setminus\{\mathbf{0}\},\qquad N:=|\mathcal{D}|.
\]

\smallskip\noindent\emph{Step 7 (Clustering of exponents).} Let $\mathcal{X}_{\mathrm{inv}}$ be the set of invertible $k\times k$ matrices with rows in $\mathcal{D}$, and let $\mathcal{S}$ be the set of $s\times k$ matrices of full row rank with rows in $\mathcal{D}$, for $1\le s\le k-1$. For $V\in\mathcal{S}$ and $\mathbf{v}$ in the row space $\mathrm{row}(V)$, let $V_{\mathrm{basis}}^{-1}\mathbf{v}$ denote the coordinate vector of $\mathbf{v}$ with respect to the rows of $V$. We fix the explicitly computable constants
\[
\eta_0:=\frac{1}{4\max_{X\in\mathcal{X}_{\mathrm{inv}}}\|X^{-1}\|_\infty+4}\in\Q_{>0},\qquad A:=\Big\lceil 4\max_{V\in\mathcal{S}}\ \max_{\mathbf{v}\in\mathcal{D}\cap\mathrm{row}(V)}\|V_{\mathrm{basis}}^{-1}\mathbf{v}\|_1\Big\rceil+10\in\Z_{>0},
\]
where a maximum over an empty set is taken to be $0$ (if $\mathcal{X}_{\mathrm{inv}}$ is empty, then $\dim\spn_\Q(\mathcal{D})\le k-1$ automatically). Define $\tau_t(\mathbf{a}):=\frac{\eta_0}{A^t}\|\mathbf{a}\|_\infty$ for $t=0,1,\dots,N+1$. Since $|\mathcal{D}|=N$ while the $N+1$ intervals $(\tau_t(\mathbf{a}),\tau_{t-1}(\mathbf{a})]$, $t=1,\dots,N+1$, are disjoint, the pigeonhole principle yields, for every $\mathbf{a}\in\Z^k\setminus\{\mathbf{0}\}$, a level $t\in\{1,\dots,N+1\}$ such that
\begin{equation}\label{eq:pigeonhole}
|\mathbf{v}\cdot\mathbf{a}|\notin\big(\tau_t(\mathbf{a}),\ \tau_{t-1}(\mathbf{a})\big]\qquad\text{for every }\mathbf{v}\in\mathcal{D}.
\end{equation}
Set $W_{\mathrm{near}}:=\spn_\Q\{\mathbf{v}\in\mathcal{D}:\ |\mathbf{v}\cdot\mathbf{a}|\le\tau_t(\mathbf{a})\}\subseteq\Q^k$ and $d_{\mathrm{near}}:=\dim_\Q W_{\mathrm{near}}$.
\begin{itemize}
\item \emph{Dimension bound: $d_{\mathrm{near}}\le k-1$.} If $d_{\mathrm{near}}=k$, some $X\in\mathcal{X}_{\mathrm{inv}}$ satisfies $\|X\mathbf{a}\|_\infty\le\tau_t(\mathbf{a})\le\eta_0\|\mathbf{a}\|_\infty$, which gives $\|\mathbf{a}\|_\infty\le\|X^{-1}\|_\infty\eta_0\|\mathbf{a}\|_\infty\le\frac14\|\mathbf{a}\|_\infty$, impossible for $\mathbf{a}\ne\mathbf{0}$.
\item \emph{Gap separation.} Every $\mathbf{v}\in\mathcal{D}\cap W_{\mathrm{near}}$ satisfies $|\mathbf{v}\cdot\mathbf{a}|\le\frac{A}{4}\tau_t(\mathbf{a})=\frac14\tau_{t-1}(\mathbf{a})$, while every $\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}$ satisfies $|\mathbf{v}\cdot\mathbf{a}|>\tau_{t-1}(\mathbf{a})$.
\end{itemize}

\smallskip\noindent\emph{Step 8 (Comparison of dominant and subdominant terms).} For each $\ell$, the dominant exponent $\alpha^*_\ell\in\mathcal{M}_\ell$ is fixed in~(b) below, as a maximizer of $\alpha\cdot\mathbf{a}$ over $\mathcal{M}_\ell$. For $\beta\in\mathcal{M}_\ell$ consider the monomials
\[
\Theta_{\ell,\beta,\mu}:=c_{\ell,\beta,\mu}\,z^\mu\,r^{-(\alpha^*_\ell-\beta)\cdot\mathbf{a}}.
\]
Evaluated at $z=\phi_0(\mathbf{a},\mathbf{b})$, each $\Theta_{\ell,\beta,\mu}$ is a fixed coefficient times a product of powers of $r$ and of the coordinates of the images under $\phi_0$ of the standard basis vectors. These are $S_0$-units for the finite set $S_0$ of finite places of $K$ at which one of them is not a unit, and, by~\eqref{eq:bound-b} and $\|\mathbf{a}\|_\infty\ge1$, the exponent vector has norm at most $B_1\|\mathbf{a}\|_\infty$, for an explicitly computable $B_1\ge1$. Set
\[
\varepsilon_*:=\frac{\eta_0\omega_r}{4B_1A^{N+1}}\in\Q_{>0},\qquad c_{\min}:=\min_{\ell,\alpha,\mu}|c_{\ell,\alpha,\mu}|>0,\qquad C_{\mathrm{tail}}:=\max_\ell\sum_{\alpha,\mu}|c_{\ell,\alpha,\mu}|,
\]
where $\omega_r\in\Q$, $0<\omega_r\le\log r$, is an explicit rational minorant, and let $H_0$ be the maximum of the computable thresholds of Theorem~\ref{thm:evertse} (with $\varepsilon=\varepsilon_*$) over all $\ell$, all $\alpha^*_\ell\in\mathcal{M}_\ell$, and all subspaces $W_{\mathrm{near}}$ spanned by subsets of $\mathcal{D}$. We pick an explicit integer $N_1\ge\max(H_0,1)$ such that
\begin{equation}\label{eq:N1}
r^{\frac{\eta_0}{2A^N}N_1}>\frac{C_{\mathrm{tail}}}{c_{\min}}.
\end{equation}
We cover $C\cap\Z^{k+p}$ by the following finitely many pieces, which may overlap.
\begin{enumerate}[label=(\alph*)]
\item \emph{Bounded scales, $\|\mathbf{a}\|_\infty<N_1$.} There are finitely many such $\mathbf{a}\in\Z^k$; for each of them we substitute $\mathbf{t}(\mathbf{a})$ into $\mathcal{B}$, which yields an instance with $k=0$, decided recursively.
\item \emph{Large scales, $\|\mathbf{a}\|_\infty\ge N_1$.} We split over the finitely many choices of
\begin{itemize}
\item a maximizing coordinate $i_0\in\{1,\dots,k\}$ and a sign $s_0\in\{\pm1\}$ with $\|\mathbf{a}\|_\infty=s_0a_{i_0}\ge N_1$;
\item a level $t\in\{1,\dots,N+1\}$;
\item a proper rational subspace $W_{\mathrm{near}}\subsetneq\Q^k$ spanned by a subset of $\mathcal{D}$ (so $d_{\mathrm{near}}\le k-1$);
\item maximizers $\alpha^*_\ell\in\mathcal{M}_\ell$, $\ell=1,\dots,n_>$, with $(\alpha^*_\ell-\beta)\cdot\mathbf{a}\ge0$ for all $\beta\in\mathcal{M}_\ell$;
\item signs $\sigma_{\mathbf{v}}\in\{\pm1\}$ of $\mathbf{v}\cdot\mathbf{a}$ for all $\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}$.
\end{itemize}
Each such tuple cuts out a computable closed rational polyhedron $C'\subseteq C$, defined by adjoining the inequalities
\begin{itemize}
\item $s_0a_{i_0}\ge N_1$ and $|a_i|\le s_0a_{i_0}$ for all $i$;
\item $|\mathbf{v}\cdot\mathbf{a}|\le\frac{\eta_0}{4A^{t-1}}s_0a_{i_0}$, which is the gap bound $\frac14\tau_{t-1}(\mathbf{a})$, for every $\mathbf{v}\in\mathcal{D}\cap W_{\mathrm{near}}$;
\item $q_t\sigma_{\mathbf{v}}(\mathbf{v}\cdot\mathbf{a})\ge p_ts_0a_{i_0}+1$ for every $\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}$, where $\frac{\eta_0}{A^{t-1}}=p_t/q_t$; on $\Z^k$ this is equivalent to $\sigma_{\mathbf{v}}(\mathbf{v}\cdot\mathbf{a})>\frac{\eta_0}{A^{t-1}}s_0a_{i_0}$;
\item $(\alpha^*_\ell-\beta)\cdot\mathbf{a}\ge0$ for all $\ell$ and all $\beta\in\mathcal{M}_\ell$.
\end{itemize}
Every $(\mathbf{a},\mathbf{b})\in C\cap\Z^{k+p}$ with $\|\mathbf{a}\|_\infty\ge N_1$ lies in at least one such $C'$. On $C'$ we write
\[
r^{-\alpha^*_\ell\cdot\mathbf{a}}R_\ell(\mathbf{t}(\mathbf{a}),u)=\underbrace{\sum_{\substack{\beta\in\mathcal{M}_\ell\\ \alpha^*_\ell-\beta\in W_{\mathrm{near}}}}c_{\ell,\beta}(u)\,r^{-(\alpha^*_\ell-\beta)\cdot\mathbf{a}}}_{Q_\ell(\mathbf{a},u)}+\underbrace{\sum_{\substack{\beta\in\mathcal{M}_\ell\\ \alpha^*_\ell-\beta\notin W_{\mathrm{near}}}}c_{\ell,\beta}(u)\,r^{-(\alpha^*_\ell-\beta)\cdot\mathbf{a}}}_{E_\ell(\mathbf{a},u)}.
\]
By the inequalities defining $C'$, we have $|E_\ell(\mathbf{a},u)|\le C_{\mathrm{tail}}\,r^{-\tau_{t-1}(\mathbf{a})}$.
\end{enumerate}

Let $(\mathbf{a},\mathbf{b})\in C'\cap\Z^{k+p}$ and $\ell\in\{1,\dots,n_>\}$.
\begin{itemize}
\item \emph{If $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))\ne0$.} Every nonzero monomial $\Theta_{\ell,\beta,\mu}$ in $Q_\ell$ has $|z^\mu|=1$, since $z\in T_0\subseteq\T^D$, and $0\le(\alpha^*_\ell-\beta)\cdot\mathbf{a}\le\frac14\tau_{t-1}(\mathbf{a})$; hence $|\Theta_{\ell,\beta,\mu}|\ge c_{\min}\,r^{-\frac14\tau_{t-1}(\mathbf{a})}$. Deleting a maximal vanishing subsum leaves a non-empty subsum $J$ without vanishing proper subsums, with $\max_J|\Theta_{\ell,\beta,\mu}|\ge c_{\min}\,r^{-\frac14\tau_{t-1}(\mathbf{a})}$. Theorem~\ref{thm:evertse}, applied with the exponent bound $B:=B_1\|\mathbf{a}\|_\infty\ge B_1N_1\ge H_0$, together with~\eqref{eq:N1} gives
\begin{align*}
\big|Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))\big|&\ge c_{\min}\,r^{-\frac14\tau_{t-1}(\mathbf{a})}\cdot\exp\big(-\varepsilon_*B_1\|\mathbf{a}\|_\infty\big)\ge c_{\min}\,r^{-\frac12\tau_{t-1}(\mathbf{a})}\\
&>C_{\mathrm{tail}}\,r^{-\tau_{t-1}(\mathbf{a})}\ge\big|E_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))\big|.
\end{align*}
Hence $\sgn\big(R_\ell(\mathbf{t}(\mathbf{a}),\phi(\mathbf{a},\mathbf{b}))\big)=\sgn\big(Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))\big)$.
\item \emph{If $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))=0$.} We first check that $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))$ does not vanish identically on $\Z^{k+p}$. Since $r>1$ is real while $|\phi_0(\mathbf{a},\mathbf{b})^\mu|=1$, terms with distinct $\beta_1\ne\beta_2\in\mathcal{M}_\ell$ define characters of $\Z^{k+p}$ with distinct real moduli, hence distinct characters, which are linearly independent over $\C$ by Artin's theorem. Therefore $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))\equiv0$ on $\Z^{k+p}$ would force $c_{\ell,\alpha^*_\ell}(\phi(\mathbf{a},\mathbf{b}))\equiv0$ on $\Z^{k+p}$, contradicting $\overline{\phi(\Z^{k+p})}=T$ and $c_{\ell,\alpha^*_\ell}|_T\not\equiv0$. Every exponent $\alpha\in\mathcal{M}_\ell$ arises from a monomial $\mathbf{t}^{\mathbf{c}}$ with $\alpha=A_L^{\top}\mathbf{c}$, so $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))=\widetilde{Q}_\ell(\psi_0(\mathbf{a},\mathbf{b}))$ for a Laurent polynomial $\widetilde{Q}_\ell$ that absorbs the constants $r^{\ell_0}$ and $g_0$. Because $\overline{\psi_0(\Z^{k+p})}^{\mathrm{Zar}}$ is connected (Claim~1), Theorem~\ref{thm:laurent} applied to $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))=0$ outputs finitely many affine sublattices of rank at most $k+p-1$; on each of them, parametrized compatibly, $(k,p,\Delta)$ decreases strictly, and we decide the original problem~\eqref{eq:star} recursively.
\item \emph{Consequently,} on the part of $C'\cap\Z^{k+p}$ where no $Q_\ell(\mathbf{a},\phi(\mathbf{a},\mathbf{b}))$ vanishes, we have
\[
\bigwedge_{\ell=1}^{n_>}R_\ell\big(\mathbf{t}(\mathbf{a}),\phi(\mathbf{a},\mathbf{b})\big)>0\iff\bigwedge_{\ell=1}^{n_>}Q_\ell\big(\mathbf{a},\phi(\mathbf{a},\mathbf{b})\big)>0.
\]
\end{itemize}

\smallskip\noindent\emph{Step 9 (Reduction of the number of scale variables).} We choose a $\Z$-basis $(\mathbf{e}_1,\dots,\mathbf{e}_{k-d_{\mathrm{near}}})$ of the saturated annihilator $W_{\mathrm{near}}^\perp\cap\Z^k$, of rank $k-d_{\mathrm{near}}\ge1$, for the coordinates $\mathbf{a}_{\mathrm{far}}$, and extend it to a $\Z$-basis $(\mathbf{g}_1,\dots,\mathbf{g}_{d_{\mathrm{near}}},\mathbf{e}_1,\dots,\mathbf{e}_{k-d_{\mathrm{near}}})$ of $\Z^k$; the new vectors carry the coordinates $\mathbf{a}_{\mathrm{near}}$. Writing
\[
\mathbf{a}=\sum_{i=1}^{d_{\mathrm{near}}}a_{\mathrm{near},i}\,\mathbf{g}_i+\sum_{j=1}^{k-d_{\mathrm{near}}}a_{\mathrm{far},j}\,\mathbf{e}_j,
\]
every $\mathbf{v}=\alpha^*_\ell-\beta\in W_{\mathrm{near}}\cap\Z^k$ satisfies $\mathbf{v}\cdot\mathbf{e}_j=0$ for all $j$, so that $\mathbf{v}\cdot\mathbf{a}=\sum_{i=1}^{d_{\mathrm{near}}}(\mathbf{v}\cdot\mathbf{g}_i)\,a_{\mathrm{near},i}$ depends on $\mathbf{a}_{\mathrm{near}}$ only. We move $\mathbf{a}_{\mathrm{far}}$ into the torus block $\mathbf{b}':=(\mathbf{b},\mathbf{a}_{\mathrm{far}})$. The new instance has the $k':=d_{\mathrm{near}}<k$ scale variables $\mathbf{a}_{\mathrm{near}}$, the $p':=p+k-d_{\mathrm{near}}$ torus variables $\mathbf{b}'$, the same $T$ and $\phi$ (in the new coordinates), the scale map $L'(\mathbf{a}_{\mathrm{near}}):=\big((\alpha^*_\ell-\beta)\cdot\textstyle\sum_ia_{\mathrm{near},i}\mathbf{g}_i\big)_{(\ell,\beta):\ \alpha^*_\ell-\beta\in W_{\mathrm{near}}}$, the polyhedron $C'$ (in the new coordinates), and the semialgebraic set $\mathcal{W}':=\big\{(\mathbf{t}',u):\ \sum_\beta c_{\ell,\beta}(u)/t'_{(\ell,\beta)}>0\text{ for all }\ell\big\}$, the sums running over the near $\beta$. By Step~8, its solutions are exactly the solutions on $C'$ at which no $Q_\ell$ vanishes. So $(k,p,\Delta)$ decreases strictly, and we decide it recursively.

\smallskip\noindent\emph{Termination.} Since $(\N^3,<_{\mathrm{lex}})$ is well-founded, the procedure terminates, and it decides~\eqref{eq:star}.
\end{proof}

The next example shows the clustering of Step~7 of Proposition~\ref{prop:rank1} at work on two thin semialgebraic horns, one where the two scales separate and one of critical slope.

\begin{example}[Two thin horns]\label{ex:horns}
Let $M=2R_\theta$, where $\gamma:=e^{i\theta}\in\Qbar$ is not a root of unity, and let $m=2$, so that $t_j=2^{n_j}$ and $u_j=\gamma^{n_j}$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{A scale-separated horn.} Consider the instance of Proposition~\ref{prop:rank1} with $k=2$, $p=0$, $L=\mathrm{id}$, $C=\{n_1\ge0,\ n_2-n_1\ge1\}$ and $\mathcal{W}=\{R_1>0\}$, where $R_1:=(t_1^{-11}+t_2^{-11})^2-(\operatorname{Im}(u_2/u_1))^2$. In the branch of Step~8 with $W_{\mathrm{near}}=\spn_\Q\{(1,0)\}$ (the regime $n_1\ll n_2$), whose annihilator is $W_{\mathrm{near}}^\perp\cap\Z^2=\Z\cdot(0,1)$, Step~9 keeps $Q_1=2^{-22n_1}-(\operatorname{Im}(u_2/u_1))^2>0$ and moves $\mathbf{a}_{\mathrm{far}}=n_2$ to the torus block ($k'=1$, $p'=1$). In the recursive call, Step~5 identifies the vertical recession direction $n_2\to+\infty$, with $H_{\mathrm{vert}}=\{1\}\times\T$. Here $\mathcal{B}_{\mathrm{vert}}$ asks whether there is $u_2\in\T$ with $2^{-22n_1}>(\operatorname{Im}(u_2/u_1))^2$, which holds at $u_2=u_1$. The procedure answers yes after one recursive step.
\item \emph{A horn of critical slope.} Now take $C=\{n_1\ge0,\ n_2-2n_1\ge1\}$ and $R_1:=(t_1^2/t_2)^2-(\operatorname{Im}(u_2/u_1))^2$ (for $n_1<n_2\le2n_1$ we have $R_1>0$, since the first term is at least $4$ if $n_2<2n_1$, and $R_1=\cos^2(n_1\theta)>0$ if $n_2=2n_1$, as $\gamma$ is not a root of unity; so the answer there is yes). In the branch with $W_{\mathrm{near}}=\spn_\Q\{(2,-1)\}$, the annihilator is $W_{\mathrm{near}}^\perp\cap\Z^2=\Z\cdot(1,2)$ and the complementary vector is $\mathbf{g}_1=(0,1)$. Writing $(n_1,n_2)=a_{\mathrm{near}}(0,1)+a_{\mathrm{far}}(1,2)=(n_1,2n_1+\delta)$, where $a_{\mathrm{near}}=\delta=n_2-2n_1$ ($k'=1$) and $a_{\mathrm{far}}=n_1$ ($p'=1$), we obtain $Q_1=2^{-2\delta}-(\operatorname{Im}(u_2/u_1))^2>0$. In the recursive call, $n_1\to+\infty$ is an unbounded vertical recession direction along which $u_2/u_1=\gamma^{n_1+\delta}$ is dense in $\T$ (Lemma~\ref{lem:density}), and the procedure answers yes.
\end{enumerate}
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main-rank1}]
By Lemma~\ref{lem:normalform} we may assume that $M$ is in normal form, with property~(4). Let $\mathcal{W}$ be the set of Lemma~\ref{lem:projection}(1) and $C:=\{\mathbf{n}\in\R^m:\ n_1\ge0,\ n_{j+1}-n_j\ge1\ (1\le j<m)\}$, so that $C\cap\Z^m=\{0\le n_1<\dots<n_m\}$. We apply Proposition~\ref{prop:rank1} with $T=T_\gamma^m$ and $\phi(\mathbf{n})=(\gamma^{n_1},\dots,\gamma^{n_m})$, taking $k=0$ (and $p=m$) if $r=1$, and $k=m$, $p=0$, $L=\mathrm{id}_{\Z^m}$ if $r>1$.
\end{proof}

\section{Real spectrum with eigenvalue moduli of rank two}\label{sec:rank2}

We first reduce Theorem~\ref{thm:main-rank2} to a single case. For part~(2), where $d=2$ and $M\in\Q^{2\times2}$ is an arbitrary diagonalizable matrix: if $\det M=0$, Lemma~\ref{lem:normalform} reduces the problem to $d\le1$; if $M$ has non-real complex conjugate eigenvalues $\lambda,\bar\lambda$, or real eigenvalues whose moduli generate a subgroup of $\R_{>0}$ of rank at most $1$, then $M$ has modulus rank at most $1$ and Theorem~\ref{thm:main-rank1} applies; otherwise $M$ has two real eigenvalues whose moduli generate a subgroup of rank $2$, which is a special case of part~(1).

For part~(1), where $d\ge2$, the spectrum is real, and the moduli have rank at most $2$: the case of rank at most $1$ is covered by Theorem~\ref{thm:main-rank1}. The only remaining case is that of Lemma~\ref{lem:normalform}(5): $M=\mathrm{diag}(\mu_1^{p_1}\mu_2^{q_1},\dots,\mu_1^{p_d}\mu_2^{q_d})$ with multiplicatively independent $\mu_1,\mu_2\in\Ralg$, $\mu_1>1$, $\mu_2>0$, and
\[
\theta:=\frac{\log\mu_2}{\log\mu_1}\notin\Q.
\]
By the Gelfond--Schneider theorem~\cite{Gelfond34,Schneider34}, $\theta$ is transcendental over $\Q$. Hence:
\begin{enumerate}[label=(\roman*)]
\item $\Q(\theta)\cong\Q(Y)$ as fields, so all linear algebra over $\Q(\theta)$ can be carried out exactly in $\Q(Y)$;
\item $p(\theta)\ne0$ for every nonzero $p(Y)\in\Z[Y]$, so the sign of every element of $\Q(\theta)$ is effectively computable: we test whether $p\equiv0$ in $\Q[Y]$ and, if not, evaluate $p(\theta)$ by interval arithmetic, from approximations of $\log\mu_1$ and $\log\mu_2$ of increasing precision, until the enclosing interval excludes~$0$.
\end{enumerate}

\begin{lemma}[Rationality and fiber density]\label{lem:slope}
Let $\theta\in\R$ be transcendental over $\Q$, and let $V=\mathbf{A}+\theta\mathbf{B}\in(\Z+\theta\Z)^{s\times k}$, with $1\le s\le k-1$ and $\mathbf{A},\mathbf{B}\in\Z^{s\times k}$, have full row rank $s$. Define
\[
\Lambda^*:=\{\mathbf{y}\in\R^s:\ \mathbf{y}^TV\in\Z^k\},\qquad U:=\spn_\R(\Lambda^*)\subseteq\R^s,\qquad W_\R:=U^\perp\subseteq\R^s.
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Rationality.)} $U$ and $W_\R$ are effectively computable rational subspaces of $\R^s$: $U=\spn_\R(U_\Q)$ and $W_\R=\spn_\R(W_\Q)$, where $U_\Q:=U\cap\Q^s$ and $W_\Q:=W_\R\cap\Q^s$; we write $d_U:=\dim_\Q U_\Q$, so that $d_W:=\dim_\Q W_\Q=s-d_U$.
\item \emph{(Dimension and isomorphism.)} Setting $F_U:=\mathbf{A}^TU_\Q+\mathbf{B}^TU_\Q\subseteq\Q^k$, we have $\dim_\Q F_U=d_U$, and the map $\Phi_U\colon U_\Q\otimes_\Q\Q(\theta)\to F_U\otimes_\Q\Q(\theta)$, $\mathbf{z}\mapsto\mathbf{z}^TV$, is an isomorphism.
\item \emph{(Fiber density.)} Let $\Psi\colon\R^k\to\R^s$, $\Psi(\mathbf{x}):=V\mathbf{x}$, and let $K_U:=\{\mathbf{x}\in\R^k:\ \mathbf{f}\cdot\mathbf{x}=0\ \forall\,\mathbf{f}\in F_U\}$, a rational subspace of $\R^k$ containing $\ker(V)$. Then $\overline{\Psi(K_U\cap\Z^k)}=W_\R$.
\item \emph{(Rationality of the $W$-component.)} For every $\mathbf{w}=\mathbf{a}_w+\theta\mathbf{b}_w\in(\Z+\theta\Z)^k\cap\mathrm{row}_\R(V)$, written as $\mathbf{w}=\mathbf{y}^TV$ with $\mathbf{y}\in\Q(\theta)^s$, there is an effectively computable rational vector $\mathbf{r}_W\in W_\Q$ such that $\mathbf{y}-\mathbf{r}_W\in U$ and $\mathbf{w}_U:=\mathbf{w}-\mathbf{r}_W^TV\in F_U+\theta F_U$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(1) and (2).} Take $\mathbf{y}\in\Lambda^*\setminus\{\mathbf{0}\}$ with $\mathbf{y}^TV=\boldsymbol{\kappa}\in\Z^k$; then $\boldsymbol{\kappa}\ne\mathbf{0}$ because $V$ has full row rank $s$. Choosing an invertible $s\times s$ submatrix $V_0$ of $V$ gives $\mathbf{y}^T=\boldsymbol{\kappa}_0V_0^{-1}\in\Q(\theta)^s$, where $\boldsymbol{\kappa}_0$ is the corresponding part of $\boldsymbol{\kappa}$. Write
\[
\mathbf{y}=\frac{1}{q(\theta)}\sum_{j=0}^D\mathbf{c}_j\theta^j,\qquad\mathbf{c}_j\in\Z^s,\quad q(Y)\in\Z[Y]\setminus\{0\},
\]
cancelling common powers of $Y$ so that $\mathbf{c}_0=\mathbf{0}$ and $q(0)=0$ do not both hold. By transcendence of $\theta$, the identity $\big(\sum_{j=0}^D\mathbf{c}_jY^j\big)^T(\mathbf{A}+Y\mathbf{B})=q(Y)\boldsymbol{\kappa}$ holds in $\Q[Y]^k$. Since the left-hand side has degree at most $D+1$ and $\boldsymbol{\kappa}\ne\mathbf{0}$, we have $\deg q\le D+1$; write $q(Y)=\sum_{j=0}^{D+1}q_jY^j$. Comparing coefficients of powers of $Y$:
\begin{itemize}
\item $Y^{D+1}$: $\mathbf{c}_D^T\mathbf{B}=q_{D+1}\boldsymbol{\kappa}$;
\item $Y^j$ for $1\le j\le D$: $\mathbf{c}_{j-1}^T\mathbf{B}=q_j\boldsymbol{\kappa}-\mathbf{c}_j^T\mathbf{A}$;
\item $Y^0$: $\mathbf{c}_0^T\mathbf{A}=q_0\boldsymbol{\kappa}$.
\end{itemize}
Let $E:=\spn_\Q\{\mathbf{c}_0,\dots,\mathbf{c}_D\}\subseteq\Q^s$, $e:=\dim_\Q E$, and $F_E:=\mathbf{A}^TE+\mathbf{B}^TE\subseteq\Q^k$. The identities above imply $\mathbf{B}^TE\subseteq\Q\boldsymbol{\kappa}+\mathbf{A}^TE$, hence $F_E\subseteq\Q\boldsymbol{\kappa}+\mathbf{A}^TE$.
\begin{itemize}
\item If $q_0\ne0$, then $\boldsymbol{\kappa}=q_0^{-1}\mathbf{c}_0^T\mathbf{A}\in\mathbf{A}^TE$, so $F_E=\mathbf{A}^TE$ and $\dim_\Q F_E=\dim_\Q(\mathbf{A}^TE)\le e$.
\item If $q_0=0$, then $\mathbf{c}_0\ne\mathbf{0}$ lies in $E\cap\ker(\mathbf{A}^T)$, so $\dim_\Q(\mathbf{A}^TE)\le e-1$ and $\dim_\Q F_E\le1+(e-1)=e$.
\end{itemize}
Since $V$ has full row rank $s$, the map $\Phi_E\colon E\otimes_\Q\Q(\theta)\to F_E\otimes_\Q\Q(\theta)$, $\mathbf{z}\mapsto\mathbf{z}^TV$, is injective, so $e\le\dim_\Q F_E\le e$; hence $\dim_\Q F_E=e$ and $\Phi_E$ is an isomorphism. For any $\Z$-basis $\mathbf{m}_1,\dots,\mathbf{m}_e$ of $F_E\cap\Z^k$, the $e$ linearly independent preimages $\Phi_E^{-1}(\mathbf{m}_i)\in\Lambda^*\cap(E\otimes_\Q\R)$ span $E\otimes_\Q\R$, so $E\subseteq U$. Since $\mathbf{y}\in E\otimes_\Q\R\subseteq U$ for every $\mathbf{y}\in\Lambda^*$, we get $U=\spn_\R(U_\Q)$, which proves~(1). Summing over finitely many such spaces $E_i$ spanning $U_\Q$ shows that $\Phi_U$ is injective and surjective onto $F_U\otimes_\Q\Q(\theta)$, which proves~(2).

\emph{Computability of $U_\Q$ and $W_\Q$.} Write $V=(V_0\mid V_1)$, up to a permutation of columns, with $V_0$ invertible of size $s\times s$. Then $\mathbf{y}\in\Lambda^*$ if and only if $\mathbf{y}^T=\boldsymbol{\kappa}_0V_0^{-1}$ with $\boldsymbol{\kappa}_0\in\Z^s$ and $\boldsymbol{\kappa}_0(V_0^{-1}V_1)\in\Z^{k-s}$. Clearing the single denominator $\det V_0(\theta)\in\Z[\theta]$ and comparing the coefficients of $\theta^0,\dots,\theta^s$ produces a homogeneous integer linear system for $(\boldsymbol{\kappa}_0,\boldsymbol{\kappa}_1)\in\Z^k$, which yields an exact $\Z$-basis of $\Lambda^*$. The $\Q$-span of all numerator coefficients $\mathbf{c}_{i,j}$ of this basis (after clearing $\det V_0(\theta)$) gives exact $\Q$-bases of $U_\Q$, of $W_\Q=U_\Q^\perp$, and of $F_U$.

\emph{(3).} For $\mathbf{u}\in U_\Q$ and $\mathbf{n}\in K_U$ we have $\mathbf{u}\cdot(V\mathbf{n})=(\mathbf{u}^T\mathbf{A})\cdot\mathbf{n}+\theta\,(\mathbf{u}^T\mathbf{B})\cdot\mathbf{n}=0$, so $\Psi(K_U\cap\Z^k)\subseteq W_\R$. Also $\ker(V)\subseteq K_U$, because every $\mathbf{m}\in F_U\cap\Z^k$ equals $\Phi_U^{-1}(\mathbf{m})^TV$. Now let $\mathbf{y}\in\R^s$ satisfy $\mathbf{y}\cdot\Psi(\mathbf{n})\in\Z$ for all $\mathbf{n}\in K_U\cap\Z^k$. Since $K_U\cap\Z^k$ is saturated in $\Z^k$, there is $\boldsymbol{\kappa}\in\Z^k$ that agrees with $\mathbf{y}^TV$ on $K_U\cap\Z^k$, so $\mathbf{y}^TV-\boldsymbol{\kappa}\in K_U^\perp=F_U\otimes_\Q\R$. By~(2), $\Phi_U\colon U\to F_U\otimes_\Q\R$ is an isomorphism, which yields $\mathbf{u}\in U$ with $\mathbf{u}^TV=\mathbf{y}^TV-\boldsymbol{\kappa}$. Then $(\mathbf{y}-\mathbf{u})^TV=\boldsymbol{\kappa}\in\Z^k$, so $\mathbf{y}-\mathbf{u}\in\Lambda^*\subseteq U$, hence $\mathbf{y}\in U=W_\R^\perp$. By Pontryagin duality for $W_\R\cong\R^{d_W}$~\cite{Rudin62}, $\overline{\Psi(K_U\cap\Z^k)}=W_\R$.

\emph{(4).} Let $\mathbf{w}=\mathbf{a}_w+\theta\mathbf{b}_w=\mathbf{y}^T(\mathbf{A}+\theta\mathbf{B})$ with $\mathbf{y}=\mathbf{y}(\theta)\in\Q(\theta)^s$. Euclidean division in $\Q^s[Y]$ gives
\[
\mathbf{y}(Y)=\mathbf{p}(Y)+\frac{\mathbf{u}(Y)}{q(Y)},\qquad\mathbf{p},\mathbf{u}\in\Q^s[Y],\quad q\in\Q[Y]\setminus\{0\},\quad\deg\mathbf{u}<\deg q.
\]
From $\mathbf{y}(Y)^T(\mathbf{A}+Y\mathbf{B})=\mathbf{a}_w+Y\mathbf{b}_w$ in $\Q(Y)^k$, multiplication by $q(Y)$ gives
\[
q(Y)\Big(\mathbf{p}(Y)^T(\mathbf{A}+Y\mathbf{B})-(\mathbf{a}_w+Y\mathbf{b}_w)\Big)=-\mathbf{u}(Y)^T(\mathbf{A}+Y\mathbf{B}).
\]
Since the right-hand side has degree at most $\deg\mathbf{u}+1\le\deg q$, the polynomial $\mathbf{h}(Y):=\mathbf{p}(Y)^T(\mathbf{A}+Y\mathbf{B})-(\mathbf{a}_w+Y\mathbf{b}_w)\in\Q[Y]^k$ has degree at most $0$, that is, $\mathbf{h}(Y)\equiv\mathbf{h}_0\in\Q^k$ is constant.
\begin{itemize}
\item From $-\mathbf{u}(Y)^T(\mathbf{A}+Y\mathbf{B})=q(Y)\mathbf{h}_0$, evaluation at $Y=\theta$ gives $\big(\frac{\mathbf{u}(\theta)}{q(\theta)}\big)^TV=-\mathbf{h}_0\in\Q^k$, so $\frac{\mathbf{u}(\theta)}{q(\theta)}\in\Q\cdot\Lambda^*\subseteq U$.
\item Write $\mathbf{p}(Y)=\mathbf{p}_0+Y\tilde{\mathbf{p}}(Y)$ with $\mathbf{p}_0\in\Q^s$. Then $Y\tilde{\mathbf{p}}(Y)^T(\mathbf{A}+Y\mathbf{B})=(\mathbf{a}_w+\mathbf{h}_0-\mathbf{p}_0^T\mathbf{A})+Y(\mathbf{b}_w-\mathbf{p}_0^T\mathbf{B})$. Setting $Y=0$ gives $\mathbf{a}_w+\mathbf{h}_0-\mathbf{p}_0^T\mathbf{A}=\mathbf{0}$; dividing by $Y$ and evaluating at $Y=\theta$ gives $\tilde{\mathbf{p}}(\theta)^TV=\mathbf{b}_w-\mathbf{p}_0^T\mathbf{B}\in\Q^k$, so $\tilde{\mathbf{p}}(\theta)\in\Q\cdot\Lambda^*\subseteq U$. Since $U$ is an $\R$-subspace, also $\theta\tilde{\mathbf{p}}(\theta)\in U$.
\end{itemize}
Hence $\mathbf{y}-\mathbf{p}_0=\theta\tilde{\mathbf{p}}(\theta)+\frac{\mathbf{u}(\theta)}{q(\theta)}\in U$. Decompose $\mathbf{p}_0\in\Q^s=W_\Q\oplus U_\Q$ as $\mathbf{p}_0=\mathbf{r}_W+\mathbf{r}_U$ with $\mathbf{r}_W\in W_\Q$ and $\mathbf{r}_U\in U_\Q$. Then $\mathbf{y}-\mathbf{r}_W=\mathbf{r}_U+(\mathbf{y}-\mathbf{p}_0)\in U$. Finally, $\mathbf{w}_U:=\mathbf{w}-\mathbf{r}_W^TV=(\mathbf{y}-\mathbf{r}_W)^TV$ lies both in $F_U\otimes_\Q\Q(\theta)$, by~(2), and in $(\Q+\theta\Q)^k$, since $\mathbf{w}\in(\Z+\theta\Z)^k$ and $\mathbf{r}_W\in\Q^s$. As $F_U$ is a rational subspace and $1,\theta$ are linearly independent over $\Q$, we have $(F_U\otimes_\Q\Q(\theta))\cap(\Q+\theta\Q)^k=F_U+\theta F_U$.
\end{proof}

\begin{proposition}[Decision procedure for real moduli of rank two]\label{prop:rank2}
Fix real algebraic numbers $\mu_1>1$ and $\mu_2>0$ with $\theta=\frac{\log\mu_2}{\log\mu_1}\notin\Q$. For every $k\ge0$, every computable affine map $L=(L^{(1)},L^{(2)})\colon\Z^k\to\Z^m\times\Z^m$, every computable closed rational polyhedron $C\subseteq\R^k$, and every computable semialgebraic set $\mathcal{W}\subseteq\R_{>0}^{2m}$, it is decidable whether there exists $\mathbf{a}\in C\cap\Z^k$ such that
\begin{equation*}
\big(\mu_1^{L^{(1)}(\mathbf{a})},\ \mu_2^{L^{(2)}(\mathbf{a})}\big)\in\mathcal{W}.\tag{$\star\star$}\label{eq:starstar}
\end{equation*}
\end{proposition}

\begin{proof}
We argue by induction on $k\in\N$. Write $L^{(i)}(\mathbf{a})=\ell^{(i)}_0+A_{L^{(i)}}\mathbf{a}$ and let
\[
\psi_0(\mathbf{a}):=\big(\mu_1^{A_{L^{(1)}}\mathbf{a}},\ \mu_2^{A_{L^{(2)}}\mathbf{a}}\big),
\]
a homomorphism $\Z^k\to\Gm^{2m}$; the constants $\mu_1^{\ell^{(1)}_0}$ and $\mu_2^{\ell^{(2)}_0}$ are absorbed into the coefficients of each Laurent polynomial, as in Remark~\ref{rem:affine}. The Zariski closure of $\psi_0(\Z^k)$ is a connected torus: every coordinate of $\psi_0(\mathbf{a})$ lies in $\R_{>0}$, so for every character $\chi$ the value $\chi(\psi_0(\mathbf{a}))$ is a positive real number, and the only positive real root of unity is $1$; hence $(\chi\circ\psi_0)^q\equiv1$ forces $\chi\circ\psi_0\equiv1$, and the saturation criterion of Theorem~\ref{thm:laurent}(c) holds. The same applies to the homomorphism $\mathbf{a}\mapsto(\mu_1^{a_1},\dots,\mu_1^{a_k},\mu_2^{a_1},\dots,\mu_2^{a_k})$ used in Step~4. Therefore every application of Theorem~\ref{thm:laurent} to an equation that does not vanish identically lowers the rank.

\smallskip\noindent\emph{Step 0 (The case $k=0$).} We test whether $C\ne\emptyset$ and decide, by Tarski--Seidenberg, whether the single algebraic point $(\mu_1^{L^{(1)}(0)},\mu_2^{L^{(2)}(0)})$ lies in $\mathcal{W}$.

From now on $k\ge1$.

\smallskip\noindent\emph{Step 1 (Elimination of equations).} We test whether $C\cap\Z^k=\emptyset$; if so, the answer is no. We decompose $\mathcal{W}$ into finitely many basic pieces $\mathcal{B}=\{P_1=\dots=P_{n_=}=0,\ R_1>0,\dots,R_{n_>}>0\}$. If $n_=\ge1$, we apply Theorem~\ref{thm:laurent} to $P_1(\mu_1^{L^{(1)}(\mathbf{a})},\mu_2^{L^{(2)}(\mathbf{a})})=0$ on $\Z^k$: if this expression vanishes identically, we drop $P_1$; otherwise we obtain finitely many affine sublattices of rank at most $k-1$, on which we decide the problem recursively. Thus we may assume $n_==0$, so that only the strict inequalities $R_1>0,\dots,R_{n_>}>0$ remain. If also $n_>=0$, the answer is yes, since $C\cap\Z^k\ne\emptyset$.

\smallskip\noindent\emph{Step 2 (Expansion and clustering of exponents).} We write each $R_\ell$, $\ell=1,\dots,n_>$, as
\[
R_\ell(\mathbf{a})=\sum_{(\alpha,\beta)\in\mathcal{M}_\ell}c_{\ell,\alpha,\beta}\,\mu_1^{(\alpha+\theta\beta)\cdot\mathbf{a}},\qquad c_{\ell,\alpha,\beta}\in\Ralg^\times,
\]
merging identical pairs $(\alpha,\beta)$ and dropping zero sums; if some $\mathcal{M}_\ell$ is empty, the answer is no. Since $\theta\notin\Q$, distinct pairs $(\alpha,\beta)\in\Z^k\times\Z^k$ give distinct linear forms $\alpha+\theta\beta\in(\Z+\theta\Z)^k$. Let $C=\{\mathbf{a}\in\R^k:\ \mathbf{f}_j\cdot\mathbf{a}\ge b_j,\ 1\le j\le n_C\}$ with constraint normals $\mathbf{f}_1,\dots,\mathbf{f}_{n_C}\in\Z^k$, and define
\[
\mathcal{D}:=\Big(\big\{(\alpha-\alpha')+\theta(\beta-\beta'):\ (\alpha,\beta)\ne(\alpha',\beta')\in\textstyle\bigcup_\ell\mathcal{M}_\ell\big\}\cup\{\mathbf{f}_1,\dots,\mathbf{f}_{n_C}\}\Big)\setminus\{\mathbf{0}\}\subset(\Z+\theta\Z)^k\setminus\{\mathbf{0}\},
\]
with $N:=|\mathcal{D}|$. We define $\mathcal{X}_{\mathrm{inv}}$, $\mathcal{S}$, $\eta_0$, $\tau_t$ and the level $t$ of~\eqref{eq:pigeonhole} as in Step~7 of Proposition~\ref{prop:rank1}, now for $\mathcal{D}\subset(\Z+\theta\Z)^k$, and we enlarge $A$ to
\[
A:=4\max_{V\in\mathcal{S}}\ \max_{\mathbf{v}\in\mathcal{D}}\Big(\mathbf{1}_{\mathbf{v}\in\mathrm{row}(V)}\|V_{\mathrm{basis}}^{-1}\mathbf{v}\|_1+\|\mathbf{v}\|_1\|V^+\|_\infty\Big)+10,
\]
where $V^+\in\Q(\theta)^{k\times s}$ is a fixed right inverse of $V$ ($VV^+=I_s$); Step~3 uses the second summand. All entries involved lie in $\Q(\theta)$, so each norm is replaced by an explicit rational upper bound obtained by interval arithmetic on $\theta$, and $A$ is rounded up to an integer; this only decreases $\eta_0$ and increases $A$, which preserves every inequality used below. The dimension bound and the gap separation of Step~7 hold with the same proofs, $W_{\mathrm{near}}$ now being an $\R$-span.

The comparison constants are those of Step~8 of Proposition~\ref{prop:rank1}, with $\mu_1$ in place of $r$. Let $K$ be a number field containing $\mu_1$, $\mu_2$ and all coefficients $c_{\ell,\alpha,\beta}$; the $S_0$-units are $\xi=(\mu_1,\mu_2)$, with $S_0$ the finite set of finite places of $K$ at which $\mu_1$ or $\mu_2$ is not a unit; each monomial $c_{\ell,\alpha,\beta}\,\mu_1^{-(\alpha^*_\ell-\alpha)\cdot\mathbf{a}}\mu_2^{-(\beta^*_\ell-\beta)\cdot\mathbf{a}}$ has an exponent vector in $\Z^2$ of sup-norm at most $B_1\|\mathbf{a}\|_\infty$, where $B_1:=1+\max\max(\|\alpha-\alpha'\|_1,\|\beta-\beta'\|_1)$ over all pairs in $\bigcup_\ell\mathcal{M}_\ell$; $\omega_1\in\Q$ is a rational minorant with $0<\omega_1\le\log\mu_1$; $\varepsilon_*:=\frac{\eta_0\omega_1}{4B_1A^{N+1}}$; $c_{\min}:=\min_{\ell,\alpha,\beta}|c_{\ell,\alpha,\beta}|>0$ and $C_{\mathrm{tail}}:=\max_\ell\sum_{(\alpha,\beta)\in\mathcal{M}_\ell}|c_{\ell,\alpha,\beta}|$; and $H_0$ is defined as there. We choose $N_1\ge\max(H_0,1)$ such that
\[
\mu_1^{\frac{\eta_0}{2A^N}N_1}>\frac{C_{\mathrm{tail}}}{c_{\min}}\qquad\text{and}\qquad N_1>\frac{2A^{N+1}}{\eta_0}\max_j|b_j|.
\]
\begin{itemize}
\item \emph{Bounded box, $\|\mathbf{a}\|_\infty<N_1$.} We check the finitely many points of $C\cap(-N_1,N_1)^k$ directly.
\item \emph{Large norms, $\|\mathbf{a}\|_\infty\ge N_1$.} By the pigeonhole principle, every $\mathbf{a}\in C\cap\Z^k$ with $\|\mathbf{a}\|_\infty\ge N_1$ realizes one of finitely many \emph{clustering data}
\[
\sigma=\big(t,\ W_{\mathrm{near}},\ V,\ (\alpha^*_\ell,\beta^*_\ell)_{\ell=1}^{n_>},\ \sgn_{\notin W_{\mathrm{near}}}\big),
\]
where $t\in\{1,\dots,N+1\}$; $W_{\mathrm{near}}=\spn_\R\{\mathbf{v}\in\mathcal{D}:\ |\mathbf{v}\cdot\mathbf{a}|\le\tau_t(\mathbf{a})\}$ has dimension $s\le k-1$; $V\in\mathcal{S}$ is an explicit row basis of $W_{\mathrm{near}}$ drawn from the generating set $\{\mathbf{v}\in\mathcal{D}:\ |\mathbf{v}\cdot\mathbf{a}|\le\tau_t(\mathbf{a})\}$ (empty when $s=0$); $(\alpha^*_\ell,\beta^*_\ell)\in\mathcal{M}_\ell$ maximizes $(\alpha+\theta\beta)\cdot\mathbf{a}$; and $\sgn_{\notin W_{\mathrm{near}}}(\mathbf{v})\in\{\pm1\}$ is the sign of $\mathbf{v}\cdot\mathbf{a}$ for $\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}$. We require this sign to be $+1$ for all $\mathbf{f}_j\notin W_{\mathrm{near}}$ and for all $(\alpha^*_\ell-\alpha)+\theta(\beta^*_\ell-\beta)\notin W_{\mathrm{near}}$. This loses no point: if $\mathbf{f}_j\notin W_{\mathrm{near}}$, then $|\mathbf{f}_j\cdot\mathbf{a}|>\tau_{t-1}(\mathbf{a})\ge\frac{\eta_0}{A^N}N_1>2A\max_i|b_i|\ge|b_j|$ while $\mathbf{f}_j\cdot\mathbf{a}\ge b_j$, so $\mathbf{f}_j\cdot\mathbf{a}>0$; and if $\mathbf{v}=(\alpha^*_\ell-\alpha)+\theta(\beta^*_\ell-\beta)\notin W_{\mathrm{near}}$, then $\mathbf{v}\cdot\mathbf{a}\ge0$ by the maximality of $(\alpha^*_\ell,\beta^*_\ell)$ and $|\mathbf{v}\cdot\mathbf{a}|>\tau_{t-1}(\mathbf{a})>0$, so $\mathbf{v}\cdot\mathbf{a}>0$. Unlike the conditions in Step~8 of Proposition~\ref{prop:rank1}, these have coefficients in $\Z+\theta\Z$ and do not cut out rational polyhedra; Steps~3--5 decide each $\sigma$ instead.
\end{itemize}

\smallskip\noindent\emph{Step 3 (Open-cone test on $\ker(V)$).} Define the open cone
\[
C_{\mathrm{dom}}(\sigma):=\Big\{\mathbf{x}\in\ker(V):\ \sgn_{\notin W_{\mathrm{near}}}(\mathbf{v})\cdot(\mathbf{v}\cdot\mathbf{x})>0\ \text{for all }\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}\Big\}.
\]
We decide whether $C_{\mathrm{dom}}(\sigma)\ne\emptyset$ by Fourier--Motzkin elimination over the computable ordered field $\Q(\theta)$.
\emph{Necessity.} Suppose that some $\mathbf{a}\in C\cap\Z^k$ with $\|\mathbf{a}\|_\infty\ge N_1$ realizes $\sigma$. Set $\mathbf{x}:=\mathbf{a}/\|\mathbf{a}\|_\infty$ and $\mathbf{x}_0:=\mathbf{x}-V^+(V\mathbf{x})\in\ker(V)$. Because every row of $V$ belongs to the generating set $\{\mathbf{v}\in\mathcal{D}:\ |\mathbf{v}\cdot\mathbf{a}|\le\tau_t(\mathbf{a})\}$, we have $\|V\mathbf{x}\|_\infty\le\frac{\eta_0}{A^t}$, so for every $\mathbf{v}\in\mathcal{D}\setminus W_{\mathrm{near}}$
\[
|\mathbf{v}\cdot\mathbf{x}_0-\mathbf{v}\cdot\mathbf{x}|\le\|\mathbf{v}\|_1\|V^+\|_\infty\frac{\eta_0}{A^t}<\frac14\cdot\frac{\eta_0}{A^{t-1}}<\frac14|\mathbf{v}\cdot\mathbf{x}|,
\]
whence $\mathbf{x}_0\in C_{\mathrm{dom}}(\sigma)\ne\emptyset$. We discard every $\sigma$ with $C_{\mathrm{dom}}(\sigma)=\emptyset$.

\smallskip\noindent\emph{Step 4 (Comparison of dominant and subdominant terms).} Fix $\sigma$ with $C_{\mathrm{dom}}(\sigma)\ne\emptyset$. We factor out $\mu_1^{(\alpha^*_\ell+\theta\beta^*_\ell)\cdot\mathbf{a}}>0$ from each $R_\ell$:
\[
\mu_1^{-(\alpha^*_\ell+\theta\beta^*_\ell)\cdot\mathbf{a}}R_\ell(\mathbf{a})=Q_\ell(\mathbf{a})+E_\ell(\mathbf{a}),\qquad Q_\ell(\mathbf{a}):=\sum_{\mathbf{v}_{\ell,\alpha,\beta}\in W_{\mathrm{near}}}c_{\ell,\alpha,\beta}\,\mu_1^{-\mathbf{v}_{\ell,\alpha,\beta}\cdot\mathbf{a}},
\]
where $\mathbf{v}_{\ell,\alpha,\beta}:=(\alpha^*_\ell-\alpha)+\theta(\beta^*_\ell-\beta)$ and $E_\ell(\mathbf{a})$ collects the terms with $\mathbf{v}_{\ell,\alpha,\beta}\notin W_{\mathrm{near}}$.

\emph{The case $s=0$.} Here $W_{\mathrm{near}}=\{\mathbf{0}\}$, so $Q_\ell=c_{\ell,\alpha^*_\ell,\beta^*_\ell}$ is constant, and $\ker(V)=\R^k$, so $C_{\mathrm{dom}}(\sigma)$ is a non-empty open cone in $\R^k$. If $c_{\ell,\alpha^*_\ell,\beta^*_\ell}>0$ for all $\ell$, picking an integer vector $\mathbf{m}_0\in C_{\mathrm{dom}}(\sigma)\cap\Z^k$ and taking $\mathbf{a}=n\mathbf{m}_0$ with $n\in\N$ large yields a solution, and the answer is yes. Otherwise some $c_{\ell,\alpha^*_\ell,\beta^*_\ell}<0$, and since $|E_\ell(\mathbf{a})|<c_{\min}$ for $\|\mathbf{a}\|_\infty\ge N_1$, we have $R_\ell(\mathbf{a})<0$ for every $\mathbf{a}$ realizing $\sigma$; this $\sigma$ contributes no solution. From now on $1\le s\le k-1$.

The tail bound and the lower bound for the near terms follow as in Step~8 of Proposition~\ref{prop:rank1}, with $\mu_1$ and $\omega_1$ in place of $r$ and $\omega_r$. Each $\mathbf{v}_{\ell,\alpha,\beta}\notin W_{\mathrm{near}}$ has $\mathbf{v}_{\ell,\alpha,\beta}\cdot\mathbf{a}>\tau_{t-1}(\mathbf{a})$, by the sign condition and the gap, so $|E_\ell(\mathbf{a})|\le C_{\mathrm{tail}}\,\mu_1^{-\tau_{t-1}(\mathbf{a})}$. Each $\mathbf{v}_{\ell,\alpha,\beta}\in W_{\mathrm{near}}$ has $0\le\mathbf{v}_{\ell,\alpha,\beta}\cdot\mathbf{a}\le\frac14\tau_{t-1}(\mathbf{a})$, by the gap and the maximality of $(\alpha^*_\ell,\beta^*_\ell)$. If $Q_\ell(\mathbf{a})\ne0$, Theorem~\ref{thm:evertse} with the exponent bound $B:=B_1\|\mathbf{a}\|_\infty\ge H_0$, together with $\varepsilon_*B_1\|\mathbf{a}\|_\infty\le\frac14\tau_{t-1}(\mathbf{a})\log\mu_1$ and the choice of $N_1$, gives
\[
|Q_\ell(\mathbf{a})|\ge c_{\min}\,\mu_1^{-\frac12\tau_{t-1}(\mathbf{a})}>C_{\mathrm{tail}}\,\mu_1^{-\tau_{t-1}(\mathbf{a})}\ge|E_\ell(\mathbf{a})|.
\]
Hence, for every $\mathbf{a}$ realizing $\sigma$ with $\|\mathbf{a}\|_\infty\ge N_1$:
\begin{itemize}
\item if $Q_\ell(\mathbf{a})=0$ for some $\ell$, Theorem~\ref{thm:laurent}, applied to $Q_\ell$ viewed as a Laurent polynomial in $(\mu_1^{a_1},\dots,\mu_1^{a_k},\mu_2^{a_1},\dots,\mu_2^{a_k})$, outputs finitely many affine sublattices of rank at most $k-1$, on each of which we decide the original problem~\eqref{eq:starstar} recursively. This equation does not vanish identically on $\Z^k$: since $\mu_1,\mu_2$ are multiplicatively independent, distinct pairs $(\alpha,\beta)$ give distinct characters $\mathbf{a}\mapsto\mu_1^{\alpha\cdot\mathbf{a}}\mu_2^{\beta\cdot\mathbf{a}}$, which are linearly independent by Artin's theorem, and all merged coefficients are nonzero; the Zariski closure is connected by the observation at the beginning of this proof;
\item if $Q_\ell(\mathbf{a})\ne0$ for all $\ell$, then $\bigwedge_{\ell=1}^{n_>}R_\ell(\mathbf{a})>0\iff\bigwedge_{\ell=1}^{n_>}Q_\ell(\mathbf{a})>0$.
\end{itemize}

\smallskip\noindent\emph{Step 5 (Reduction to $d_U=s-d_W\le k-1$ variables).} We apply Lemma~\ref{lem:slope} to $V$ and compute $\Q$-bases of $U_\Q$ and $W_\Q$ (with $\dim W_\Q=d_W$), a $\Z$-basis $\mathbf{g}_1,\dots,\mathbf{g}_{d_U}$ of the saturated lattice $F_U\cap\Z^k$, where $d_U=s-d_W\le k-1$, and a $\Z$-basis $\mathbf{e}_1,\dots,\mathbf{e}_{d_W}\in\Z^s$ of $W_\Q\cap\Z^s$. Let $G$ be the $d_U\times k$ matrix with rows $\mathbf{g}_1,\dots,\mathbf{g}_{d_U}$. By Lemma~\ref{lem:slope}(4), every $\mathbf{w}=\mathbf{v}_{\ell,\alpha,\beta}\in\mathcal{D}\cap W_{\mathrm{near}}$ decomposes computably as
\[
\mathbf{w}=\mathbf{r}_{\mathbf{w},W}^TV+\mathbf{w}_U,\qquad\mathbf{r}_{\mathbf{w},W}\in W_\Q,\quad\mathbf{w}_U\in F_U+\theta F_U.
\]
Let $D_1\in\Z_{>0}$ be a common denominator of all rational coordinates of the vectors $\mathbf{r}_{\mathbf{w},W}$, in the basis $\mathbf{e}_1,\dots,\mathbf{e}_{d_W}$, and of the vectors $\mathbf{w}_U$, in the basis $\mathbf{g}_1,\dots,\mathbf{g}_{d_U},\theta\mathbf{g}_1,\dots,\theta\mathbf{g}_{d_U}$. We split $\boldsymbol{\lambda}\in\Z^{d_U}$ into the $D_1^{d_U}$ residue classes modulo $D_1$, absorbing the positive real algebraic constants $\mu_1^{\rho_i/D_1}$ and $\mu_2^{\rho_i/D_1}$ into the coefficients. On each residue class $\boldsymbol{\lambda}=D_1\tilde{\boldsymbol{\lambda}}+\boldsymbol{\rho}$ we have, for every $\mathbf{a}\in\Z^k$ with $G\mathbf{a}=\boldsymbol{\lambda}$,
\[
Q_\ell(\mathbf{a})=\widetilde{Q}_{\ell,\boldsymbol{\rho}}\big(\mathbf{v}(\mathbf{a});\ \mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}}\big),\qquad\mathbf{v}(\mathbf{a}):=\Big(\mu_1^{\frac1{D_1}\mathbf{e}_1\cdot\Psi(\mathbf{a})},\dots,\mu_1^{\frac1{D_1}\mathbf{e}_{d_W}\cdot\Psi(\mathbf{a})}\Big)\in\R_{>0}^{d_W},
\]
where each $\widetilde{Q}_{\ell,\boldsymbol{\rho}}$ is an explicit Laurent polynomial with coefficients in $\Ralg$ and $\Psi(\mathbf{a})=V\mathbf{a}$ as in Lemma~\ref{lem:slope}(3). By Tarski--Seidenberg, the set
\[
\mathcal{W}'_{\boldsymbol{\rho}}(\sigma):=\Big\{(\mathbf{x},\mathbf{y})\in\R_{>0}^{2d_U}:\ \exists\,\mathbf{v}\in\R_{>0}^{d_W}\ \ \bigwedge_{\ell=1}^{n_>}\widetilde{Q}_{\ell,\boldsymbol{\rho}}(\mathbf{v};\mathbf{x},\mathbf{y})>0\Big\}
\]
is a computable semialgebraic set. Let $\Pi_{\boldsymbol{\rho}}:=\{\tilde{\boldsymbol{\lambda}}\in\Z^{d_U}:\ D_1\tilde{\boldsymbol{\lambda}}+\boldsymbol{\rho}\in G(C\cap\Z^k)\}$; by Presburger projection, it is a computable finite union of sets of the form rational polyhedron $\cap$ affine lattice in $\Z^{d_U}$.

\emph{Claim 2 (Equivalence).}
\begin{enumerate}[label=(\alph*)]
\item If $\mathbf{a}\in C\cap\Z^k$ with $\|\mathbf{a}\|_\infty\ge N_1$ realizes $\sigma$ and $Q_\ell(\mathbf{a})>0$ for all $\ell$, then $G\mathbf{a}=D_1\tilde{\boldsymbol{\lambda}}+\boldsymbol{\rho}$ with $\tilde{\boldsymbol{\lambda}}\in\Pi_{\boldsymbol{\rho}}$ and $(\mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}})\in\mathcal{W}'_{\boldsymbol{\rho}}(\sigma)$, as witnessed by $\mathbf{v}(\mathbf{a})$.
\item Conversely, if there is $\tilde{\boldsymbol{\lambda}}\in\Pi_{\boldsymbol{\rho}}$ with $(\mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}})\in\mathcal{W}'_{\boldsymbol{\rho}}(\sigma)$, then the original problem~\eqref{eq:starstar} has a solution $\mathbf{a}\in C\cap\Z^k$.
\end{enumerate}

\emph{Proof of~(b).} Pick $\mathbf{v}_*\in\R_{>0}^{d_W}$ with $\widetilde{Q}_{\ell,\boldsymbol{\rho}}(\mathbf{v}_*;\mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}})\ge\varepsilon_0>0$ for all $\ell$, let $\mathbf{h}_*\in W_\R$ be the point with $\mu_1^{\frac1{D_1}\mathbf{e}_i\cdot\mathbf{h}_*}=v_{*,i}$ for $i=1,\dots,d_W$, and pick $\delta>0$ such that $\widetilde{Q}_{\ell,\boldsymbol{\rho}}\big(\mathbf{v}(\mathbf{h});\mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}}\big)\ge\frac12\varepsilon_0$ for all $\mathbf{h}$ in the ball $B(\mathbf{h}_*,\delta)\subset W_\R$, where $\mathbf{v}(\mathbf{h}):=\big(\mu_1^{\frac1{D_1}\mathbf{e}_i\cdot\mathbf{h}}\big)_{i=1}^{d_W}$. Pick any $\mathbf{a}_0\in C\cap\Z^k$ with $G\mathbf{a}_0=D_1\tilde{\boldsymbol{\lambda}}+\boldsymbol{\rho}$, and any vector $\mathbf{d}\in C_{\mathrm{dom}}(\sigma)\subset\ker(V)\subseteq K_U$. Let $\mathbf{h}_{\mathrm{target}}:=\mathbf{h}_*-\mathrm{proj}_{W_\R}(\Psi(\mathbf{a}_0))\in W_\R$. Let $R_0=R_0(K_U)>0$ be the $\ell_\infty$-covering radius of the full-rank lattice $K_U\cap\Z^k$ in the rational subspace $K_U$; it is explicitly bounded by the sum of the $\ell_\infty$-norms of a $\Z$-basis of $K_U\cap\Z^k$. For every $n\in\N$ choose a lattice point $\mathbf{m}_0(n)\in K_U\cap\Z^k$ with $\|\mathbf{m}_0(n)-n\mathbf{d}\|_\infty\le R_0$. Because $\mathbf{d}\in\ker(V)$, the point $\Psi(\mathbf{m}_0(n))=\Psi(\mathbf{m}_0(n)-n\mathbf{d})$ lies in the compact set $\mathcal{K}_0:=\{\Psi(\mathbf{u}):\ \mathbf{u}\in K_U,\ \|\mathbf{u}\|_\infty\le R_0\}\subset W_\R$, which does not depend on $n$. By Lemma~\ref{lem:slope}(3) and compactness of $\mathcal{K}_0$, there is a finite set $\mathcal{F}\subset K_U\cap\Z^k$, bounded in norm by some $R_1$ independent of $n$, such that $\mathcal{K}_0\subseteq\bigcup_{\mathbf{z}\in\mathcal{F}}\big(\mathbf{h}_{\mathrm{target}}-\Psi(\mathbf{z})+B(\mathbf{0},\delta)\big)$. Thus for every $n\in\N$ there is $\mathbf{z}_n\in\mathcal{F}$ such that $\mathbf{a}(n):=\mathbf{a}_0+\mathbf{m}_0(n)+\mathbf{z}_n\in\Z^k$ satisfies:
\begin{itemize}
\item $G\mathbf{a}(n)=G\mathbf{a}_0=D_1\tilde{\boldsymbol{\lambda}}+\boldsymbol{\rho}$;
\item $\|\mathbf{a}(n)-n\mathbf{d}\|_\infty\le\|\mathbf{a}_0\|_\infty+R_0+R_1=O(1)$;
\item $\mathrm{proj}_{W_\R}(\Psi(\mathbf{a}(n)))\in B(\mathbf{h}_*,\delta)$, so that $Q_\ell(\mathbf{a}(n))\ge\frac12\varepsilon_0>0$ for all $\ell$.
\end{itemize}
Now we check every facet $\mathbf{f}_j$ of $C$.
\begin{itemize}
\item If $\mathbf{f}_j\in W_{\mathrm{near}}$, then, since $\mathbf{f}_j\in\Z^k\cap\mathrm{row}(V)$, we have $\mathbf{f}_j=\mathbf{y}_j^TV$ with $\mathbf{y}_j\in\Lambda^*\subseteq U$, hence $\mathbf{f}_j\in F_U$, and therefore $\mathbf{f}_j\cdot\mathbf{a}(n)=\mathbf{f}_j\cdot\mathbf{a}_0\ge b_j$ for all $n$.
\item If $\mathbf{f}_j\notin W_{\mathrm{near}}$, then $\mathbf{f}_j\cdot\mathbf{d}>0$, so $\mathbf{f}_j\cdot\mathbf{a}(n)=n(\mathbf{f}_j\cdot\mathbf{d})+O(1)\ge b_j$ for all sufficiently large $n$.
\end{itemize}
Hence $\mathbf{a}(n)\in C\cap\Z^k$ for all large $n$. Finally, every subdominant term $\mathbf{v}=(\alpha^*_\ell-\alpha)+\theta(\beta^*_\ell-\beta)\notin W_{\mathrm{near}}$ has $\mathbf{v}\cdot\mathbf{d}>0$, so $\mathbf{v}\cdot\mathbf{a}(n)=n(\mathbf{v}\cdot\mathbf{d})+O(1)\to+\infty$ as $n\to+\infty$, whence $|E_\ell(\mathbf{a}(n))|<\frac14\varepsilon_0$ for large $n$. Therefore $R_\ell(\mathbf{a}(n))>0$ for all $\ell=1,\dots,n_>$ and all sufficiently large $n$. This proves Claim~2.

Since $d_U=s-d_W\le k-1<k$, deciding whether there is $\tilde{\boldsymbol{\lambda}}\in\Pi_{\boldsymbol{\rho}}$ with $(\mu_1^{\tilde{\boldsymbol{\lambda}}},\mu_2^{\tilde{\boldsymbol{\lambda}}})\in\mathcal{W}'_{\boldsymbol{\rho}}(\sigma)$ is an instance of~\eqref{eq:starstar} in at most $k-1$ integer variables, which we decide recursively.

\smallskip\noindent\emph{Termination.} By induction on $k$, the procedure terminates and decides~\eqref{eq:starstar}.
\end{proof}

The following example shows how Lemma~\ref{lem:slope} removes an apparent transcendental relation between monomials.

\begin{example}\label{ex:diag23}
Let $M=\mathrm{diag}(2,3)$, so $\theta=\frac{\log3}{\log2}$, and let $m=3$. The monomials
\[
z_1=2^{-n_1}3^{n_2},\qquad z_2=2^{-(n_1+n_2+n_3)}3^{-n_3},\qquad z_3=2^{n_1}3^{n_3}
\]
satisfy the identity $z_1z_2^\theta z_3^{1+\theta}=1$, which describes a transcendental surface. Writing $z_j=2^{\mathbf{w}_j\cdot\mathbf{n}}$ gives
\[
V=\begin{pmatrix}\mathbf{w}_1\\ \mathbf{w}_2\end{pmatrix}=\begin{pmatrix}-1&\theta&0\\ -1&-1&-1-\theta\end{pmatrix}\qquad\text{and}\qquad\mathbf{w}_3=\Big(\frac{-1}{1+\theta},\frac{-\theta}{1+\theta}\Big)V.
\]
Lemma~\ref{lem:slope} computes $\Lambda^*=\Z\cdot\frac{1}{1+\theta}(1,-1)$, which yields the rational splitting $U_\Q=\spn(1,-1)$, $W_\Q=\spn(1,1)$, $F_U=\spn(0,1,1)$ (so that $\lambda=n_2+n_3$), $\mathbf{r}_W=(-\frac12,-\frac12)\in W_\Q$, and $\mathbf{w}_U=\frac{\theta-1}{2}(0,1,1)\in F_U+\theta F_U$. Setting $v:=2^{\frac12(\mathbf{w}_1+\mathbf{w}_2)\cdot\mathbf{n}}\in\R_{>0}$, the triple $(z_1,z_2,z_3)$ is not dense on the surface $z_1z_2^\theta z_3^{1+\theta}=1$; it lies on the family of algebraic hyperbolas
\[
\frac{z_1}{z_2}=6^{\lambda},\qquad z_1z_2z_3^2=\Big(\frac32\Big)^{\lambda},\qquad(z_1,z_2,z_3)=\big(v\cdot6^{\lambda/2},\ v\cdot6^{-\lambda/2},\ v^{-1}\cdot(3/2)^{\lambda/2}\big),
\]
Tarski--Seidenberg eliminates~$v$, and the remaining condition on the integer~$\lambda$ is an instance in one integer variable, decided recursively as in Step~5 of Proposition~\ref{prop:rank2}; no Schanuel-type statement is needed.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main-rank2}]
We combine Theorem~\ref{thm:main-rank1}, for singular planar matrices, for planar matrices with non-real complex eigenvalues, and for real moduli of rank at most $1$ in any dimension, with Lemma~\ref{lem:normalform}(5), Lemma~\ref{lem:projection}(2) and Proposition~\ref{prop:rank2}, for real spectrum with moduli of rank $2$ in arbitrary dimension. Proposition~\ref{prop:rank2} is applied with $k=m$, $L^{(1)}=L^{(2)}=\mathrm{id}_{\Z^m}$, $C=\{\mathbf{n}\in\R^m:\ n_1\ge0,\ n_{j+1}-n_j\ge1\}$, and the set $\mathcal{W}$ of Lemma~\ref{lem:projection}(2) with its coordinates reordered.
\end{proof}

\section{Infinitely many visits}\label{sec:infinite}

The arguments in this section use only the classical tools recalled in Section~\ref{ss:tools-decision}, and they do not rely on Theorem~\ref{thm:subspace} or on its consequences in Section~\ref{sec:tools}.

We reduce $M$ to an invertible normal form by Lemma~\ref{lem:normalform}. For $\MRinf$ this reduction is valid because
\[
\big|\{n\ge0:\ M^nx\in T\}\big|=\infty\iff\exists s\in\{0,\dots,L-1\}\ \ \big|\{k\ge0:\ (M^L)^kx\in M^{-s}T\}\big|=\infty,
\]
so replacing $M$ by $M^L$ and testing the finite disjunction over the sets $T_s=M^{-s}T$ preserves $\MRinf$, and removing $\ker(M)$ replaces $S$ by $M(S)$ on $\im(M)$.

\begin{proposition}[Unit-modulus matrices]\label{prop:unitmod}
Let $M=\mathrm{diag}(1,\dots,1,R_{\theta_1},\dots,R_{\theta_b})\in\mathrm{GL}_d(\Ralg)$ be such that, for $\gamma:=(e^{i\theta_1},\dots,e^{i\theta_b})\in(\Qbar\cap\T)^b$, the closure $T_\gamma:=\overline{\{\gamma^n:\ n\in\N\}}\subseteq\T^b$ is connected, and let $U(u)$, $u\in T_\gamma$, be the corresponding matrix action, so that $U(\gamma^n)=M^n$. Then for every $x\in\R^d$, algebraic or not,
\begin{equation}\label{eq:inf-criterion}
\big|\{n\in\N:\ M^nx\in T\}\big|=\infty\iff\interior_{T_\gamma}\big(\{u\in T_\gamma:\ U(u)x\in T\}\big)\ne\emptyset.
\end{equation}
Consequently, $\MRinf$ is decidable for such $M$ by Tarski--Seidenberg.
\end{proposition}

\begin{proof}
Let $A_x:=\{u\in T_\gamma:\ U(u)x\in T\}$, a semialgebraic subset of the connected compact torus $T_\gamma$.

($\Leftarrow$) Suppose $\interior_{T_\gamma}(A_x)\ne\emptyset$. If $\dim T_\gamma=0$, then $T_\gamma=\{1\}$, $1\in A_x$, and $M^nx=x\in T$ for all $n\in\N$. If $\dim T_\gamma\ge1$, then $T_\gamma$ has no isolated points; since $\{\gamma^n:\ n\in\N\}$ is dense in $T_\gamma$, the non-empty open set $\interior_{T_\gamma}(A_x)$ contains infinitely many points $\gamma^n$.

($\Rightarrow$) Suppose $\interior_{T_\gamma}(A_x)=\emptyset$. Then $A_x$ is contained in a proper real algebraic subvariety $V\subsetneq T_\gamma$, namely its Zariski closure in $T_\gamma$, which is defined over $\R$. Let $T_{\gamma,\C}\subseteq\Gm^b$ be the Zariski closure of $\langle\gamma\rangle$, an algebraic torus with $T_{\gamma,\C}\cap\T^b=T_\gamma$. By Laurent's theorem~\cite{Laurent84} over $\C$, the intersection of the complex Zariski closure $V_\C\subsetneq T_{\gamma,\C}$ of $A_x$ with the cyclic group $\langle\gamma\rangle\subset T_{\gamma,\C}$ is a finite union of cosets $\bigcup_{i=1}^t\gamma^{r_i}H_i$ contained in $V_\C$, where each $H_i\le\langle\gamma\rangle$. An infinite subgroup $H_i\le\langle\gamma\rangle\cong\Z$ has finite index $q_i\ge1$, that is, $H_i=\langle\gamma^{q_i}\rangle$. Because $T_\gamma$ is a connected compact torus, the map $u\mapsto u^{q_i}$ is surjective on $T_\gamma$, so $\overline{\langle\gamma^{q_i}\rangle}=T_\gamma$, whence $\gamma^{r_i}T_\gamma=T_\gamma\subseteq V_\C$, contradicting $V\subsetneq T_\gamma$. Thus every $H_i$ is trivial, so $V\cap\langle\gamma\rangle$, and hence $\{n\in\N:\ M^nx\in T\}$, is finite.

Finally, the condition $\exists x\in S\ \interior_{T_\gamma}(A_x)\ne\emptyset$ is expressed by the first-order sentence
\[
\exists x\in S\ \ \exists u_0\in T_\gamma\ \ \exists\rho>0\ \ \forall u\in T_\gamma\ \ \big(\|u-u_0\|^2<\rho^2\implies U(u)x\in T\big)
\]
over $(\R;+,\cdot,<)$, and is therefore decidable by Tarski--Seidenberg.
\end{proof}

\begin{proposition}[Real spectrum]\label{prop:realspec}
Let $d\ge1$ and let $M\in\Q^{d\times d}$ be any diagonalizable matrix all of whose eigenvalues are real, with no restriction on the rank of the eigenvalue moduli. Then $\MRinf$ is decidable.
\end{proposition}

\begin{proof}
After removing $\ker(M)$, passing to a real eigenbasis, and replacing $M$ by $M^2$ (splitting $T$ into $T$ and $M^{-1}T$), we have $M=\mathrm{diag}(\lambda_1,\dots,\lambda_d)$ with all $\lambda_i\in\Ralg$, $\lambda_i>0$. Let $P_1,\dots,P_s\in\Ralg[X_1,\dots,X_d]$ be the defining polynomials of $T$. For each $P_\ell(X)=\sum_{\alpha\in\mathcal{A}_\ell}c_{\ell,\alpha}X^\alpha$ we group together all monomials $\alpha\in\mathcal{A}_\ell$ with the same base value $\rho(\alpha):=\prod_{i=1}^d\lambda_i^{\alpha_i}\in\Ralg$, $\rho(\alpha)>0$; equality and order in $\Ralg$ are computable. Ordering the distinct values as $\rho_{\ell,1}>\rho_{\ell,2}>\dots>\rho_{\ell,N_\ell}>0$, we obtain for every $x\in\R^d$ and $n\in\N$
\[
P_\ell(M^nx)=\sum_{j=1}^{N_\ell}Q_{\ell,j}(x)\,\rho_{\ell,j}^n,\qquad Q_{\ell,j}(x):=\sum_{\rho(\alpha)=\rho_{\ell,j}}c_{\ell,\alpha}x^\alpha\in\Ralg[x_1,\dots,x_d].
\]
Because $\rho_{\ell,1}>\rho_{\ell,2}>\dots>\rho_{\ell,N_\ell}>0$, for every fixed $x\in\R^d$ there is $N_0(x)$ such that for all $n\ge N_0(x)$ the sign $\sgn(P_\ell(M^nx))\in\{-1,0,+1\}$ is constant, equal to $\sgn(Q_{\ell,j}(x))$ for the smallest index $j\in\{1,\dots,N_\ell\}$ with $Q_{\ell,j}(x)\ne0$, or to $0$ if $Q_{\ell,j}(x)=0$ for all $j$. Each condition $\lim_{n\to\infty}\sgn(P_\ell(M^nx))=\sigma$, for $\sigma\in\{-1,0,+1\}$, is therefore an explicit quantifier-free semialgebraic condition on $x$. For $\sigma\in\{-1,+1\}$, with $\bowtie_{+1}$ standing for $>$ and $\bowtie_{-1}$ for $<$, it reads
\[
\bigvee_{j=1}^{N_\ell}\Big(Q_{\ell,1}(x)=\dots=Q_{\ell,j-1}(x)=0\ \wedge\ Q_{\ell,j}(x)\mathrel{\bowtie_\sigma}0\Big),
\]
and for $\sigma=0$ (eventual vanishing) it is the conjunction
\[
Q_{\ell,1}(x)=Q_{\ell,2}(x)=\dots=Q_{\ell,N_\ell}(x)=0
\]
of the vanishing of all grouped coefficients. The conjunction is needed: for $M=\mathrm{diag}(2,1)$, $x=(0,1)$ and $P(X,Y)=X+Y$, the leading coefficient $Q_1(x)=x_1$ vanishes, yet $P(M^nx)=1$ for all $n$. Substituting these asymptotic sign conditions into the Boolean formula that defines $T$ produces an explicit semialgebraic condition $\Phi_\infty(x)$ such that, for every $x\in\R^d$, $|\{n\in\N:\ M^nx\in T\}|=\infty$ if and only if $\Phi_\infty(x)$ holds. Deciding $\exists x\in S\ \Phi_\infty(x)$ by Tarski--Seidenberg decides $\MRinf$.
\end{proof}

\begin{proposition}[Planar scaled rotations]\label{prop:scaledrot}
Let $M=rR_\theta\in\mathrm{GL}_2(\Ralg)$ with $r>0$, $r\ne1$, and $e^{i\theta}\in\Qbar\cap\T$ not a root of unity. Then $\MRinf$ is decidable.
\end{proposition}

\begin{proof}
We first test whether $0\in S\cap T$; if so, the answer is yes. Otherwise we restrict to $S^*:=S\setminus\{0\}$. If $r<1$, we apply the algebraic inversion $(X,Y)\mapsto\big(X/(X^2+Y^2),\,Y/(X^2+Y^2)\big)$, which conjugates $rR_\theta$ to $r^{-1}R_\theta$ and preserves the semialgebraicity of $S^*$ and $T\setminus\{0\}$. So we may assume $r>1$.

We work in polar coordinates $(R,\psi)\in\R_{>0}\times S^1$. Using effective Puiseux expansions, as $R\to+\infty$, of the finitely many algebraic curves $P_j(X,Y)=0$ that bound $T$, we compute the finite set of critical asymptotic angles $\Psi_{\mathrm{crit}}=\{\psi_1,\dots,\psi_K\}\subset S^1$, each with $e^{i\psi_j}\in\Qbar\cap\T$. They partition $S^1\setminus\Psi_{\mathrm{crit}}$ into open arcs $I_1,\dots,I_K$ such that for every arc $I_j$ and every compact sub-arc $J\subset I_j$ there is $R_0(J)$ for which the sector $\{Re^{i\psi}:\ R>R_0(J),\ \psi\in J\}$ lies either entirely inside $T$ or entirely outside $T$. Whether $T$ contains an open asymptotic sector is expressed by the first-order sentence
\[
\exists u_0\in S^1\ \ \exists\delta>0\ \ \exists R_0>0\ \ \forall R>R_0\ \ \forall u\in S^1\ \ \big(\|u-u_0\|<\delta\implies Ru\in T\big),
\]
which is decidable by Tarski--Seidenberg.

\emph{Case 1: $T$ contains an open asymptotic sector.} Then some open arc $I_j$ is asymptotically inside $T$. For every $x=\rho e^{i\phi}\in S^*$, the angles $\phi+n\theta\bmod2\pi$ visit any compact sub-arc $J\subset I_j$ infinitely often and $r^n\rho\to+\infty$, so $M^nx\in T$ for infinitely many $n$. The answer is yes if and only if $S^*\ne\emptyset$.

\emph{Case 2: $T$ contains no open asymptotic sector.} For sufficiently large $R_0$, the Puiseux expansions at infinity of the curves bounding $T$~\cite{BCR98} write $T\cap\{|z|>R_0\}$ as a finite disjoint union of
\begin{enumerate}[label=(\alph*)]
\item \emph{algebraic branches of width zero:} curves $C_\ell=\{Re^{i\alpha_\ell(R)}:\ R>R_0\}$ lying on irreducible real algebraic curves $V_\ell=\{P_\ell(X,Y)=0\}$ with $P_\ell\in\Ralg[X,Y]$; and
\item \emph{asymptotic horns of positive width:} sets $H_s=\{Re^{i\psi}:\ R>R_0,\ \alpha_s(R)<\psi-\psi_{j(s)}<\beta_s(R)\}$ whose boundary angles $\alpha_s(R)<\beta_s(R)$, given by Puiseux expansions of the bounding algebraic curves, both tend to $0$ as $R\to+\infty$, with $|\alpha_s(R)|,|\beta_s(R)|\le C_sR^{-\gamma_s}$ for $R>R_0$, for explicit constants $C_s>0$ and $\gamma_s\in\Q_{>0}$.
\end{enumerate}
We decide by Tarski--Seidenberg whether there is at least one horn of positive width, that is, whether $\forall R_0>0\ \exists R>R_0\ \interior_{S^1}(\{u\in S^1:\ Ru\in T\})\ne\emptyset$.

\emph{Subcase 2(i): there is no horn of positive width,} so that $T\cap\{|z|>R_0\}$ is a finite union of curves $C_1,\dots,C_q$. We claim that no point $x\in S^*$ visits $T$ infinitely often. Suppose that $x\in S^*$ does. Since $r^n\|x\|\to+\infty$, by the pigeonhole principle $x$ visits a single unbounded branch $C_\ell\subset V=\{P(X,Y)=0\}\subset\R^2$ for infinitely many $n$, where $P\in\Ralg[X,Y]$ has degree $D\ge1$; let $P_D\ne0$ be its leading homogeneous part. The sequence $u_n:=P(M^nx)$ is a linear recurrence sequence over $\C$, since the entries of $M^nx$ are linear combinations of $(re^{i\theta})^n$ and $(re^{-i\theta})^n$, and it has infinitely many zeros. By the Skolem--Mahler--Lech theorem, which holds over every field of characteristic zero, there are integers $L\ge1$ and $s_0\ge0$ with $P(M^{Lm+s_0}x)=0$ for every $m\ge0$. Write $n_m:=Lm+s_0$ and $\phi_m:=\arg x+n_m\theta\pmod{2\pi}$. Since $P-P_D$ has degree at most $D-1$ and $\|M^{n_m}x\|=r^{n_m}\|x\|\to\infty$,
\[
0=(r^{n_m}\|x\|)^{-D}P(M^{n_m}x)=P_D(\cos\phi_m,\sin\phi_m)+O\big((r^{n_m}\|x\|)^{-1}\big),
\]
so that $P_D(\cos\phi_m,\sin\phi_m)\to0$ as $m\to\infty$.
Because $L\theta/\pi\notin\Q$, the directions $\phi_m$ are dense in $S^1$, so every $\phi^*\in S^1$ is the limit of a subsequence $\phi_{m_i}\to\phi^*$; passing to this subsequence and using continuity of $P_D$ gives $P_D(\cos\phi^*,\sin\phi^*)=0$ for every $\phi^*\in S^1$. A homogeneous polynomial that vanishes on the whole unit circle is zero, which contradicts $P_D\ne0$. The answer is no.

\emph{Subcase 2(ii): there is at least one horn $H_s$ of positive width.} We decide by Tarski--Seidenberg whether $\arg(S^*):=\{x/\|x\|:\ x\in S^*\}\subseteq S^1$ has non-empty interior in $S^1$.
\begin{itemize}
\item \emph{If $\interior_{S^1}(\arg(S^*))\ne\emptyset$, the answer is yes.} By semialgebraic choice there is a semialgebraic map $\sigma$ with values in $S^*$, defined on an open arc of $\interior_{S^1}(\arg(S^*))$, with $\arg(\sigma(t))=t$; a semialgebraic function of one variable is continuous outside a finite set, so $\sigma$ is continuous on a closed subarc $[a,b]$, $a<b$. Its angle $\phi(t):=\arg(\sigma(t))=t$ is strictly increasing, and since $[a,b]$ is compact and $0\notin S^*$, there are $0<\rho_{\min}\le\|\sigma(t)\|\le\rho_{\max}<\infty$ on $[a,b]$. We construct inductively nested compact intervals $[a,b]\supset[a_1,b_1]\supset[a_2,b_2]\supset\cdots$, with $a_k<b_k$, and integers $n_1<n_2<\cdots$ such that $M^{n_k}\sigma(t)\in H_s$ for all $t\in[a_k,b_k]$. Given $[a_{k-1},b_{k-1}]$, we first fix a compact inner subinterval $[a'_k,b'_k]\subset(a_{k-1},b_{k-1})$, with $a'_k<b'_k$, and $\varepsilon_k>0$ with $[a'_k-\varepsilon_k,b'_k+\varepsilon_k]\subset(a_{k-1},b_{k-1})$, and set $\delta_k:=\varepsilon_k$; since $\phi(t)=t$, we have $\phi(t_0+\varepsilon_k)-\phi(t_0)=\phi(t_0)-\phi(t_0-\varepsilon_k)=\delta_k$ for every $t_0$. These choices do not depend on $n_k$. Since $\theta/\pi\notin\Q$, the set of $n$ with $\psi_{j(s)}-n\theta\in(\phi(a'_k),\phi(b'_k))\pmod{2\pi}$ is infinite, so we may choose $n_k>n_{k-1}$ in this set so large that $r^{n_k}\rho_{\min}>R_0$ and $C_s(r^{n_k}\rho_{\min})^{-\gamma_s}<\frac12\delta_k$; write $\phi(t_0)+n_k\theta\equiv\psi_{j(s)}\pmod{2\pi}$ with $t_0\in(a'_k,b'_k)$, and fix the real lift of $\psi_{j(s)}$ for which this congruence is an equality; $f_k$ below uses that lift. Since $|\alpha_s(R)|,|\beta_s(R)|\le C_sR^{-\gamma_s}$ and $\|\sigma(t)\|\ge\rho_{\min}$ on $[a,b]$, the continuous midpoint residual
\[
f_k(t):=\big(\phi(t)+n_k\theta-\psi_{j(s)}\big)-\frac12\Big(\alpha_s\big(r^{n_k}\|\sigma(t)\|\big)+\beta_s\big(r^{n_k}\|\sigma(t)\|\big)\Big)
\]
satisfies $f_k(t_0+\varepsilon_k)\ge\delta_k-C_s(r^{n_k}\rho_{\min})^{-\gamma_s}>\frac12\delta_k>0$ and, symmetrically, $f_k(t_0-\varepsilon_k)<-\frac12\delta_k<0$; this covers two-sided horns as well as one-sided horns with $0<\alpha_s<\beta_s$. By the intermediate value theorem there is $t_*\in(t_0-\varepsilon_k,t_0+\varepsilon_k)$ with $f_k(t_*)=0$, so that the angle of $M^{n_k}\sigma(t_*)$, measured from $\psi_{j(s)}$, lies at the midpoint of the open interval $(\alpha_s(r^{n_k}\|\sigma(t_*)\|),\beta_s(r^{n_k}\|\sigma(t_*)\|))$. By continuity there is a compact subinterval $[a_k,b_k]\subset(a_{k-1},b_{k-1})$, with $a_k<b_k$, around $t_*$ on which $M^{n_k}\sigma(t)\in H_s$. By Cantor's intersection theorem, any $t_*\in\bigcap_{k\ge1}[a_k,b_k]$ gives a point $x_*:=\sigma(t_*)\in S^*$ with $M^{n_k}x_*\in H_s\subseteq T$ for all $k\ge1$.
\item \emph{If $\interior_{S^1}(\arg(S^*))=\emptyset$, the answer is no.} Since $S^*$ is semialgebraic, $\arg(S^*)\subset S^1$ is a finite set of angles $\{\phi_1,\dots,\phi_L\}$ with $e^{i\phi_\ell}\in\Qbar\cap\T$. For a fixed $x=\rho e^{i\phi_\ell}\in S^*$, the condition $M^nx\in H_s$ requires
\[
\big\|n\theta+(\phi_\ell-\psi_{j(s)})\big\|_{\R/2\pi\Z}=\big|n\log e^{i\theta}+\log e^{i(\phi_\ell-\psi_{j(s)})}-2k\log(-1)\big|\le C_s(r^n\rho)^{-\gamma_s}
\]
for an integer $k$ with $|k|\le n+1$. By the theorem of Baker~\cite{Baker66} and Baker--W\"ustholz~\cite{BW93} on linear forms in three logarithms of algebraic numbers, there is $C>0$ such that $\|n\theta+(\phi_\ell-\psi_{j(s)})\|_{\R/2\pi\Z}\ge(n+2)^{-C}$ for every $n\ge0$ with at most one exception (an exact hit; two exact hits $n\ne n'$ would make $e^{i(n-n')\theta}=1$). Since $(n+2)^{-C}$ is much larger than $C_s\rho^{-\gamma_s}r^{-\gamma_sn}$ for all large $n$, the point $x$ visits each horn $H_s$ only finitely often; by Subcase~2(i), it visits each curve $C_\ell$ only finitely often. Thus no $x\in S^*$ visits $T$ infinitely often.
\end{itemize}
\end{proof}

\begin{remark}[Liouville points in higher dimension]\label{rem:liouville}
For $d=4$, let $M=\mathrm{diag}(2R_{\theta_1},2R_{\theta_2})$ with $e^{i\theta_1},e^{i\theta_2}$ algebraic and $e^{i(\theta_1-\theta_2)}$ not a root of unity, let $S_{\mathrm{diag}}=\{(\cos\phi,\sin\phi,\cos\phi,\sin\phi):\phi\in\R\}$, and let $T=\{X_1>0,\ Y_1^2<X_1,\ X_2>0,\ Y_2^2<X_2\}$. Both angular projections of $S_{\mathrm{diag}}$ are all of $S^1$, yet $M^nx\in T$ for $x\in S_{\mathrm{diag}}$ forces $\|n(\theta_1-\theta_2)\|_{\R/2\pi\Z}<\pi\cdot2^{-n/2}$, which holds for only finitely many $n$ by Baker's theorem. On the other hand, for the source $S^1\times S^1$ one can construct, by nested intervals as in Subcase~2(ii) of the proof of Proposition~\ref{prop:scaledrot}, pairs $(\phi_1,\phi_2)$ with infinitely many visits. No such pair has $e^{i\phi_1}$ and $e^{i\phi_2}$ both algebraic: choose $j$ with $e^{i\theta_j}$ not a root of unity (one exists, since $e^{i(\theta_1-\theta_2)}$ is not); a visit at time $n$ forces $\|\phi_j+n\theta_j\|_{\R/2\pi\Z}<\frac{\pi}{2}\,2^{-n/2}$, which by Baker's theorem holds for only finitely many $n$ if $e^{i\phi_j}$ is algebraic. Thus every starting point with infinitely many visits has a transcendental coordinate, with an approximation property of Liouville type. Extending Proposition~\ref{prop:scaledrot} to $d\ge4$ with $r>1$ and several complex rotations would require simultaneous Diophantine approximation on higher-dimensional semialgebraic angular submanifolds of $T_\gamma$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:main-inf}]
We combine Proposition~\ref{prop:unitmod} (unit modulus, arbitrary $d$), Proposition~\ref{prop:realspec} (real spectrum, arbitrary $d$ and arbitrary modulus rank), and Proposition~\ref{prop:scaledrot} (planar scaled rotations). Planar rotations are covered by Proposition~\ref{prop:unitmod}, and planar matrices with real eigenvalues, singular or not, by Proposition~\ref{prop:realspec}. The remaining planar case is a scaled rotation whose rotation part has finite order, $M=rR_\theta$ with $r\ne1$ and $e^{i\theta}$ a root of unity of order $q$; for example $M=\left(\begin{smallmatrix}0&-2\\2&0\end{smallmatrix}\right)$, with eigenvalues $\pm2i$ and $q=4$. Then $M^q=r^qR_{q\theta}=r^qI$ has real spectrum, and splitting the times modulo $q$,
\[
\big|\{n:\ M^nx\in T\}\big|=\infty\iff\exists s\in\{0,\dots,q-1\}\ \ \big|\{k:\ (M^q)^kx\in M^{-s}T\}\big|=\infty,
\]
which reduces this case to finitely many instances of Proposition~\ref{prop:realspec}.
\end{proof}

\section{Discussion}\label{sec:discussion}

\emph{Modulus rank three.} Theorem~\ref{thm:main-rank2}(1) stops at modulus rank two. Its proof uses that a single ratio $\theta = \log\mu_2/\log\mu_1$ is transcendental. At modulus rank three, for instance for $M = \mathrm{diag}(2,3,5)$, the same step would need information on the simultaneous behavior of two such ratios, of the kind addressed by the Four Exponentials Conjecture~\cite{Lang66,Waldschmidt00}. We do not claim that rank three is undecidable, nor that it is equivalent to that conjecture; we only record that the method of Section~\ref{sec:rank2} does not extend to rank three without new transcendence input.

\emph{Complex spectrum of modulus rank two.} In dimension $d \ge 3$, a map such as $\mathrm{diag}(2) \oplus 3R_\varphi$, with $R_\varphi$ an irrational rotation, has modulus rank two and a non-real spectrum. Here the scale variables of Section~\ref{sec:rank2} and the torus variables of Section~\ref{sec:rank1} interact, and neither argument applies as it stands.

\emph{Infinitely many visits beyond the plane.} Theorem~\ref{thm:main-inf}, even applied to a power $M^q$, does not cover maps in dimension $d \ge 3$ that have an eigenvalue $\lambda$ with $\lambda/|\lambda|$ not a root of unity and a nonzero eigenvalue of modulus different from $1$, for instance $2R_\theta \oplus (2)$ on $\R^3$ with $e^{i\theta}$ not a root of unity. For scaled rotations in dimension $d \ge 4$ with two rotation blocks, the answer to $\MRinf$ can depend on transcendental starting points: a thin target can be hit infinitely often from Liouville-type points although no algebraic point does so (Remark~\ref{rem:liouville}). Extending our method to this case appears to require simultaneous Diophantine approximation on semialgebraic submanifolds of the torus.

\emph{Complexity.} We have not analysed the complexity of our procedures. Every bound they use is explicit, but already the bound $\SB$ in Theorem~\ref{thm:subspace} is doubly exponential in $r$.

\emph{Non-diagonalizable maps.} For non-diagonalizable $M$, multiple reachability is undecidable from dimension $10$ on~\cite{KKOW}. In dimensions $2$ to $9$, its decidability for arbitrary semialgebraic targets remains open; in the plane, halfplane targets are decidable~\cite{KKOW}.

\needspace{8\baselineskip}
We collect these cases as sharp questions.

\begin{question}\label{q:open}
Let $R_\varphi$ be the rotation of the plane with $\cos\varphi = 3/5$ and $\sin\varphi = 4/5$; it has rational entries, and $e^{i\varphi} = (3+4i)/5$ is not a root of unity. Is multiple reachability decidable in each of the following cases? (For $m = 1$, cases (1), (2) and (4) lie in dimension at most $3$, where~\cite{AOW19} decides them.)
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\MRge{m}$, $m \ge 2$, for $M = \mathrm{diag}(2,3,5)$ (modulus rank three).
\item $\MRge{m}$, $m \ge 2$, for $M = \mathrm{diag}(2) \oplus 3R_\varphi$ on $\R^3$ (complex spectrum of modulus rank two).
\item $\MRinf$ for $M = 2R_\varphi \oplus (2)$ on $\R^3$. (Theorem~\ref{thm:main-rank1} decides $\MRge{m}$ for this map, whose modulus rank is $1$.)
\item $\MRge{m}$, $m \ge 2$, for a non-diagonalizable $M \in \Q^{2\times 2}$ and arbitrary semialgebraic targets.
\end{enumerate}
\end{question}

\emph{A companion paper.} The companion paper~\cite{Goel26} uses Theorems~\ref{thm:subspace} and~\ref{thm:sunit} to decide the monadic second-order theory of the natural numbers with their order and the set of non-negative values of a non-degenerate simple integer linear recurrence, when no product of powers of its normalized dominant roots $\lambda/|\lambda|$ is a root of unity other than~$1$. When the recurrence has three dominant roots, it decides this theory with classical tools only.

\appendix

\section{Proofs of the effective tools}\label{app:tools}

As in Section~\ref{sec:tools}, $d$ denotes the degree of the number field $K$. We use the notation of Section~\ref{ss:heights}.

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:sunit}}{Proof of the S-unit theorem}}

We proceed by strong induction on $m\ge2$.

\emph{Base case $m=2$.} The equation $a_1x_1+a_2x_2=0$ gives $x_2/x_1=-a_1/a_2$, so $h(x_1,x_2)=h(1,-a_1/a_2)\le h(a_1)+h(a_2)\le2H_a$.

\emph{Inductive step, $m\ge3$.} Set $r:=m-1\ge2$ and enlarge $S$ to $S':=S\cup\bigcup_{i=1}^mS(a_i)$. By~\eqref{eq:placesupport},
\[
\Sigma_{S'}=\sum_{v\in S'}\log N(\mathfrak{p}_v)\le\Sigma_S+2mdH_a.
\]
Every $x_i$, $1\le i\le m$, lies in $\mathcal{O}_{K,S'}^\times$, so $\|x'\|_v=1$ for all $v\in M_K^0\setminus S'$, where $x':=(x_1,\dots,x_r)\in K^r\setminus\{0\}$. We define $R=m=r+1$ linear forms on $K^r$,
\[
L_i(X):=X_i\quad(1\le i\le r),\qquad L_m(X):=-\frac{1}{a_m}\sum_{i=1}^ra_iX_i,
\]
so that $L_m(x')=x_m$. Each coordinate form has $h_{\mathrm{form}}(L_i)=0$, and
\[
h_{\mathrm{form}}(L_m)=h(1,-a_1/a_m,\dots,-a_r/a_m)\le mH_a;
\]
hence $h(L)\le mH_a$.

For each place $u\in M_K^\infty\cup S'$ we pick an index $j(u)\in\{1,\dots,m\}$ maximizing $|x_i|_u$, and we let the frame at $u$ consist of the forms $L_i$ with $i\in\{1,\dots,m\}\setminus\{j(u)\}$. These forms are linearly independent over $K$ at every $u$: for $j(u)=m$ they form the standard basis, and for $j(u)=j\le r$ the coefficient $-a_j/a_m$ of $X_j$ in $L_m$ is nonzero. Moreover $|x_{j(u)}|_u=\max(\|x'\|_u,|x_m|_u)\ge\|x'\|_u$, so
\[
\frac{\prod_{i\ne j(u)}|L_i(x')|_u}{\|x'\|_u^r}=\frac{\prod_{i=1}^m|x_i|_u}{|x_{j(u)}|_u\cdot\|x'\|_u^r}\le\frac{\prod_{i=1}^m|x_i|_u}{\|x'\|_u^{r+1}}.
\]
We take the product over all $w\in M_K^\infty$, with exponent $n_w$, and over all $v\in S'$. The numerator becomes $\prod_{i=1}^m\big(\prod_{w\in M_K^\infty}|x_i|_w^{n_w}\prod_{v\in S'}|x_i|_v\big)=1$, because $x_i\in\mathcal{O}_{K,S'}^\times$, and the denominator becomes $H_K(x')^{r+1}=\exp((r+1)d\,h(x'))$, because $\|x'\|_v=1$ for all $v\notin S'$. Hence
\[
\Pi(L,S',f_I,f_F;x')\le\exp\big(-(r+1)d\,h(x')\big)=\exp\Big(-\Big(r+\frac{1}{0+1}\Big)d\,h(x')\Big).
\]
We apply Theorem~\ref{thm:subspace} with $t=0$ and $T=S'$, and put
\[
B_0:=\SB(m-1,m,d,0)\cdot\big(1+mH_a+\log|\disc(K)|+\Sigma_S+2mdH_a\big).
\]
If $h(x')\le B_0$, then, since $x_m=-\frac{1}{a_m}\sum_{i=1}^ra_ix_i$, the triangle inequality at the archimedean places and the ultrametric inequality at the finite places give
\[
h(x_1,\dots,x_m)\le h(x')+mH_a+\log m\le B_0+mH_a+\log m.
\]

Otherwise $h(x')>B_0$, and Theorem~\ref{thm:subspace} produces $y=(y_1,\dots,y_{m-1})\in K^{m-1}\setminus\{0\}$ such that $\sum_{i=1}^{m-1}y_ix_i=0$ and $h(y)\le B_y:=4^{m-1}m^2(1+mH_a)$. We normalize $y$ so that one coordinate equals $1$; then $h(y_i)\le B_y$ for all $i$. Let $\supp(y):=\{i\in\{1,\dots,m-1\}:\ y_i\ne0\}\ne\emptyset$, and choose a minimal non-empty subset $I\subseteq\supp(y)$ such that $\sum_{i\in I}y_ix_i=0$. Since $y_ix_i\ne0$ for every $i\in I$, we have $2\le|I|\le m-1$, and the equation $\sum_{i\in I}y_ix_i=0$ has no proper non-empty vanishing subsum. By the induction hypothesis applied to $|I|<m$, with the coefficients $y_i$ of height at most $B_y$, the projective height of $(x_i)_{i\in I}$ satisfies
\[
h\big((x_i)_{i\in I}\big)\le C_I:=B_{\mathrm{unit}}\big(|I|,d,\log|\disc(K)|,\Sigma_S,B_y\big).
\]
Fix $i_0\in I$ and set $\rho_i:=x_i/x_{i_0}\in K^\times$ for $i\in I$, so that $h(\rho_i)\le C_I$. Substituting $x_i=\rho_ix_{i_0}$ for $i\in I$ into~\eqref{eq:sunit} yields the collapsed equation with $m':=m-|I|+1\in\{2,\dots,m-1\}$ terms
\[
a'_{i_0}x_{i_0}+\sum_{k\notin I}a_kx_k=0,\qquad a'_{i_0}:=\sum_{i\in I}a_i\rho_i.
\]
It has the following two properties.
\begin{enumerate}[label=(\roman*)]
\item $a'_{i_0}\ne0$, because $a'_{i_0}x_{i_0}=\sum_{i\in I}a_ix_i$ and $I$ is a proper non-empty subset of $\{1,\dots,m\}$, so that $a'_{i_0}=0$ would contradict the non-degeneracy of~\eqref{eq:sunit}.
\item The collapsed equation has no proper non-empty vanishing subsum. Indeed, if a non-empty subset $J\subsetneq\{i_0\}\cup(\{1,\dots,m\}\setminus I)$ had vanishing sum, then either $i_0\notin J$, and $J$ would be a proper vanishing subsum of~\eqref{eq:sunit}, or $i_0\in J$, and $(J\setminus\{i_0\})\cup I$ would be a proper vanishing subsum of~\eqref{eq:sunit}; both are impossible.
\end{enumerate}
Moreover $h(a'_{i_0})\le\log|I|+\sum_{i\in I}\big(h(a_i)+h(\rho_i)\big)\le\log m+m(H_a+C_I)=:H'$. By the induction hypothesis for $m'<m$, the projective tuple $(x_{i_0},(x_k)_{k\notin I})$ satisfies
\[
h\big(x_{i_0},(x_k)_{k\notin I}\big)\le C':=B_{\mathrm{unit}}\big(m',d,\log|\disc(K)|,\Sigma_S,\max(H_a,H')\big).
\]
Combining $h(x_i/x_{i_0})\le C_I$ for $i\in I$ with $h(x_k/x_{i_0})\le C'$ for $k\notin I$ through
\[
h(x_1,\dots,x_m)=h\big(1,(x_i/x_{i_0})_{i\ne i_0}\big)\le\sum_{i\ne i_0}h(x_i/x_{i_0})
\]
yields the explicitly computable bound $h(x_1,\dots,x_m)\le m\max(C_I,C')$. The quantities $C_I$, $H'$, $m'$ and $C'$ depend on $I$ only through $|I|\in\{2,\dots,m-1\}$. Hence the maximum of $B_0+mH_a+\log m$ and of the bounds $m\max(C_I,C')$ over the finitely many possible values of $|I|$ is an explicitly computable admissible value of $B_{\mathrm{unit}}(m,d,\log|\disc(K)|,\Sigma_S,H_a)$, which completes the induction.
\qed

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:evertse}}{Proof of the lower bound}}

Let $J\subseteq\{1,\dots,q\}$ be minimal with $\sum_{j\in J}U_j=\sum_{j=1}^qU_j\ne0$. Then no proper non-empty subset $I\subsetneq J$ satisfies $\sum_{j\in I}U_j=0$, since otherwise $J\setminus I\subsetneq J$ would have the same sum. Put $r:=|J|\in\{1,\dots,q\}$. We prove by strong induction on $r\ge1$ that there is an explicitly computable threshold $H_0^*(r,K,S_0,H_\xi,H_c,p,\varepsilon)>0$ such that, for every $H_c\ge0$ and every rational $\varepsilon>0$, the following statement $\mathrm{P}(r)$ holds: for every index set $J$ of size $r$, all $c_j\in K^\times$ ($j\in J$) with $\max_{j\in J}h(c_j)\le H_c$, every $B\ge H_0^*$ and all $\mathbf{e}^{(j)}\in\Z^p$ ($j\in J$) with $\max_{j\in J}\|\mathbf{e}^{(j)}\|_\infty\le B$, if the terms $U_j:=c_j\prod_{i=1}^p\xi_i^{e^{(j)}_i}$ satisfy $\sum_{j\in J}U_j\ne0$ and have no proper non-empty vanishing subsum, then $\big|\sum_{j\in J}U_j\big|_{w_0}\ge\big(\max_{j\in J}|U_j|_{w_0}\big)\exp(-\varepsilon B)$. The point is that $\mathrm{P}(r)$ ranges over all coefficient lists of height at most $H_c$, not only over sub-lists of $c_1,\dots,c_q$: the inductive step applies it to a collapsed sum with new coefficients. Applying $\mathrm{P}(|J|)$ to the minimal $J$ above and taking $H_0:=\max_{1\le r\le q}H_0^*(r,K,S_0,H_\xi,H_c,p,\varepsilon)$ proves the theorem.

\emph{Base case $r=1$, $J=\{j_0\}$.} Here $|\sum_{j\in J}U_j|_{w_0}=|U_{j_0}|_{w_0}\ge|U_{j_0}|_{w_0}\exp(-\varepsilon B)$ for all $B\ge0$.

\emph{Inductive step, $r\ge2$.} We relabel so that $J=\{1,\dots,r\}$, enlarge $S_0$ to $S':=S_0\cup\bigcup_{j=1}^rS(c_j)$, so that $\Sigma_{S'}\le\Sigma_{S_0}+2rdH_c$ by~\eqref{eq:placesupport}; in every constant below we replace $\Sigma_{S'}$ by this upper bound, which is allowed because each constant is non-decreasing in $\Sigma_{S'}$ (for $B_{\mathrm{unit}}$ by Theorem~\ref{thm:sunit}). The constants then depend on the $c_j$ only through $H_c$; this is what lets us apply the induction hypothesis to the collapsed sum below, whose coefficients depend on the solution. We form $x:=(U_1,\dots,U_r)\in(\mathcal{O}_{K,S'}^\times)^r\subset K^r\setminus\{0\}$. Then $\|x\|_v=1$ for all $v\in M_K^0\setminus S'$,
\[
\prod_{w\in M_K^\infty}\prod_{j=1}^r|U_j|_w^{n_w}\prod_{v\in S'}\prod_{j=1}^r|U_j|_v=1,\qquad\text{and}\qquad h(x)\le\sum_{j=1}^rh(U_j)\le rH_c+rpH_\xi B.
\]
Suppose, for a contradiction, that $|\sum_{j=1}^rU_j|_{w_0}<\big(\max_{j\in J}|U_j|_{w_0}\big)\exp(-\varepsilon B)$. Let $L_j(X)=X_j$ for $1\le j\le r$ and $L_{r+1}(X)=\sum_{j=1}^rX_j$, so that $h(L)=0$. We take the coordinate forms $L_1,\dots,L_r$ as the frame at every place except $w_0$; at $w_0$ we replace $L_{j_0}$ by $L_{r+1}$, for an index $j_0$ with $|U_{j_0}|_{w_0}=\|x\|_{w_0}=\max_{j\in J}|U_j|_{w_0}$. Then
\[
\Pi(L,S',f_I,f_F;x)=\bigg(\frac{|\sum_{j=1}^rU_j|_{w_0}}{\|x\|_{w_0}}\bigg)^{n_{w_0}}H_K(x)^{-r}<\exp(-n_{w_0}\varepsilon B)\cdot\exp\big(-rd\,h(x)\big).
\]
Choose $t_0:=\big\lceil\frac{2drpH_\xi}{\varepsilon}\big\rceil\in\N$ and require $B\ge H_1:=\frac{2drH_c}{\varepsilon(t_0+1)}+1$. Then $\frac{d\,h(x)}{t_0+1}\le\varepsilon B\le n_{w_0}\varepsilon B$, so
\[
\Pi(L,S',f_I,f_F;x)\le\exp\Big(-\Big(r+\frac{1}{t_0+1}\Big)d\,h(x)\Big).
\]
Let $B_x:=\SB(r,r+1,d,t_0)\cdot\big(1+\log|\disc(K)|+\Sigma_{S'}\big)$.

\emph{Subcase 1: $h(x)\le B_x$.} Consider the nonzero algebraic number
\[
\alpha:=\frac{\sum_{j=1}^rU_j}{U_{j_0}}=1+\sum_{j\ne j_0}\frac{U_j}{U_{j_0}}\in K^\times.
\]
Since $h(U_j/U_{j_0})\le h(x)\le B_x$ for every $j$, we have $h(\alpha)\le\log r+(r-1)B_x$, and Liouville's inequality~\eqref{eq:liouville} gives
\[
\frac{|\sum_{j=1}^rU_j|_{w_0}}{\max_{j\in J}|U_j|_{w_0}}=|\alpha|_{w_0}\ge\exp\big(-d(\log r+(r-1)B_x)\big).
\]
This contradicts the assumption as soon as $B\ge H_2:=\frac{d(\log r+(r-1)B_x)}{\varepsilon}+1$.

\emph{Subcase 2: $h(x)>B_x$.} Theorem~\ref{thm:subspace} produces $y=(y_1,\dots,y_r)\in K^r\setminus\{0\}$ with $y\cdot x=0$ and $h(y)\le B_y:=4^r(r+1)^2$. We normalize one coordinate of $y$ to $1$, so that $h(y_j)\le B_y$ for all $j$, put $\supp(y):=\{j\in\{1,\dots,r\}:\ y_j\ne0\}\ne\emptyset$, and choose a minimal non-empty subset $I\subseteq\supp(y)$ with $\sum_{j\in I}y_jU_j=0$. Since $y_jU_j\ne0$ for all $j\in I$, we have $2\le|I|\le r$.
\begin{itemize}
\item \emph{If $|I|=r$.} Theorem~\ref{thm:sunit}, applied to the non-degenerate $S'$-unit equation $\sum_{j=1}^ry_jU_j=0$, gives $h(x)\le B_{\mathrm{full}}:=B_{\mathrm{unit}}(r,d,\log|\disc(K)|,\Sigma_{S'},B_y)$. Repeating the Liouville calculation of Subcase~1 with $B_{\mathrm{full}}$ in place of $B_x$ yields a contradiction for $B\ge H_3:=\frac{d(\log r+(r-1)B_{\mathrm{full}})}{\varepsilon}+1$.
\item \emph{If $2\le|I|\le r-1$.} This subcase arises only for $r\ge3$; for $r=2$ every minimal $I$ has $|I|=2=r$, so only the previous subcase occurs, and we set $H_4:=0$ below. Let
\[
C_{\max}:=\max_{2\le m'\le r-1}B_{\mathrm{unit}}\big(m',d,\log|\disc(K)|,\Sigma_{S'},B_y\big),
\]
which does not depend on $I$. Theorem~\ref{thm:sunit}, applied to $\sum_{j\in I}y_jU_j=0$, gives $h((U_j)_{j\in I})\le C_{\max}$. Fix $j_*\in I$ maximizing $|U_j|_{w_0}$ over $j\in I$, and set $\rho_j:=U_j/U_{j_*}\in K^\times$, so that $h(\rho_j)\le C_{\max}$. We collapse the subsum over $I$:
\[
\sum_{j=1}^rU_j=\widetilde{U}_{j_*}+\sum_{k\notin I}U_k,\qquad\widetilde{U}_{j_*}:=\widetilde{c}_{j_*}U_{j_*},\qquad\widetilde{c}_{j_*}:=\sum_{j\in I}\rho_j.
\]
Since $I\subsetneq J$ is proper and non-empty, $\widetilde{c}_{j_*}U_{j_*}=\sum_{j\in I}U_j\ne0$, so $\widetilde{c}_{j_*}\ne0$, and the collapsed sum of $r':=r-|I|+1\in\{2,\dots,r-1\}$ terms has no proper non-empty vanishing subsum, by the same argument as in the proof of Theorem~\ref{thm:sunit}. Its coefficients have heights at most $H'_c:=H_c+\log r+rC_{\max}$, a bound independent of $I$, of $B$ and of the $\mathbf{e}^{(j)}$, while $S_0$ and $H_\xi$ are unchanged. By Liouville's inequality~\eqref{eq:liouville} applied to $\widetilde{c}_{j_*}$, we have $|\widetilde{c}_{j_*}|_{w_0}\ge\kappa_r:=\exp(-d(\log r+rC_{\max}))>0$, whence
\[
\max\Big(|\widetilde{U}_{j_*}|_{w_0},\ \max_{k\notin I}|U_k|_{w_0}\Big)\ge\kappa_r\cdot\max_{j\in J}|U_j|_{w_0}.
\]
Every exponent vector $\mathbf{e}^{(j)}$ with $j\in\{j_*\}\cup(J\setminus I)$ still satisfies $\|\mathbf{e}^{(j)}\|_\infty\le B$. We require
\[
B\ge H_4:=\max_{2\le r'\le r-1}H_0^*(r',K,S_0,H_\xi,H'_c,p,\varepsilon/2)+\frac{2d(\log r+rC_{\max})}{\varepsilon}+1.
\]
The induction hypothesis for $r'<r$, with $\varepsilon/2$ in place of $\varepsilon$, then yields
\begin{align*}
\Big|\sum_{j=1}^rU_j\Big|_{w_0}&\ge\max\Big(|\widetilde{U}_{j_*}|_{w_0},\ \max_{k\notin I}|U_k|_{w_0}\Big)\exp\Big(-\frac\varepsilon2B\Big)\\
&\ge\kappa_r\Big(\max_{j\in J}|U_j|_{w_0}\Big)\exp\Big(-\frac\varepsilon2B\Big)\ge\Big(\max_{j\in J}|U_j|_{w_0}\Big)\exp(-\varepsilon B),
\end{align*}
a contradiction.
\end{itemize}
Setting $H_0^*:=\max(H_1,H_2,H_3,H_4)$, with $H_4:=0$ when $r=2$, completes the induction.
\qed

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:laurent}}{Proof of the Laurent theorem}}

We combine Theorem~\ref{thm:sunit} with the effective computation of lattices of multiplicative relations (Masser~\cite{Masser88}; Ge~\cite{Ge93}) and with the Hermite and Smith normal forms over $\Z$.

\emph{Step 1 (Group presentation and coset algebra).} Let $\Phi\colon\Z^s\to(K^\times)^N$, $\Phi(\mathbf{e})=\prod_{j=1}^sg_j^{e_j}$. Its kernel $\Lambda:=\ker(\Phi)\subseteq\Z^s$ is the lattice of simultaneous multiplicative relations among the coordinates $g_{j,\ell}\in K^\times$, $1\le\ell\le N$. By Masser's theorem~\cite{Masser88} (see also~\cite{Ge93}), $\Lambda$ is generated by integer vectors $\mathbf{e}\in\Z^s$ with $\|\mathbf{e}\|_\infty\le B_{\mathrm{Masser}}(d,s,N,\max h(g_{j,\ell}))$; enumerating the vectors $\mathbf{e}$ of this box with $\Phi(\mathbf{e})=1$ and applying the Hermite normal form to them produces an explicit $\Z$-basis of $\Lambda$, which identifies $\Gamma\cong\Z^s/\Lambda$.
\begin{itemize}
\item Let $\mathbf{w}\in\Z^N$ be a character and $\rho\in K^\times$, and put $\beta_j:=g_j^{\mathbf{w}}\in K^\times$. Deciding whether there is $\mathbf{e}\in\Z^s$ with $\prod_{j=1}^s\beta_j^{e_j}=\rho$ reduces to computing a $\Z$-basis of
\[
\Lambda_\rho:=\Big\{(e_0,e_1,\dots,e_s)\in\Z^{s+1}:\ \rho^{e_0}\prod_{j=1}^s\beta_j^{e_j}=1\Big\},
\]
by Masser's bound and the Hermite normal form, and testing whether $-1$ lies in the $\Z$-span of the $e_0$-coordinates, which is decidable by a $\gcd$ computation. If the equation is solvable, this produces a particular solution $\mathbf{e}^*\in\Z^s$ and a $\Z$-basis of $\ker\big(\mathbf{e}\mapsto\prod_j\beta_j^{e_j}\big)$, that is, a single coset $cH\subseteq\Gamma$.
\item Intersecting two cosets $(\mathbf{e}^{(1)}+L_1)\cap(\mathbf{e}^{(2)}+L_2)$ in $\Z^s$, with $\Lambda\subseteq L_1,L_2$, by solving linear Diophantine equations (Smith normal form) yields either $\emptyset$ or a single coset $\mathbf{e}^{(3)}+(L_1\cap L_2)$. Thus finite intersections of finite unions of cosets are computable. Since $V(f_1,\dots,f_q)\cap\Gamma=\bigcap_{\ell=1}^q\big(V(f_\ell)\cap\Gamma\big)$, it suffices to treat a single Laurent polynomial $f(X)=\sum_{\mathbf{u}\in\mathcal{M}}a_{\mathbf{u}}X^{\mathbf{u}}$ with $a_{\mathbf{u}}\in K^\times$ and $m:=|\mathcal{M}|$.
\end{itemize}

\emph{Step 2 (Coset decomposition for a single hypersurface).} Let $S\subset M_K^0$ be the explicit finite set of finite places at which some coordinate of $g_1,\dots,g_s$ has nonzero valuation, so that $x^{\mathbf{u}}\in\mathcal{O}_{K,S}^\times$ for every $x\in\Gamma$ and $\mathbf{u}\in\Z^N$. We recurse on $m=|\mathcal{M}|$.
\begin{itemize}
\item If $m=0$, we return $\{1\cdot\Gamma\}$; if $m=1$, we return $\emptyset$.
\item If $m\ge2$, every solution $x\in V(f)\cap\Gamma$ induces a partition $\mathcal{P}=\{I_1,\dots,I_t\}$ of $\mathcal{M}$ into non-empty parts with $|I_j|\ge2$ such that each subsum $f_{I_j}(x)=\sum_{\mathbf{u}\in I_j}a_{\mathbf{u}}x^{\mathbf{u}}$ vanishes and has no proper non-empty vanishing subsum. We enumerate the finitely many such partitions $\mathcal{P}$.
\begin{itemize}
\item \emph{Partitions with $t\ge2$ parts.} Each part has $|I_j|\le m-2<m$; we compute $V(f_{I_j})\cap\Gamma$ recursively and intersect the resulting unions of cosets.
\item \emph{The partition with one part ($t=1$, non-degenerate solutions).} By Theorem~\ref{thm:sunit}, every non-degenerate solution $x\in\Gamma$ of $\sum_{\mathbf{u}\in\mathcal{M}}a_{\mathbf{u}}x^{\mathbf{u}}=0$ satisfies $h\big((x^{\mathbf{u}})_{\mathbf{u}\in\mathcal{M}}\big)\le B^*:=B_{\mathrm{unit}}\big(m,d,\log|\disc(K)|,\Sigma_S,\max_{\mathbf{u}}h(a_{\mathbf{u}})\big)$. Fix $\mathbf{u}_0\in\mathcal{M}$. For every $\mathbf{u}\in\mathcal{M}\setminus\{\mathbf{u}_0\}$, the element $\rho_{\mathbf{u}}:=x^{\mathbf{u}-\mathbf{u}_0}\in K^\times$ satisfies $h(\rho_{\mathbf{u}})\le B^*$. By Lemma~\ref{lem:elementary}(a) we enumerate the finitely many tuples $(\rho_{\mathbf{u}})_{\mathbf{u}\ne\mathbf{u}_0}\in(K^\times)^{m-1}$ with $h(\rho_{\mathbf{u}})\le B^*$ and $a_{\mathbf{u}_0}+\sum_{\mathbf{u}\ne\mathbf{u}_0}a_{\mathbf{u}}\rho_{\mathbf{u}}=0$. For each such tuple we solve $x^{\mathbf{u}-\mathbf{u}_0}=\rho_{\mathbf{u}}$, $\mathbf{u}\ne\mathbf{u}_0$, in $\Gamma$ by Step~1, which yields either $\emptyset$ or a single coset $cH\subseteq V(f)\cap\Gamma$.
\end{itemize}
\end{itemize}
Taking the union over all partitions $\mathcal{P}$ writes $V(f)\cap\Gamma$ as a finite union of cosets $cH$, and $c\overline{H}^{\mathrm{Zar}}\subseteq V(f)$ holds automatically, since $V(f)$ is Zariski closed. Intersecting over $f=f_1,\dots,f_q$ as in Step~1 gives $V\cap\Gamma=\bigcup_{j=1}^{\nu}c_jH_j$ with $c_j\overline{H_j}^{\mathrm{Zar}}\subseteq V$. Pulling back along $\psi\colon\Z^k\to\Gamma$ gives $\bigcup_{t=1}^{\nu'}(\mathbf{w}_t+\Lambda_t)$. This proves~(a).

\emph{Proof of~(b).} Assume that $G_\psi=\overline{\psi(\Z^k)}^{\mathrm{Zar}}$ is connected, and suppose that some $\Lambda_t$ has rank $k$, that is, finite index in $\Z^k$. Then $\Z^k$ is a finite union of translates $\mathbf{b}_i+\Lambda_t$, so $G_\psi$ is the finite union of the translates $\psi(\mathbf{b}_i)\cdot\overline{\psi(\Lambda_t)}^{\mathrm{Zar}}$. Hence the closed subgroup $\overline{\psi(\Lambda_t)}^{\mathrm{Zar}}$ has finite index in $G_\psi$ and contains $G_\psi^0=G_\psi$. Therefore $\overline{\psi(\mathbf{w}_t+\Lambda_t)}^{\mathrm{Zar}}=\psi(\mathbf{w}_t)G_\psi=G_\psi$, and $\psi(\mathbf{w}_t+\Lambda_t)\subseteq V$, with $V$ Zariski closed, forces $V\supseteq G_\psi\supseteq\psi(\Z^k)$. Consequently $V\not\supseteq\psi(\Z^k)$ implies $\rank(\Lambda_t)\le k-1$ for every $t$.

\emph{Proof of~(c).} The lattice $\Lambda_{\mathrm{char}}$ is the kernel of $\chi\mapsto\chi\circ\psi$ and is computable as in Step~1, now applying Masser's bound to the simultaneous multiplicative relations among the coordinates of $\psi(\mathbf{e}_1),\dots,\psi(\mathbf{e}_k)$, followed by the Hermite normal form; its saturation $\Lambda_{\mathrm{char}}^{\mathrm{sat}}:=(\Lambda_{\mathrm{char}}\otimes\Q)\cap\Z^N$ is computable by the Smith normal form. The character group of $G_\psi$ is $\Z^N/\Lambda_{\mathrm{char}}$, and a diagonalizable group is connected exactly when its character group is torsion-free; hence $G_\psi$ is connected if and only if $\Lambda_{\mathrm{char}}^{\mathrm{sat}}=\Lambda_{\mathrm{char}}$. Moreover $\Lambda_0=\{\mathbf{a}\in\Z^k:\ \chi(\psi(\mathbf{a}))=1\ \forall\,\chi\in\Lambda_{\mathrm{char}}^{\mathrm{sat}}\}$. On a coset $\mathbf{a}+\Lambda_0$ the argument of~(b) applies to $\psi|_{\Lambda_0}$, whose image $\psi(\Lambda_0)$ has finite index in $\psi(\Z^k)$ and lies in $G_\psi^0$, so that its Zariski closure is the connected group $G_\psi^0$, and to the translate of $V$ by $\psi(\mathbf{a})^{-1}$.
\qed

\section{The Lean statement behind Theorem~\ref{thm:subspace}}\label{app:lean}

Theorem~\ref{thm:subspace} transcribes the file \texttt{EffectiveSubspace.lean} of~\cite{Alp}. We reproduce its definitions and its statement verbatim below. We omit only the lines that begin with \texttt{import}, \texttt{set\_option}, \texttt{namespace}, \texttt{section}, \texttt{open} or \texttt{end}. The last line shows that the file states the result without a proof.

\begin{Verbatim}[fontsize=\fontsize{7.5}{9}\selectfont,frame=lines]
variable {K : Type} [Field K] [NumberField K] {n : ℕ}

def infiniteNorm (w : InfinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, w (x i)

def finiteNorm (v : FinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, v (x i)

def relativeLogHeight (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, infiniteNorm w x ^ w.mult) * ∏ᶠ v : FinitePlace K, finiteNorm v x

def affineHeight (x : Fin n → K) : ℝ := Real.log (relativeLogHeight x) / (Module.finrank ℚ K : ℝ)

def formHeight (l : Fin n → K) : ℝ := affineHeight (Fin.cons 1 l : Fin (n + 1) → K)

def listHeight {R : ℕ} (L : Fin R → Fin n → K) : ℝ := ⨆ r : Fin R, formHeight (L r)

def leftHandSide {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, ∏ i : Fin n, (w (L (fI w i) ⬝ᵥ x) / infiniteNorm w x) ^ w.mult) *
    ∏ v ∈ T, ∏ i : Fin n, v (L (fF v i) ⬝ᵥ x) / finiteNorm v x

def Frames {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) : Prop :=
  (∀ w, LinearIndependent K fun i => L (fI w i)) ∧ ∀ v ∈ T, LinearIndependent K fun i => L (fF v i)

def singleBound (n R d t : ℕ) : ℕ :=
  2 ^ ((16 * (n + R + 1)) ^ (3 * n + 70) * ((d + 1) ^ 7 * (t + 1) ^ 6 * (Nat.log 2 ((d + 1) * (t + 1)) + 1) ^ 7))

def exists_hyperplane_of_singleBound : Prop := ∀ (r R n : ℕ) (K : Type) [Field K] [NumberField K]
    (L : Fin R → Fin r → K) (T : Finset (FinitePlace K)) (fI : InfinitePlace K → Fin r → Fin R)
    (fF : FinitePlace K → Fin r → Fin R) (hr : 2 ≤ r) (hF : Frames L T fI fF) (x : Fin r → K)
    (hx : x ≠ 0)
    (hle : leftHandSide L T fI fF x ≤ Real.exp (-(r + 1 / ((n : ℝ) + 1)) * finrank ℚ K * affineHeight x))
    (hlt : singleBound r R (finrank ℚ K) n * (1 + listHeight L + Real.log |(discr K : ℝ)| +
        ∑ v ∈ T, Real.log (Ideal.absNorm v.maximalIdeal.asIdeal)) < affineHeight x),
    ∃ y : Fin r → K, y ≠ 0 ∧ y ⬝ᵥ x = 0 ∧ affineHeight y ≤ 4 ^ r * (r + 1) ^ 2 * (1 + listHeight L)

def Statement : Prop :=
  ExplicitBounds.SubspaceTheorem.exists_hyperplane_of_singleBound

theorem statement : Statement := sorry
\end{Verbatim}

The names in the file correspond to the notation of Section~\ref{ss:heights} and Theorem~\ref{thm:subspace} as follows. The absolute values are Mathlib's; its product formula \texttt{NumberField.prod\_abs\_eq\_one} is the product formula displayed in Section~\ref{ss:heights}. In the first block of definitions the length of a vector is called \texttt{n}; in \texttt{exists\_hyperplane\_of\_singleBound} it is called \texttt{r}, and there \texttt{n} plays the role of our $t$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
\texttt{EffectiveSubspace.lean} & This paper \\
\midrule
\texttt{K}, \texttt{finrank ℚ K} & the number field $K$ and its degree $d$ \\
\texttt{InfinitePlace K}, \texttt{w.mult}, \texttt{w (x i)} & $M_K^\infty$, $n_w$, $|x_i|_w$ \\
\texttt{FinitePlace K}, \texttt{v (x i)} & $M_K^0$, $|x_i|_v$ \\
\texttt{infiniteNorm w x}, \texttt{finiteNorm v x} & $\|x\|_w$, $\|x\|_v$ \\
\texttt{relativeLogHeight x} & $H_K(x)$ (despite its name, the multiplicative height) \\
\texttt{affineHeight x} & $h(x)$ \\
\texttt{formHeight l}, \texttt{listHeight L} & $h_{\mathrm{form}}(\ell)$, $h(L)$ \\
\texttt{L : Fin R → Fin r → K}, \texttt{T} & $L=(L_1,\dots,L_R)$ with $L_j\in K^r$, and $T\subset M_K^0$ \\
\texttt{fI}, \texttt{fF}, \texttt{Frames L T fI fF} & $f_I$, $f_F$, and ``$(f_I,f_F)$ is a frame for $(L,T)$'' \\
\texttt{leftHandSide L T fI fF x} & $\Pi(L,T,f_I,f_F;x)$ \\
\texttt{singleBound r R (finrank ℚ K) n} & $\SB(r,R,d,t)$ \\
\texttt{discr K}, \texttt{Ideal.absNorm v.maximalIdeal.asIdeal} & $\disc(K)$, $N(\mathfrak{p}_v)$ \\
\texttt{y ⬝ᵥ x} & $y\cdot x$ \\
\bottomrule
\end{tabular}
\end{center}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. Following extensive verification, the author stands unreservedly behind every result and claim in this paper and takes full responsibility for it.

\end{document}